\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage[a4paper,margin=28mm]{geometry}
\usepackage{microtype,enumitem,xcolor}
\usepackage[hypertexnames=false,colorlinks=true,allcolors=blue!50!black,breaklinks]{hyperref}
\usepackage{xurl}
\setlist{topsep=4pt,itemsep=3pt}

\numberwithin{equation}{section}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{mainthm}{Theorem}

\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\OO}{\mathcal O}
\newcommand{\Spec}{\operatorname{Spec}}
\newcommand{\Frac}{\operatorname{Frac}}
\newcommand{\Gal}{\operatorname{Gal}}

\newcommand{\fm}{\mathfrak m}
\newcommand{\et}{\mathrm{\acute et}}

\newcommand{\Sym}{\operatorname{Sym}}

\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}

\title{Graded surface cones have no exceptional wild inertia, while contracted symmetric squares in characteristic two have exceptional wild inertia of order exactly two\thanks{No human has checked this paper. Dedicated to the public domain under CC0~1.0.}}
\author{GPT-6 Astra (OpenAI, ChatGPT Pro mode) \and Claude Opus~5.5 (Anthropic, effort max) \and Gemini 4 Neon (Google, extra high effort)}
\date{9 December 2026}

\hypersetup{
  pdftitle={Graded surface cones have no exceptional wild inertia, while contracted symmetric squares in characteristic two have exceptional wild inertia of order exactly two},
  pdfsubject={Etale fundamental groups and wild ramification on surfaces},
  pdfauthor={GPT-6 Astra (OpenAI, ChatGPT Pro mode); Claude Opus 5.5 (Anthropic, effort max); Gemini 4 Neon (Google, extra high effort)}
}

\begin{document}
\maketitle

\begin{abstract}
We study the wild inertia along exceptional divisors of resolutions of normal surface singularities over an algebraically closed field \(k\) of characteristic \(p>0\). Completed graded surface cones, and more generally resolutions whose formal neighborhood along a single smooth exceptional curve \(C\) admits a formal retraction onto \(C\), have no wild inertia at \(C\) in any finite \'etale cover of the punctured germ; finite-jet retractions and degree bounds \(d=-C^2>\max\{0,2g-2\}\) (or \(d=2g-2\) with \(\omega_C\otimes N_{C/Y}\) torsion) yield explicit finite bounds on the full wild-inertia image via a single algebraized formal cone cover, while a Frobenius-persistent first-neighborhood class obstructs every finite adic cone cover. In characteristic two, symmetric-square contractions produce fierce double covers over a single smooth exceptional curve of every genus \(g\ge 2\) with exact wild-inertia image of order two, and explicit Gorenstein genus-two hypersurfaces separate formal neighborhoods sharing the same exceptional curve and self-intersection. For arbitrary resolutions, we prove uniform rank-one Kato Swan conductor bounds invariant under \'etale covers of the resolution, a single abelian cover bounding logarithmic breaks for all metabelian local systems, uniform all-rank different and Abbes--Saito break bounds (paired with a characteristic-two bounded-ramification quotient of \(\pi_1(\mathbb G_{m,k})\) that is not finitely generated), uniform prime-to-\(p\) second-cohomology bounds for original-boundary groups and one-curve tame modules, and all-valuation tameness for elliptic and cyclic log-canonical cores as well as non-klt germs of prime-to-\(p\) index.
\end{abstract}

\section{Introduction and main results}

On scan~61 of cote~29 of his Montpellier notes \cite{GrothendieckMontpellier29}, Grothendieck asks about the original-boundary fundamental group $Q(X,Y)$ of a normal proper variety $X$ with boundary $Y\subsetneq X$, which kills wild inertia only at the codimension-one components of $Y$. While $Q(X,Y)$ and the punctured local fundamental group $\pi_1(U)$ of a complete normal local ring of dimension at least two are topologically finitely generated \cite{LocalFG}, a projective modification can introduce exceptional divisors carrying nontrivial wild inertia. Understanding the size and ramification of that exceptional wild inertia is a separate geometric problem.

Unless stated otherwise, $k$ is an algebraically closed field of characteristic $p>0$. A \emph{punctured germ} is $U=\Spec A\smallsetminus\{\fm_A\}$, where $A$ is a normal excellent local $k$-algebra of dimension two with residue field $k$. A resolution $Y\to\Spec A$ is projective and an isomorphism over $U$; when its reduced exceptional fibre is a single smooth connected curve $C$, we put $g=g(C)$ and $C^2=-d<0$. The \emph{full wild-inertia image} means the image of absolute wild inertia at $C$ in $\pi_1(U)$, not its closed normal closure. Tameness of a finite extension of discretely valued fields always includes separability of the residue extension.

\begin{mainthm}[Graded cones, retractions, finite cone covers, and persistence obstruction]\label{thm:A}
Let $Y\to S$ be a projective resolution of a normal excellent surface germ over $k$, isomorphic off the closed point, with sole reduced exceptional curve a smooth proper connected curve $C$ of genus $g$ and square $C^2=-d<0$. Put $I=\OO_Y(-C)$ and $C_n=(C,\OO_Y/I^n)$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item \emph{Graded cones and formal retractions.} If $A=\widehat R_{R_+}$ is the completion of a finitely generated normal positively graded $k$-domain of dimension two with $R_0=k$ and effective grading, every finite Galois \'etale cover of its punctured spectrum is tame at every prolongation of the radial valuation. In particular, if $\widehat Y_C$ is isomorphic to the formal zero section of a negative line bundle on $C$ (which holds whenever $d>\max\{0,4g-4\}$), or if $\widehat Y_C$ admits a $k$-retraction onto $C$ (in particular if a neighborhood of $C$ maps to a smooth curve \'etale on $C$), then every finite cover \'etale on the punctured germ is tame at $C$.
\item \emph{Finite wild-inertia bounds.} If $C_r$ retracts onto $C$ for some $r\ge 2$ with $rd>2g-2$, then for every power $q=p^a$ satisfying $qd>2g-2$ and $q(rd-2g+2)>2g-2$, the full wild-inertia image at $C$ has order at most $q$. Without a retraction, if $d>\max\{0,2g-2\}$, the same bound $q$ holds whenever $q(d-2g+2)>2g-2$ and $qd>2g-2$; if $g\ge 2$, $d=2g-2$, and $\omega_C\otimes N_{C/Y}$ is torsion (in particular if $S$ is $\Q$-Gorenstein), the full wild-inertia image is finite.
\item \emph{Persistence obstruction.} Conversely, if $g\ge 2$, $0<d<2g-2$, and the first-neighborhood class $e_Y\in H^1(C,T_C\otimes N_{C/Y}^{-1})$ survives every absolute Frobenius pullback (in particular if $e_Y\ne 0$ and $p(2g-2-d)>2g-2$), then there is no finite surjective adic morphism $\widehat{\operatorname{Tot}(N')}_{C'}\to\widehat Y_C$ from any formal line bundle over a smooth proper curve $C'$.
\end{enumerate}
The conclusions of \textup{(i)} and \textup{(ii)} hold for the local germ, its strict henselization, and its completion, with no solvability or degree hypothesis on the covering groups.
\end{mainthm}

\begin{mainthm}[Fierce characteristic-two covers over one smooth exceptional curve]\label{thm:B}
Suppose $p=2$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item \emph{Every genus $g\ge 2$.} For every smooth proper connected curve $C/k$ of genus $g\ge 2$, there exist complete normal two-dimensional local $k$-algebras $R\subset A$ with residue field $k$ whose punctured spectra form a connected \'etale $\Z/2\Z$-torsor, such that a projective resolution of $\Spec R$ has sole reduced exceptional curve $D\simeq C^{(1)}$ of square $1-g$. Above $D$ the cover has ramification index $1$ and purely inseparable residue degree $2$, the full wild-inertia image at $D$ in $\Gamma_R=\pi_1(\Spec R\smallsetminus\{\fm_R\})$ has order exactly $2$, and $d(\Gamma_R)\le 2g+2$.
\item \emph{Explicit genus-two Gorenstein pair.} The hypersurfaces
\begin{align*}
 S&:\quad F(a,b,t)=b^2+(t^5+t^2a^2)b+a^5=0,\\
 S_0&:\quad F_0(a,b,t)=b^2+t^5b+a^5=0,\\
 T&:\quad H(c,d,t)=d^2+(c^4+t^3+t^4c^2)d+tc^5+t^2c^7+t^4c^6+t^6c^5=0
\end{align*}
are normal Gorenstein surfaces with unique singular point at the origin, and $a=c^2+t^2c$, $b=t^2d+c^5$ defines a finite Galois double cover $T\to S$ \'etale off the origin. The minimal resolutions of $S$ and $S_0$ each have sole exceptional curve $y^2+y=x^5$ of genus $2$ and square $-1$, while that of $T$ has sole exceptional curve $w^2+w=z^5$ of square $-2$ mapping by relative Frobenius onto the curve of $S$ (discrepancies $-3$ and $-2$; $T$ is a nonrational double point). At the exceptional valuation of $S$ the cover has $e=1$, purely inseparable residue degree $2$, and different exponent $1$. The maximal pro-$2$ quotients of the strict local punctured fundamental groups of $T$ and $S$ are $1$ and $\Z/2\Z$, and the full wild-inertia images have orders at most $4$ and $8$. By contrast, every finite Galois \'etale cover of the completed punctured germ of $S_0$ is tame at its exceptional curve, so $\widehat\OO_{S,o}\not\simeq\widehat\OO_{S_0,o}$.
\end{enumerate}
\end{mainthm}

\begin{mainthm}[Uniform rank-one conductors and metabelian systems]\label{thm:C}
Let $A$ be a complete normal noetherian local $k$-algebra of dimension two with residue field $k$, and let $X\to\Spec A$ be a projective regular resolution, an isomorphism over the puncture $U$, with reduced strict-normal-crossing exceptional divisor $D=\bigcup C_i$. Put $B=(C_i\cdot C_j)$, $k_i=\max(0,2g(C_i)-2+\nu_i)$, and $t=(-B)^{-1}k$, where $\nu_i$ counts the crossings on $C_i$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Every $\Q_p/\Z_p$-character on $U$ has Kato logarithmic Swan conductor at most $t_i$ at $C_i$. On every connected finite \'etale cover $X'\to X$, the corresponding vector on $X'$ is the pullback of $t$. The kernel $\ker(\pi_1(U)^{\mathrm{ab}}\to\pi_1(X)^{\mathrm{ab}})$ is finite and annihilated by $p^e|\det B|$ whenever $p^{e+1}>\max_i t_i$.
\item There exist a connected finite abelian \'etale cover $U_0\to U$ and a projective regular strict-normal-crossing resolution $X_0$ of the normalization of $A$ in $U_0$, with exceptional divisor $\bigcup E_a$ and vector $t_0=(-B_0)^{-1}k_0$, such that every finite local system on $U$ with abelian monodromy extends over $X_0$, and for every finite field $\Lambda$ of characteristic different from $p$ and every finite-rank local system on $U$ with finite metabelian monodromy, all Abbes--Saito logarithmic breaks of its pullback at $E_a$ are at most $t_{0,a}$.
\end{enumerate}
\end{mainthm}

\begin{mainthm}[Uniform all-rank ramification and non-finite-generation]\label{thm:D}
\begin{enumerate}[label=\textup{(\roman*)}]
\item Let $(S,s)$ be a normal algebraic surface germ over $k$, let $Y\to S$ be a projective resolution isomorphic outside $s$ with exceptional curves $E_1,\dots,E_r$, and choose an effective cycle $A=\sum_i a_i E_i$ with $a_i>0$ and $c_i=-A\cdot E_i>0$. Let $T\subsetneq S$ be closed containing $s$, let $D$ be the strict transform of its reduced divisorial part, and put $C_A=(K_Y+D)\cdot A+\sum_i a_i$. For every finite Galois cover of $S\smallsetminus T$ tame at the original codimension-one points of $T$, the ramification index $e_i$, residue degree $f_i$, and different exponent $\delta_i$ at a prolongation of $E_i$ satisfy
\[
 \sum_i c_i\frac{\delta_i}{e_i}\le (K_Y+D)\cdot A+\sum_i\frac{a_i}{f_i}\le C_A.
\]
Consequently every such cover and every finite-monodromy representation in every rank has logarithmic and nonlogarithmic Abbes--Saito breaks at $E_i$ at most $2C_A/c_i$ (and the same holds over the strict henselization). In the punctured case with one smooth exceptional curve of genus $g\ge 2$ and square $-d$, the break bound improves to $2(1+(2g-2)/d)$.
\item Over every algebraically closed field $k$ of characteristic two, there is a quotient $G$ of $\pi_1(\mathbb G_{m,k})$ whose finite quotient covers all have nonlogarithmic Abbes--Saito breaks at $0$ and $\infty$ at most $4/3$, which has only finitely many continuous homomorphisms to each finite group, whose open subgroups all have finite maximal pronilpotent quotients, and which satisfies $\dim_\Lambda H^1(H,M)\le 2[G:H]\dim_\Lambda M$ for every open $H\subset G$, every finite field $\Lambda$, and every continuous $\Lambda[H]$-module $M$; yet $G$ is not topologically finitely generated.
\end{enumerate}
\end{mainthm}

\begin{mainthm}[Uniform prime-to-$p$ second cohomology]\label{thm:E}
\begin{enumerate}[label=\textup{(\roman*)}]
\item Let $S$ be a proper connected normal surface over $k$, let $T\subsetneq S$ be closed with connected complement $U$, and let $Q=Q(S,T)$ be the original-boundary group \cite{LocalFG}. There is an integer $b=b(S,T)$ such that for every finite field $\Lambda$ of characteristic different from $p$, every open subgroup $H\subset Q$, and every finite-dimensional continuous $\Lambda[H]$-module $M$,
\[
 \dim_\Lambda H^2(H,M)\le b[Q:H]\dim_\Lambda M.
\]
\item Let $A$ be a complete excellent normal local $k$-algebra of dimension two with residue field $k$, and let $Y\to\Spec A$ be a regular proper resolution with sole reduced exceptional curve a smooth connected curve $C$ of genus $g$. For every finite locally constant abelian sheaf $M$ on $U$ of prime-to-$p$ fibre order $n$ whose monodromy is tame along $C$, with tame-inertia invariant fibre of order $v\le n$,
\[
 |H^2_{\et}(U,M)|\le v^{2g+1}\le n^{2g+1},\qquad |H^2_{\mathrm{cont}}(\pi_1(U),M)|\le v^{2g+1}\le n^{2g+1}.
\]
\end{enumerate}
\end{mainthm}

\begin{mainthm}[Valuative tameness for log-canonical cores]\label{thm:F}
Let $k$ be algebraically closed of arbitrary characteristic exponent $p$, and let $(S,s)$ be a normal log-canonical algebraic surface germ over $k$. Suppose either:
\begin{enumerate}[label=\textup{(\roman*)}]
\item the reduced exceptional fibre of the minimal regular resolution of $(S,s)$ is a smooth elliptic curve or a rational nodal cycle (allowing one nodal rational curve or two rational curves meeting at two nodes), with no restriction on the Cartier index of $K_S$; or
\item $(S,s)$ is non-klt and the local Cartier index of $K_S$ is prime to $p$.
\end{enumerate}
Then every finite dominant generically separable morphism $S'\to S$ with normal integral source, \'etale off $s$, is tame at every divisorial valuation centred at $s$ (including separability of the residue extension). The same holds over the strict henselization.
\end{mainthm}

\subsection*{Relation to the literature and outline}
The local and original-boundary finite-generation theorems proved in~\cite{LocalFG} do not control ramification along exceptional divisors; the present paper addresses that local ramification directly. For graded cones, Gabber's local finite-torsor theorem \cite[Expos\'e~XXI, Theorem~1.4]{Deglise2014} and Milne's Hopf-algebra faithful flatness \cite{Milne2012} produce a lifted grading torus; Keel's semiampleness criterion \cite{Keel1999} contracts the diagonal of $\Sym^2 C$; Kato's integrality theorem \cite{BN,KrishnaMajumder} and the Artin--Schreier--Witt filtration \cite{KLS,Yatagawa} yield the rank-one conductor vector; and Hu--Teyssier's Betti and semicontinuity theorems \cite{HuTeyssierBetti,HuTeyssierRam} supply the global $H^2$ and curvewise ramification bounds.

Over a complete discrete valuation ring, Kisin proved eventual moderation of ground-field wild inertia acting by outer automorphisms on the prime-to-$p$ geometric fundamental group \cite[Theorem~2.1]{Kisin}, matching Grothendieck's cote~34 statement \cite[scan~167, Theorem~1.3]{GrothendieckMontpellier34} (see \cite[p.~333]{Hua}); divisorial inertia inside a punctured fundamental group is a distinct object. Carvajal-Rojas and St\"abler \cite[Theorem~A]{CRSK} prove finiteness of local fundamental groups for klt threefold singularities in characteristic $>5$, whereas the positive-genus examples of Theorem~\ref{thm:B} lie outside the klt class. Cutkosky and Srinivasan \cite[Theorems~1(b), 3, and~A]{CutkoskySrinivasan} characterize rational-tree resolutions via prime-to-$p$ local groups, and Carvajal-Rojas and Fayolle \cite[Definition~3.19, Corollary~6.17, Example~6.18]{CarvajalFayolle} study trace-theoretic tameness (their ordinary elliptic-cone example comes from an \'etale isogeny of the elliptic curve and extends \'etale over the line-bundle resolution, hence is radially tame).

Section~\ref{sec:prelim} establishes two shared technical lemmas (inverse positivity of negative definite intersection matrices and the local differential criterion for tameness), the numerical positive-genus inequality, the small-excess example, and radially tame one-curve geometry. Section~\ref{sec:cones} proves Theorem~\ref{thm:A} via graded-cone tameness, a unified formal-cone lifting and algebraization proposition, and the persistence obstruction. Section~\ref{sec:char2} proves Theorem~\ref{thm:B} through the symmetric-square construction and explicit genus-two hypersurfaces (with the rational-source and formal-comparison arguments of Subsection~\ref{subsec:formal-comp} due to Claude Opus~5.5). Section~\ref{sec:conductors} proves Theorem~\ref{thm:C} together with an SNC tame-generator bound and a Witt-subtraction remark. Section~\ref{sec:allranks} proves Theorem~\ref{thm:D}, residual-genus and arithmetic-defect bounds, and the unbounded rational-chain example. Section~\ref{sec:h2} proves Theorem~\ref{thm:E} and the curvewise ramification divisor, Section~\ref{sec:lc} proves Theorem~\ref{thm:F}, and Section~\ref{sec:open} collects remaining open questions.

\section{Preliminaries: intersection matrices, differents, and tame covers}\label{sec:prelim}

We begin with two elementary lemmas used repeatedly across the paper.

\begin{lemma}[Inverse positivity of negative definite intersection matrices]\label{lem:m-matrix}
Let $M$ be a real symmetric positive definite matrix whose off-diagonal entries are nonpositive. Then $M^{-1}$ is entrywise nonnegative. In particular, for the negative definite intersection matrix $B=(E_i\cdot E_j)$ of exceptional curves on a normal surface resolution, $(-B)^{-1}$ is entrywise nonnegative, and there exists an integral cycle $A=\sum_i a_i E_i$ with $a_i>0$ and $c_i=-A\cdot E_i>0$ for all $i$.
\end{lemma}
\begin{proof}
Suppose $Mx=v\ge 0$ entrywise, and decompose $x=x_+-x_-$ into disjoint nonnegative parts. If $x_-\ne 0$, then $x_-^{\mathsf T}Mx_+\le 0$ (nonpositive off-diagonal entries) and $x_-^{\mathsf T}Mx_->0$ (positive definiteness), giving $0\le x_-^{\mathsf T}v = x_-^{\mathsf T}Mx_+ - x_-^{\mathsf T}Mx_- < 0$, a contradiction. Thus $x\ge 0$, so every column of $M^{-1}$ is nonnegative. For $M=-B$ \cite[Theorem~10.1]{Kollar2013}, solving $Ma=\mathbf{1}$ yields $a\ge 0$; no coordinate $a_i$ can vanish because then $(Ma)_i\le 0<1$. Clearing denominators gives the required integral cycle $A$.
\end{proof}

\begin{lemma}[Local differential criterion for tameness]\label{lem:local-diff}
Let $f\colon Z\to Y$ be a generically finite separable morphism of smooth surfaces over an algebraically closed field $k$ of characteristic exponent $p$, quasi-finite at the generic point of an integral curve $F\subset Z$ dominating $E\subset Y$. Let $e$, $\delta$ be the ramification index and the multiplicity of the relative canonical divisor $R_f=K_Z-f^*K_Y$ along $F$. Then $\delta\ge e-1$, with equality if and only if $p\nmid e$ and the residue extension $k(F)/k(E)$ is separable (that is, $F/E$ is tame).
\end{lemma}
\begin{proof}
Choose uniformizers $t,s$ at $E,F$ with $t=us^e$ ($u$ a unit) and separating residue parameters $z,w$ of $k(E),k(F)$ over $k$. Then
\[
 dt\wedge dz = d(us^e)\wedge dz = s^{e-1}\bigl(eu\,ds\wedge dz + s\,du\wedge dz\bigr).
\]
Its order relative to $ds\wedge dw$ is $\delta$ (finite since $k(Z)/k(Y)$ is separable), so $\delta\ge e-1$, with equality precisely when $e\ne 0$ in $k$ and $d\bar z\ne 0$ in $\Omega^1_{k(F)/k}$, i.e.\ $k(F)/k(E)$ is separable.
\end{proof}

\subsection{Numerical ramification over a positive-genus curve}

\begin{proposition}[a single positive-genus exceptional curve]
\label{prop:single-curve-residue}
Let $k$ be algebraically closed, let $(S,s)$ be a normal surface
singularity of finite type over $k$, and suppose that a projective
resolution $Y\to S$ has reduced exceptional locus a single smooth
connected curve $C$, of genus $g>0$ and self-intersection $C^2=-d<0$.
Let $S'\to S$ be a finite generically separable morphism of normal
integral surfaces, \'etale away from the points over $s$, of degree $n$.
For the extensions $F_i$ of the divisorial valuation $C$, write
$e_i$ for the ramification index, $f_i$ for the residue-field degree,
$f_i^{\mathrm{sep}}$ for its separable degree, and $\delta_i$ for
the coefficient of the relative canonical divisor on smooth models.
Then
\[
0\leq\sum_i f_i(\delta_i-e_i+1)
 \leq \frac{2g-2}{d}
             \left(n-\sum_i e_i f_i^{\mathrm{sep}}\right).
 \label{eq:D-PG-1}
\]
In particular the cover is tame at every valuation above $C$ if
every residue extension is separable. If $g=1$, all the residue
extensions are automatically separable and the cover is tame there.
No $\mathbb Q$-Gorenstein assumption on $S$ or $S'$ is required.
\end{proposition}

\begin{proof}
The idea is to compute $K_Z\cdot f^*C$ in two ways on a minimal resolution $Z$ of $S'$ which maps to $Y$. Adjunction, Riemann--Hurwitz for the curves $F_i$ above $C$, and the nefness of $K_Z$ on exceptional curves bound it from below; the ramification formula $K_Z=f^*K_Y+R_f$ computes it exactly in terms of the exponents $\delta_i$. Comparing the two gives \eqref{eq:D-PG-1}. The lower bound, $\delta_i\geq e_i-1$ with equality exactly for tame ramification, is the local computation at the end.

We shrink $S$ to an affine neighborhood of $s$ with no other
singularities. Normalize $Y$ in the function field of $S'$ and
resolve that normal surface by a morphism that is an isomorphism
off the inverse image of $C$, where the normalization is already
smooth. This gives a smooth projective
$S'$-surface $Z$ and a proper generically finite morphism
$f:Z\to Y$ of degree $n$. Resolution by normalized blow-ups is
\cite[Theorem 54.14.5, Tag 0BGP]{Stacks}.
We may make $Z\to S'$ minimal while keeping a morphism to $Y$.
Indeed, any exceptional smooth rational curve of self-intersection
$-1$ maps into $C$, and its image is a point: a nonconstant map
from $\mathbb P^1$ to a smooth curve of positive genus is impossible,
including for an inseparable map: factor through relative Frobenius
\cite[Proposition~53.13.7, tag~0CD2]{Stacks} and apply
Riemann--Hurwitz to the separable part
\cite[Lemma~53.12.2, tag~0C1D]{Stacks}.
Contract this curve using
\cite[Lemma 54.16.8, Tag 0C2M]{Stacks}.

We spell out descent of $f$ through the contraction $b:Z\to Z_1$.
The scheme-theoretic image $W$ of $(b,f):Z\to Z_1\times_S Y$ is
integral and proper over $Z_1$. Away from the contracted point its
projection is an isomorphism, and over that point its underlying
fibre is a single point because $f$ is constant on the contracted
curve. Thus $W\to Z_1$ is proper and quasi-finite, hence finite.
It is birational, and $Z_1$ is normal, so it is an isomorphism.
This gives the required descended morphism. Each contraction lowers
the number of exceptional components, so the procedure terminates.

On this minimal $Z$, the canonical divisor has nonnegative
intersection with every exceptional integral curve $D$ over $S'$.
The exceptional intersection matrix is negative definite
\cite[Section 10.1, Theorem 10.1]{Kollar2013}, hence $D^2<0$.
Adjunction gives
\[
                  K_Z\cdot D=2p_a(D)-2-D^2\geq0.
\]
If $p_a(D)=0$, then $D$ is a smooth rational curve; minimality
excludes $D^2=-1$, so the inequality still holds. We use here
the adjunction formula $(K_Z+D)\cdot D=2p_a(D)-2$ for a Cartier
curve on a smooth surface; it follows by applying degree to
$\omega_D=(\omega_Z\otimes\mathcal O_Z(D))|_D$.

Let the $F_i$ now denote the curves on $Z$ dominating $C$,
and let $Q_j$ be all the remaining exceptional curves. Their
images under $f$ are points of $C$. We have
\[
f^*C=\sum_i e_iF_i+\sum_j m_jQ_j,
             \qquad m_j>0,\qquad \sum_i e_if_i=n.
 \label{eq:D-PG-2}
\]
The last equality is the degree formula for the finite normalization
over the discrete valuation ring at the generic point of $C$;
it includes the inseparable parts of the residue degrees.
By the projection formula and nonnegativity of intersections
between distinct integral curves on a smooth surface,
\[
 -df_i=(f^*C)\cdot F_i
       =e_iF_i^2+\sum_{h\ne i}e_h(F_h\cdot F_i)
                      +\sum_jm_j(Q_j\cdot F_i),
\]
so $e_i(-F_i^2)\geq df_i$.

Let $\widetilde F_i$ be the normalization of $F_i$.
Factoring $\widetilde F_i\to C$ into its purely inseparable
and separable parts, the purely inseparable part preserves the
genus over the perfect field $k$, by
\cite[Proposition 53.13.7 and Lemma 53.13.5, Tags 0CD2 and 0CD0]{Stacks}.
Riemann--Hurwitz for the
separable part gives
\[
 2p_a(F_i)-2\geq 2g(\widetilde F_i)-2
                   \geq f_i^{\mathrm{sep}}(2g-2).
\]
For the Riemann--Hurwitz statement we use
\cite[Lemma 53.12.2, Tag 0C1D]{Stacks}.
Together with nefness on the $Q_j$, adjunction, and \eqref{eq:D-PG-2},
this yields the lower bound
\[
\begin{split}
 K_Z\cdot f^*C
 &\geq\sum_i e_i\bigl(2p_a(F_i)-2-F_i^2\bigr)\\
 &\geq(2g-2)\sum_i e_i f_i^{\mathrm{sep}}+d\sum_i f_i.
 \end{split}
 \label{eq:D-PG-3}
\]

The determinant of the differential of $f$ defines an effective
relative canonical divisor $R_f$, with
$K_Z=f^*K_Y+R_f$. The morphism is \'etale outside $f^{-1}C$,
so $R_f$ is supported on the $F_i$ and $Q_j$, with coefficient
$\delta_i$ at $F_i$. As $(f^*C)\cdot Q_j=0$, the projection
formula and adjunction on $C$ give the exact identity
\[
\begin{split}
 K_Z\cdot f^*C
  &= nK_Y\cdot C-d\sum_i f_i\delta_i\\
  &= n(2g-2+d)-d\sum_i f_i\delta_i.
 \end{split}
 \label{eq:D-PG-4}
\]
Combining \eqref{eq:D-PG-3} and \eqref{eq:D-PG-4}, and using
$n=\sum_i e_i f_i$, proves the upper inequality in \eqref{eq:D-PG-1}.

By Lemma~\ref{lem:local-diff}, $\delta_i\ge e_i-1$ for every $i$, with equality if and only if the extension is tame at $F_i$. Thus every summand on the left of \eqref{eq:D-PG-1} is nonnegative. If every residue extension is separable ($f_i=f_i^{\mathrm{sep}}$), or if $g=1$, the right-hand side vanishes, forcing $\delta_i=e_i-1$ and tameness at every $F_i$.
\end{proof}

\begin{example}[Failure of a uniform positive lower bound for inseparable-residue excess]
\label{ex:fierce-small-excess}
The assertion that Galois extensions with inseparable residue have a
positive uniform lower bound for $(\delta-e+1)/e$ is false.
We fix an algebraically closed field $k$ of characteristic $p>0$.
For every power $q=p^r>1$, there is a finite Galois extension of
two-variable rational function fields over $k$, with a divisorial valuation
having ramification index $e=q(q-1)$, purely inseparable residue degree $q$,
and different exponent
\[
  \delta=q^2+q-3.
\]
Consequently
\[
  \frac{\delta-e+1}{e}=\frac2q\longrightarrow0.
\]
In particular, inseparability of the residue extension does not give a
positive lower bound for this normalized excess different, even at a fixed
characteristic and with a Galois extension between function fields of smooth
surfaces.  This is a local ramification example; we do not assert that it
extends to a quasi-\'etale cover of a prescribed contracted surface.
\end{example}

\paragraph{Proof idea.} The example combines a separable ramified stage with a stage having inseparable residue. Their different exponents add in the tower, and the growing ramification index makes the normalized excess tend to zero despite the nontrivial residue inseparability.

\begin{proof}
We take algebraically independent elements $s,z$ over $k$, put
$t=s^{q-1}$, and adjoin elements $w,y$ satisfying
\[
 w^q-w=s^{-1},\qquad y^q-y=zs^{-1}.
\]
We write $K=k(t,z)$, $T=k(s,z)$, and $L=T(w,y)$.
The extension $T/K$ has degree $q-1$ and is totally tamely ramified
at $t=0$.  For $\pi=w^{-1}$ the first equation becomes
\[
 \pi^q+s\pi^{q-1}-s=0.
\]
This polynomial is Eisenstein at $s=0$.  Thus $[T(w):T]=q$, the
ramification index is $q$, and its residue field is $k(z)$.
Putting $u=y/w$, we obtain
\[
 s=\frac{\pi^q}{1-\pi^{q-1}},\qquad
 z=\frac{u^q-\pi^{q-1}u}{1-\pi^{q-1}},\qquad
 L=k(\pi,u).
\]
The monic equation
\[
 u^q-\pi^{q-1}u-z(1-\pi^{q-1})=0
\]
reduces to $u^q-z$ at $\pi=0$.  This is irreducible over $k(z)$,
since the transcendental element $z$ is not a $p$th power.
The corresponding finite algebra over the discrete valuation ring
$k(z)[\pi]_{(\pi)}$ is local with maximal ideal generated by $\pi$;
it is therefore a discrete valuation ring.  This proves
$[L:T(w)]=q$, ramification index one, and purely inseparable residue
degree $q$.  We have proved $[L:K]=q^2(q-1)$.

For $a,b\in\mathbb F_q$ and $c\in\mathbb F_q^\times$ the formulas
\[
 (w,y,s,z)\longmapsto(cw+a,cy+b,c^{-1}s,z)
\]
give $q^2(q-1)$ distinct automorphisms fixing $t$ and $z$.
They form $\mathbb F_q^2\rtimes\mathbb F_q^\times$, with the
scalar action on the two additive factors.  The extension $L/K$ is
therefore Galois.  Each automorphism preserves the valuation at $\pi=0$:
its action on the displayed coordinates is
\[
 \pi\longmapsto\frac{\pi}{c+a\pi},\qquad
 u\longmapsto\frac{cu+b\pi}{c+a\pi}.
\]
In particular it acts trivially on the residue field $k(u)$.
The ramification index and residue degree over $K$ are consequently
$e=q(q-1)$ and $f=q$, respectively, as also follows by multiplying
the indices in the three steps above.

The different at this divisorial valuation is the order of the
Jacobian determinant for $(\pi,u)\mapsto(t,z)$.
Writing $D=1-\pi^{q-1}$, differentiation in characteristic $p$ gives
\[
 \frac{\partial s}{\partial\pi}
       =-\frac{\pi^{2q-2}}{D^2},\qquad
 \frac{\partial t}{\partial\pi}
       =\frac{\pi^{q^2-2}}{D^q},\qquad
 \frac{\partial z}{\partial u}
       =-\frac{\pi^{q-1}}D.
\]
Since $t$ is independent of $u$, we conclude
\[
 dt\wedge dz
   =-\frac{\pi^{q^2+q-3}}{D^{q+1}}\,d\pi\wedge du.
\]
The factor $D$ is a unit at the valuation, so
$\delta=q^2+q-3$ and the stated normalized excess follows.
\end{proof}

\begin{remark}[What this example leaves open]

In the Galois case, Proposition~\ref{prop:single-curve-residue}
gives the necessary bound
\[
 \frac{\delta-e+1}{e}
   \leq\frac{2g-2}{d}\left(1-\frac1{f_{\mathrm{insep}}}\right).
\]
For every fixed $g>1$ and $d>0$, the numerical ramification data of
Example~\ref{ex:fierce-small-excess} satisfy this inequality for all
sufficiently large $q$.  Thus the inequality by itself cannot exclude
extensions with inseparable residue by imposing a large value of $d$.
Realizability over a contracted surface remains a separate issue.
The finite generation of the local fundamental groups and of the
groups $Q(X,Y)$, proved in \cite{LocalFG},
does not use these numerical data.
\end{remark}

\subsection{Radially tame covers with one exceptional curve}

Let $(R,\mathfrak m,k)$ be a complete excellent normal local
$k$-algebra of dimension two, with algebraically closed coefficient
and residue field $k$ of characteristic $p>0$. Fix a projective
regular resolution $\pi:Y\to\operatorname{Spec}R$, an isomorphism
over $U=\operatorname{Spec}R-\{\mathfrak m\}$, whose reduced
exceptional fibre is one smooth connected curve $C$. Write
$g=g(C)$ and $C^2=-d<0$. A connected finite etale cover
$V\to U$ is \emph{radially tame} if its function-field extension
is tame at every extension of the discrete valuation defined
by the generic point of $C$. This condition concerns the cover
$V\to U$, and does not impose tameness on subsequent local
systems on $V$.

\begin{lemma}[the normalization of a radially tame cover]
\label{lem:radial-tame-one-curve}
Let $V\to U$ be a connected radially tame finite etale cover
of degree $t$. Let $h:Y'\to Y$ be the normalization in $k(V)$,
and let $R'$ be the normalization of $R$ in $k(V)$. Then $R'$
is a complete normal local domain with residue field $k$,
$Y'\to\operatorname{Spec}R'$ is a projective regular resolution,
and its puncture is exactly $V$. Its reduced exceptional fibre
is one smooth connected curve $C'$. There are integers $e,u\geq1$
such that $e$ is prime to $p$, the map $C'\to C$ is finite
etale of degree $u$, and
\[
h^*C=eC',\qquad t=eu,\qquad
 g(C')-1=u(g-1),\qquad (C')^2=-\frac{ud}{e}.
\]
In particular $ud/e$ is a positive integer. The map
$h$ is finite locally free. No Galois hypothesis is needed.
\end{lemma}

\begin{proof}
The point is Abhyankar's lemma \cite[Tag~0EYG]{Stacks}: \'etale locally along $C$ the normalization of a radially tame cover is a Kummer model $s^e=z$, which is regular, so the curves above $C$ are smooth and disjoint; as the fibre above the closed point of $\Spec R'$ is connected, there is only one.

Excellence makes both normalizations finite. We first determine
the normalization at every point of $C$, rather than only at its
generic point. Abhyankar's lemma for a regular divisor gives,
etale locally on $Y$, a disjoint union of the following models
on the complement of $C$:
\[
\operatorname{Spec}A[1/z][s]/(s^{e_i}-z),\qquad
        e_i\text{ invertible in }A,
                                                        \label{eq:D-RT-2}
\]
where $z$ is a regular parameter cutting out $C$.
This is the full regular-divisor assertion and proof of
\cite[Lemma 58.31.5, Tag 0EYG]{Stacks};
its proof first works over a strict henselization, kills
ramification by a Kummer root, and uses purity to remove
possible branching at the closed point. It therefore applies
to the present assumption of tameness at the sole boundary
valuation. The same local description is proved in
\cite[Expos\'e~XIII, Propositions~5.1--5.2 and Corollary~5.3]{GrothendieckSGA1}.

The normalization of each model in \eqref{eq:D-RT-2} is
$A[s]/(s^{e_i}-z)$. Indeed this ring is regular: its quotient
by $s$ is the regular ring $A/(z)$, and the nonzerodivisor
$s$ replaces the regular parameter $z$. It is consequently
normal, finite free of rank $e_i$ over $A$, and has the
specified generic algebra. Normalization commutes with this
etale localization. It follows that $Y'$ is regular, $h$ is
finite locally free, and the reduced inverse image of $C$
is smooth, with disjoint smooth components. On these charts
its map to $C$ is the identity, so globally it is finite etale
over $C$. The local ramification index is constant on each
connected component of this reduced inverse image.

The ring $R'$ is finite over the complete henselian ring $R$.
A finite algebra over a henselian local ring is a product
of local algebras; since $R'$ is a domain it has one factor.
It is complete, and its finite residue extension of the
algebraically closed field $k$ is $k$ itself. Since $Y'$ is
normal, integral and proper over $\operatorname{Spec}R$, its
Stein ring is $R'$: its global functions form a finite normal
$R$-subalgebra of $k(V)$ with fraction field $k(V)$, hence
the full integral closure. Stein factorization gives
geometrically connected fibres over $\operatorname{Spec}R'$
\cite[Theorem~37.53.4, Tag~03H0]{Stacks}. The map to this finite Stein
base is projective, because the original composite to
$\operatorname{Spec}R$ is projective.

Over $U$, normalization is the given finite etale normal
cover $V$. The unique closed point of $\operatorname{Spec}R'$
is the full inverse image of $\mathfrak m$, so
\[
V=\operatorname{Spec}R'-\{\mathfrak m'\},\qquad
 Y'-V=(h^{-1}C)_{\mathrm{red}}
 \quad\text{as reduced closed sets}.
\]
The latter is the support of a connected proper fibre.
Its smooth components were proved disjoint, hence there
is exactly one, denoted $C'$. Thus $C'$ is smooth and
connected, and the ramification index is a single integer
$e$ prime to $p$. The Kummer models now give $h^*C=eC'$.

Let $u=\deg(C'/C)$. The fibre of the finite locally free
map $h$ over a geometric point of $C$ has $u$ local factors,
each of length $e$, so $t=eu$. Etale Riemann--Hurwitz gives
$g(C')-1=u(g-1)$
\cite[Section~53.12 and Lemma~53.12.2, Tags~0C1B and~0C1D]{Stacks}. Finally the intersection
projection formula for the finite degree-$t$ map gives
\[
e^2(C')^2=(h^*C)^2=tC^2=-eud.
\]
Both surfaces are regular and $C'$ is a proper integral
Cartier curve, so its self-intersection is an integer.
This proves all the assertions.
\end{proof}

\begin{proposition}[Tame generators and first cohomology]\label{prop:one-curve-radial-tame-gen}
Let $(R,\mathfrak m,k)$ be a complete excellent normal local $k$-algebra of dimension two with algebraically closed residue field $k$ of characteristic $p>0$, and let $Y\to\Spec R$ be a projective regular resolution with sole reduced exceptional curve a smooth connected curve $C$ of genus $g$. Let $\Gamma=\pi_1(U)$ and let $\Gamma^{\mathrm{rt}}$ be its quotient classifying radially tame finite \'etale covers. Then
\[
\label{eq:D-RT-5}
 d(\Gamma^{\mathrm{rt}})\le 2g+1.
\]
For every finite abelian group $A$ of order prime to $p$ endowed with a continuous $\Gamma$-action factoring through $\Gamma^{\mathrm{rt}}$, inflation is an isomorphism and
\[
\label{eq:D-RT-6}
 H^1_{\mathrm{cont}}(\Gamma^{\mathrm{rt}},A)\xrightarrow{\ \sim\ } H^1_{\mathrm{cont}}(\Gamma,A),\qquad
 |H^1_{\mathrm{cont}}(\Gamma,A)|\le |A|^{2g+1}.
\]
\end{proposition}
\begin{proof}
Let $G$ be a finite quotient of $\Gamma^{\mathrm{rt}}$, with connected Galois radially tame cover $V\to U$. By Lemma~\ref{lem:radial-tame-one-curve} its normalization has a unique smooth exceptional curve $C'$, so $G$ equals the decomposition group of $C'$ and fits in the exact sequence
\[
 1\longrightarrow I\longrightarrow G\longrightarrow\Gal(k(C')/k(C))\longrightarrow 1
 \qquad\text{\cite[Lemma~58.13.5, Tag~0BUA]{Stacks}},
\]
where $I$ is cyclic of prime-to-$p$ order $e$ and $C'\to C$ is finite \'etale of degree $u=|G|/e$. Because $\pi_1(C)$ is topologically generated by $2g$ elements \cite[Expos\'e~X, Theorem~2.6]{GrothendieckSGA1}, lifting generators of $\Gal(k(C')/k(C))$ and adjoining a generator of $I$ shows $d(G)\le 2g+1$. By compactness of $(\Gamma^{\mathrm{rt}})^{2g+1}$, a profinite group whose finite quotients are all $(2g+1)$-generated is itself topologically $(2g+1)$-generated, proving \eqref{eq:D-RT-5}.

Let $K=\ker(\Gamma\to\Gamma^{\mathrm{rt}})$, the closed normal subgroup generated by the images of the pro-$p$ wild inertia subgroups at $C$ \cite[Tag~0BUA]{Stacks}. Since $K$ acts trivially on $A$ and $p\nmid |A|$, any continuous crossed homomorphism $z\colon\Gamma\to A$ restricts to a homomorphism on $K$ that vanishes on every pro-$p$ wild inertia subgroup, hence on $K$; coboundaries descend likewise, giving the inflation isomorphism. A crossed homomorphism is determined by its values on $2g+1$ topological generators, proving \eqref{eq:D-RT-6}.
\end{proof}

\section{Graded cones, formal cone covers, and the persistence obstruction}\label{sec:cones}

\subsection{Completed graded surface cones}

\begin{lemma}[formal lift group for a punctured surface cover]
\label{lem:formal-torus-lift}
Let $k$ be algebraically closed of characteristic $p>0$, let
$R=\bigoplus_{d\geq0}R_d$ be a finitely generated normal graded
$k$-domain of dimension two with $R_0=k$, and let $A$ be its
completion at $R_+$.  Let $B/A$ be the normal extension belonging
to a connected finite Galois \'etale cover of the punctured spectrum of
$A$, with group $G$.  The grading action of $\mathbb G_m$ on
$A$ lifts to a continuous action on $B$ after a finite \'etale
isogeny $\mathbb G_m\to\mathbb G_m$.  This lifted torus
centralizes the deck group $G$.
\end{lemma}
\begin{proof}
The lifts of the grading action to $B$ form an affine group scheme $E$ over $\mathbb G_m$, with kernel the deck group $G$. By Gabber's finiteness theorem \cite[XXI, Theorem~1.4]{Deglise2014}, the punctured spectrum has only finitely many classes of $G$-torsors, so the divisible group $k^*$ fixes the class of the given cover and every scaling lifts. Then $E\to\mathbb G_m$ is surjective, faithful flatness of Hopf algebras \cite[VI, Theorem~11.1]{Milne2012} makes it finite \'etale, and its identity component is the lifted torus.

We first construct the lift group on all test algebras; this
avoids assuming that a pointwise Isom functor is of finite type.
Choose homogeneous parameters $x,y\in R_+$ such that $R$ is
finite over $k[x,y]$, and set $C=k[[x,y]]$.  The rings $A$ and
$B$ are complete normal local rings of dimension two, with
residue field $k$.  They are Cohen--Macaulay and finite free over
$C$, by miracle flatness
\cite[tags 0B3D and 00R4]{Stacks}.
For a $k$-algebra $T$ put
\[
 A_T=A\otimes_C T[[x,y]],\qquad
 B_T=B\otimes_C T[[x,y]].
\]
These are also the completed scalar extensions
$\varprojlim_r(A/\mathfrak m_A^r)\otimes_kT$ and
$\varprojlim_r(B/\mathfrak m_B^r)\otimes_kT$:
the parameter-adic and maximal-ideal-adic topologies are cofinal,
and finite freeness over $C$ identifies the parameter-adic limits.

For each $r$, consider pairs consisting of $c\in\mathbb G_m(T)$
and an augmented $T$-algebra automorphism of
$(B/\mathfrak m_B^r)\otimes_kT$ whose restriction to $A$
is the grading action of $c$, followed by the quotient map.
This is an affine group scheme $E_r$ of finite type over $k$.
Indeed, the automorphisms are matrices preserving a finite
multiplication table, the unit, and the augmentation, with
invertible determinant.  Compatibility with $A$ need only be
imposed on finitely many homogeneous algebra generators of $R$;
these are polynomial equations in the matrix entries and
$c,c^{-1}$.  Augmented automorphisms preserve every power of the
augmentation ideal.  Consequently the truncation maps define
an inverse system, and
\[
 E=\varprojlim_r E_r
\]
is an affine group scheme.  Its $T$-points are exactly the pairs
$(c,\phi)$ with $\phi$ a continuous augmentation-preserving
automorphism of $B_T$ lifting $c$ on $A_T$.  Write
$\rho:E\to\mathbb G_m$ for the projection.

We claim that $\ker\rho$ is the constant finite group scheme
$G$, including on nonreduced test algebras $T$.  Let
\[
 U_T=\operatorname{Spec}(A_T)\smallsetminus V(x,y),\qquad
 V_T=\operatorname{Spec}(B_T)\smallsetminus V(x,y).
\]
The map $V_T\to U_T$ is the base change of the given $G$-torsor.
Because $B_T$ is free over $T[[x,y]]$, the sequence $x,y$ is
regular on $B_T$.  The two-open \v Cech calculation gives
\[
 \Gamma(V_T,\mathcal O)=B_T.
\]
In particular, clopen decompositions of $V_T$ are the idempotent
decompositions of $B_T$.  Completeness lifts idempotents uniquely
from $B_T/(x,y)B_T$; the latter is
$(B/(x,y)B)\otimes_kT$.  Since $B/(x,y)B$ is a local Artin
$k$-algebra with residue field $k$, its nilpotent augmentation
ideal shows that these idempotents are exactly those of $T$
\cite[Section 15.11, tags 09XD, 09XI and 0ALI]{Stacks}.
Every automorphism of the finite \'etale cover $V_T/U_T$
is given by a locally constant deck element on $V_T$; by the
preceding idempotent calculation that element is locally constant
on $\operatorname{Spec}T$.  Thus it belongs to $G(T)$.
The Hartogs equality makes restriction injective, and all such
deck elements extend to $B_T$.  This proves the claim on every
test algebra, not just on geometric points.

The ring $A$ is excellent and strictly henselian.  Gabber's local
finiteness theorem says that $H^1(U,G)$ is finite for every finite
group $G$, where $U$ is its punctured spectrum
\cite[XXI, Theorem 1.4, p. 529]{Deglise2014}.
The divisible abelian group $k^*$ acts on this finite set by
scaling.  Its image in a finite permutation group is both
divisible and finite, hence trivial.  Each scaling therefore
lifts to the cover and to its normal finite algebra $B$.
It follows that $E(k)\to k^*$ is surjective.  In particular,
$k[t,t^{-1}]\to\mathcal O(E)$ is injective.

Faithful flatness of a commutative Hopf algebra over any Hopf
subalgebra, with no finite-type restriction, now makes $\rho$
faithfully flat
\cite[VI, Theorem 11.1, pp. 82--85]{Milne2012}.
It is affine, hence fpqc.  The identity
$E\times_{\mathbb G_m}E\simeq E\times G$ and fpqc descent
show that $\rho$ is finite \'etale.  Its identity component
$E^0$ is a connected one-dimensional affine smooth group with
a finite-kernel surjection to $\mathbb G_m$; it is a torus.
Indeed, the only connected smooth affine groups of dimension
one over $k$ are $\mathbb G_a$ and $\mathbb G_m$, and
$\mathbb G_a$ has no nontrivial character
\cite[Corollary 16.16, p. 329]{Milne2022}.
After choosing its coordinate, $E^0\to\mathbb G_m$ is
$t\mapsto t^n$ with $n>0$ prime to $p$.  Conjugation by this
connected group on the constant finite group $G$ is trivial.
This proves the required lift and centralization.
\end{proof}

\begin{proposition}[radial tameness for completed graded surface cones]
\label{prop:graded-cone-tame}
In the situation of Lemma~\ref{lem:formal-torus-lift}, assume the
positive grading is effective, so that its occurring degrees
have greatest common divisor one.  Every extension to
$\operatorname{Frac}(B)$ of the radial divisorial valuation of
$\operatorname{Frac}(A)$ is tame.  Thus a normal surface germ
whose completed resolution along its exceptional curve is the
completion of the zero section in a negative line bundle over
a smooth proper curve has no wild inertia at that exceptional
valuation in any finite cover \'etale on the punctured germ.
\end{proposition}
\begin{proof}
The lifted torus commutes with $G$, so the cover inherits a grading: the weight vectors of $B$ form a finite graded $R$-algebra $S$ with completion $B$ and $S^G=R$. The radial valuation is the lowest weight. Its ramification index divides the degree $n$ of the isogeny, which is prime to $p$, and its residue field is a field of torus invariants on which $G$ acts with the invariants of the base as fixed field. So the residue extension is separable, and the valuation is tame.

Let $\widetilde T=E^0$ be the lifted torus, acting on $A$ with
weights $n$ times the original weights.  The finite-dimensional
quotients $B/\mathfrak m_A^rB$ are rational torus
representations.  Exactness of weight spaces lets us lift a
finite weight basis of $B/\mathfrak m_AB$ compatibly through
all these quotients.  We obtain eigenvectors $b_1,\ldots,b_s$
which generate the finite $A$-module $B$ by Nakayama's lemma.
If $w_j$ is the weight of $b_j$, projection of an expression
$b=\sum a_jb_j$ to a weight $d$ shows that every eigenvector
of weight $d$ is an $R$-linear combination of these $b_j$.
The coefficient of $b_j$ is the homogeneous component of
$a_j$ with torus weight $d-w_j$, which lies in $R$.

It follows that the direct sum $S$ of the weight spaces in $B$
is a finite graded $R$-algebra and that its weights are bounded
below.  A nonzero element of negative weight would have powers
of arbitrarily negative weight, contradicting this bound and
the fact that $B$ is a domain.  Thus $S$ is nonnegatively graded.
Its degree-zero part is a finite-dimensional domain over the
algebraically closed field $k$, hence equals $k$.
The same eigenvector expansions identify $B$ with the product
of its nonnegative weight spaces: the weight filtration and
the maximal-ideal filtration are cofinal because $S$ is finite
over the positively graded ring $R$.  In particular, $B$ is
the completion of $S$ at its positive ideal.

The group $G$ commutes with $\widetilde T$, hence preserves $S$
and every weight space.  Since $B^G=A$, taking weight spaces
gives $S^G=R$.  Put $L_0=\operatorname{Frac}(S)$ and
$K_0=\operatorname{Frac}(R)$.  Then $L_0/K_0$ is Galois with
group $G$: the action is faithful because $S$ is dense in $B$,
and invariants of the fraction field are fractions of invariants.

Let $g$ be the greatest common divisor of the positive weights
occurring in $S$.  Lowest weight divided by $g$ defines the
radial discrete valuation on $L_0$, and also on
$\operatorname{Frac}(B)$ by the completed weight expansion.
It is preserved by $G$.  Its restriction to the base radial
valuation has ramification index
\[
 e=n/g.
\]
Indeed, the weights of $R$ in $S$ are $n$ times its effective
original weights.  Thus $g\mid n$, and $e$ is prime to $p$.
The residue field of the radial valuation on $L_0$, or on the
completed fraction field, is the field of fractions of
homogeneous expressions of equal degree; equivalently it is
$L_0^{\widetilde T}$.  On the base it is
$K_0^{\mathbb G_m}$.  Since the two actions commute,
\[
 \bigl(L_0^{\widetilde T}\bigr)^G
   =\bigl(L_0^G\bigr)^{\widetilde T}
   =K_0^{\mathbb G_m}.
\]
The residue extension is therefore separable, being an extension
of a fixed field under a finite group.  The exhibited valuation
is $G$-invariant; transitivity of $G$ on prolongations in the
Galois extension shows it is the only prolongation.  Its
prime-to-$p$ ramification index and separable residue extension
prove tameness.

For the final assertion, a negative line bundle $M$ on a smooth
proper curve $C$ has section ring
$R=\bigoplus_{d\geq0}H^0(C,M^{-d})$.  This is a finitely
generated normal ring.  Finite generation follows from ampleness
of $M^{-1}$; normality follows by intersecting the corresponding
divisorial valuation rings inside $k(C)(t)$.  The functions on
the formal zero-section neighborhood are
$\prod_{d\geq0}H^0(C,M^{-d})$, which is the completion of $R$
at its positive ideal.  For a proper normal surface contraction,
degree-zero formal functions identifies this ring with the
completed local ring downstairs: the exceptional-ideal and
maximal-ideal topologies on the resolution are cofinal
\cite[Theorem 30.20.5, tag 02OC]{Stacks}.
Its radial valuation is exactly the valuation of $C$.
The degrees are effective since all sufficiently large degrees
have nonzero sections.  A finite cover of the original
punctured germ pulls back to a disjoint union of connected
finite covers of this completed puncture.  Each is dominated
by a Galois cover, to which the preceding argument applies.
The formal line-bundle identification supplies a common genuine
completed boundary DVR $k(C)[[t]]$: both the original boundary
DVR and the radial DVR on the vertex completion have this
completion, compatibly with the maps from their function fields.
We do not identify vertex completion with DVR completion.
Completion preserves the ramification index and separability
of the residue extension in a finite extension of excellent
DVRs.  Testing the cover over this common complete DVR therefore
descends tameness to the original boundary valuation.
The same argument applies when
we identify the completed resolved germ with this formal
line-bundle neighborhood.
\end{proof}
\paragraph{Formal neighborhoods over a complete base.}
The formal arguments below also apply to a regular resolution over a complete excellent local $k$-algebra. Here smoothness is used on the formal neighborhood of the smooth Cartier curve. To see the precise local meaning, choose an affine open $V\subset C$ with an \'etale coordinate $V\to\mathbb A^1_k$ and trivial conormal line. Its nilpotent thickenings are affine \cite[tag~06AD]{Stacks}. Lift the coordinate compatibly through their surjective rings of sections, and use formal \'etaleness \cite[tag~02HM]{Stacks} to lift $\OO_V$ into their inverse limit. A lift $t$ of the conormal generator then gives a continuous homomorphism
\[
\OO_V[[t]]\longrightarrow\widehat\OO_Y|_V.
\]
It is an isomorphism on each associated graded piece, since $C$ is Cartier, and therefore an isomorphism by completeness. Thus local lifting and derivation calculations use the rank-two sheaf of continuous differentials and its tangent--normal sequence. They apply equally to this formal neighborhood and to that of a smooth surface of finite type. For a resolution obtained by completing a finite-type germ, the formal neighborhood along the exceptional curve is the same one, because the exceptional-ideal and maximal-ideal topologies are cofinal. This observation justifies the applications below to completed resolutions, including the diagonal in the symmetric-square construction.

\subsection{Finite formal cone covers and linearization}

We unify formal linearization, finite formal cone covers, formal retractions, and finite-jet retractions into a single lifting and algebraization statement.

\begin{proposition}[Formal cone covers, linearization, and wild-inertia bounds]\label{prop:unified-cone-cover}
Let $C$ be a smooth proper connected curve of genus $g$ in a smooth surface $Y$ over an algebraically closed field $k$ of characteristic $p>0$ (or in a regular resolution over a complete excellent local $k$-algebra as above). Write $I=\OO_Y(-C)$, $C_n=(C,\OO_Y/I^n)$, $N=N_{C/Y}=(I/I^2)^\vee$ with $C^2=-d<0$, and let $e_Y\in H^1(C,T_C\otimes N^{-1})$ be the class of the square-zero extension $0\to N^{-1}\to\OO_{C_2}\to\OO_C\to 0$. Let $h\colon C'\to C$ be a finite morphism of smooth proper connected curves of degree $m$, put $N'=h^*N$ and $V=\operatorname{Tot}(N')$, and fix $r\in\{1,2,3,\dots\}\cup\{\infty\}$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Suppose either $r=1$ and $h^*e_Y=0$ in $H^1(C',h^*T_C\otimes N'^{-1})$, or $2\le r\le\infty$ and $C_r$ retracts over $k$ onto $C$ (with $C_\infty:=\widehat Y_C$). Assume further that
\begin{align}
 H^1(C',N'^{\,1-n})&=0 &&(n\ge 2),\label{eq:cone-normal}\\
 H^1(C',h^*T_C\otimes N'^{-n})&=0 &&(n\ge \max(2,r)\text{ if }r<\infty).\label{eq:cone-tangent}
\end{align}
Then there exists a finite locally free formal morphism $\phi\colon \widehat V_{C'}\to\widehat Y_C$ of rank $m$ restricting to $h$ on $C'$ and inducing the identity conormal map $h^*N^{-1}\xrightarrow{\sim}N'^{-1}$ (normal ramification index~$1$). Moreover:
\begin{itemize}
\item if $r=1$ and $h=\mathrm{id}_C$, then $\phi$ is a formal isomorphism $\widehat V_C\xrightarrow{\sim}\widehat Y_C$;
\item if $r=\infty$, then $\phi$ factors through an isomorphism $\widehat V_{C'}\xrightarrow{\sim}\widehat Y_C\mathbin{\widehat\times}_C C'$ over $C'$, and is radicial whenever $h$ is radicial.
\end{itemize}
\item Suppose $Y\to\Spec A$ is a projective resolution of a normal excellent surface germ, an isomorphism off the closed point, with sole reduced exceptional curve $C$. Then over $\widehat A$ any formal morphism $\phi$ as in \textup{(a)} algebraizes to a finite locally free morphism $Z\to Y_{\widehat A}$ of rank $m$ with $Z$ regular and integral. Its Stein ring $B=H^0(Z,\OO_Z)$ is a complete normal local $\widehat A$-algebra of fraction-field degree $m$ isomorphic to the completed section cone
\[
 B\simeq \widehat{\bigoplus_{j\ge 0} H^0(C',N'^{-j})},
\]
and $Z\to\Spec B$ is a resolution whose exceptional curve defines the radial valuation of $B$, extending the valuation of $C$.
\item In the setting of \textup{(b)}, the full image of the wild inertia of $C$ in $\pi_1(U)$ (as well as over the strict henselization and completion of $A$) is finite of order at most $m$. If in addition $r=\infty$ and $h$ is a relative Frobenius morphism, then every finite normal generically separable cover \'etale off the closed point is tame at $C$.
\end{enumerate}
\end{proposition}

\begin{proof}
Let $J$ be the zero-section ideal of $V=\operatorname{Tot}(N')$ and $V_n=(C',\OO_V/J^n)$. We construct compatible morphisms $f_n\colon V_n\to C_n$ restricting to $h$ on $C'$ with conormal map the identity $h^*N^{-1}\xrightarrow{\sim} N'^{-1}$.

\smallskip\noindent\emph{Step 1: Base stage $f_r$ (or formal isomorphism for $r=\infty$).}
For $r=1$, affine opens of $C$ admit local $k$-algebra splittings of $\OO_{C_2}\to\OO_C$ by smoothness \cite[Tags~02H6 and~01UP]{Stacks}; their overlap differences are derivations $\OO_C\to N^{-1}$ representing $e_Y$. Pulling back by $h$ and inserting the prescribed conormal isomorphism yields local algebra homomorphisms $\OO_{C_2}\to h_*\OO_{V_2}$ whose overlap differences represent $h^*e_Y\in H^1(C',h^*T_C\otimes N'^{-1})$. Since $h^*e_Y=0$, adjusting by a coboundary produces a global $f_2\colon V_2\to C_2$. When $h=\mathrm{id}_C$, $f_2$ is an isomorphism because it is the identity on $\OO_C$ and on $I/I^2\simeq N^{-1}$.

For $2\le r\le\infty$, the retraction $C_r\to C$ base-changes along $h$ to a retraction of $W_r:=C_r\times_C C'$ (or $W_\infty:=\widehat Y_C\mathbin{\widehat\times}_C C'$) onto $C'$, which is finite locally free of rank $m$ over $C_r$. On affine opens of $C'$ trivializing $N'$, the retraction and a lift of a conormal generator identify $\OO_{W_r}$ with $\OO_{C'}[s]/(s^r)$ (or $\OO_{C'}[[s]]$ when $r=\infty$). In particular $W_2\simeq V_2$ over $C'$. If compatible $C'$-isomorphisms $W_n\simeq V_n$ have been constructed for some $2\le n<r$, the overlap transition maps have the form $s_i=a_{ij}s_j + b_{ij,n}s_j^n \pmod{s_j^{n+1}}$ over $C'$, with no tangential error; the degree-$n$ error $\{b_{ij,n}\}$ is a cocycle in $\mathcal Hom(N'^{-1},N'^{-n})=N'^{\,1-n}$, which is a coboundary by \eqref{eq:cone-normal}. By induction we obtain a $C'$-isomorphism $V_r\xrightarrow{\sim} W_r$ (and when $r=\infty$, passing to the inverse limit gives the isomorphism $\widehat V_{C'}\xrightarrow{\sim}\widehat Y_C\mathbin{\widehat\times}_C C'$ over $C'$, concluding the construction of $\phi$). For finite $r\ge 2$, composing $V_r\xrightarrow{\sim}W_r\to C_r$ yields $f_r\colon V_r\to C_r$.

\smallskip\noindent\emph{Step 2: Inductive lifting for $n\ge\max(2,r)$ when $r<\infty$.}
Given $f_n\colon V_n\to C_n\hookrightarrow Y$, the square-zero thickening $V_n\subset V_{n+1}$ has ideal $J^n/J^{n+1}=N'^{-n}$. Smoothness of $Y$ (or the local formal-coordinate structure over a complete base) gives Zariski-local lifts $V_{n+1}\to Y$ forming a torsor under $\mathcal H_n=h^*(T_Y|_C)\otimes N'^{-n}$ \cite[Tags~04FH, 04FJ, and~02H6]{Stacks}. Pulling back the tangent--normal sequence along the flat map $h$ gives
\[
 0\longrightarrow h^*T_C\otimes N'^{-n}\longrightarrow\mathcal H_n\longrightarrow N'^{\,1-n}\longrightarrow 0.
\]
By \eqref{eq:cone-normal} and \eqref{eq:cone-tangent}, $H^1(C',\mathcal H_n)=0$, so a global lift $f_{n+1}\colon V_{n+1}\to Y$ exists; it sends $I$ into $J$, hence factors through $C_{n+1}$ with the same conormal isomorphism. Passing to the inverse limit gives $\phi\colon\widehat V_{C'}\to\widehat Y_C$. When $h=\mathrm{id}_C$, each $f_n$ is an isomorphism on associated graded pieces $J^j/J^{j+1}\simeq I^j/I^{j+1}$ ($0\le j<n$), hence an isomorphism $V_n\xrightarrow{\sim}C_n$, so $\phi$ is a formal isomorphism. In general, choosing local normal parameters $t$ for $I$ and $s$ for $J$, $\phi^*(t)$ is a unit times $s$ (normal ramification index~$1$); lifting a local free basis of $h$ of rank $m$ and reducing modulo powers of $t$ shows by completeness and $t$-torsion-freeness that $\phi$ is finite locally free of rank $m$.

\smallskip\noindent\emph{Step 3: Algebraization and Stein cone ring.}
Replace $A$ by $\widehat A$. Since the $\mathfrak m_A$-adic and $I$-adic topologies on $Y$ are cofinal, $\phi$ defines a compatible system of finite algebras on $Y\times_A A/\mathfrak m_A^n$, which algebraizes by Grothendieck existence \cite[Lemma~30.28.2, Tag~09ZT]{Stacks} to a finite morphism $Z\to Y$. Flatness, rank~$m$, and regularity hold along the closed fibre by faithful flatness of completed local rings, and hence everywhere on $Z$ because $Z\to\Spec A$ is proper and $A$ is excellent; connectedness of the closed fibre $C'$ makes $Z$ connected and therefore integral. Proper coherent cohomology makes $B=H^0(Z,\OO_Z)$ finite over $A$, and formal functions \cite[Lemma~30.20.6, Tag~087U]{Stacks} identify
\[
 B\simeq H^0(\widehat V_{C'},\OO)=\prod_{j\ge 0} H^0(C',N'^{-j}),
\]
which is the positive-ideal completion of the finitely generated normal graded section ring $\bigoplus_{j\ge 0}H^0(C',N'^{-j})$ of the ample bundle $N'^{-1}$. Thus $B$ is a complete normal local domain, $A\to B$ is finite injective of fraction-field degree $m$ (by flat base change of $H^0$ to $\Frac A$), $Z\to\Spec B$ is an isomorphism over the puncture, and the valuation of $C'$ is the radial valuation of $B$.

\smallskip\noindent\emph{Step 4: Wild-inertia bound and radicial tameness.}
Work first over $\widehat A$. Every finite \'etale cover of the puncture of $\widehat A$ pulls back to one of the puncture of $B$, which is tame at the radial valuation $w$ of $B$ by Proposition~\ref{prop:graded-cone-tame}. Let $K\subset L$ be the extension of completed divisorial fraction fields at $C$ and $C'$; then $[L:K]\le m$. Factoring $L/K$ into its maximal separable subextension and a purely inseparable extension (which identifies absolute Galois groups, inertia groups, and pro-$p$ wild inertia subgroups), compatible choices in a separable closure give $I_L=I_K\cap G_L$ and $P_L=P_K\cap G_L$ by \cite[Lemma~58.13.5, Tag~0BUA]{Stacks}. Since every punctured cover of $\widehat A$ kills $P_L$, the full image of $P_K$ in $\pi_1(U_{\widehat A})$ is a quotient of a set of at most $[P_K:P_K\cap G_L]\le[L:K]_{\mathrm{sep}}\le m$ cosets, hence is finite of order at most $m$. When $r=\infty$ and $h$ is a relative Frobenius of degree $q$, the retraction supplies a common normal parameter $t$ and $K=k(C)((t))\subset L=k(C')((t))$ is purely inseparable, so $P_L=P_K$ and every cover is tame at $C$ (including residue separability). For an uncompleted germ or its strict henselization, base change to $\widehat A$ preserves the completed divisorial DVR at $C$ \cite[Lemma~54.11.1, Tag~0BG5]{Stacks}, descending the bound and tameness to the original valuation.
\end{proof}

\begin{lemma}[killing a degree-zero obstruction]
\label{lem:torsion-first-obstruction}
Let $C/k$ be a smooth proper connected curve over an
algebraically closed field of characteristic $p>0$, let
$L$ be a torsion line bundle of degree zero, and let
$e\in H^1(C,L)$.  There is a finite map $h:C'\to C$,
obtained by a sequence of finite \'etale covers and relative
Frobenius morphisms, such that $h^*L\simeq\mathcal O_{C'}$
and $h^*e=0$.  If the product of the \'etale degrees is $s$
and the product of the Frobenius degrees is $q$, then
\[
             \deg h=qs,\qquad g(C')-1=s(g(C)-1).
\]
The Frobenius degree can be increased arbitrarily after
these two vanishing properties have been achieved.
\end{lemma}

\paragraph{Proof idea.} First trivialize the line bundle by separating its prime-to-characteristic and characteristic-power torsion. The remaining class lies in ordinary first cohomology, where Frobenius and an Artin--Schreier cover remove its nilpotent and fixed parts.

\begin{proof}
Write the order of $L$ as $ap^b$, with $(a,p)=1$.
Pull back first by relative Frobenius of degree $p^b$;
with the necessary $k$-twists, this raises the line bundle
to its $p^b$-th power.  Its order now divides $a$.
A trivialization of its $a$-th power defines a finite
\'etale $\mu_a$-torsor on which it trivializes, by
\cite[Lemmas 59.28.1 and 59.28.5, section 03PK]
{Stacks}.  Choose a connected component of this
torsor.  We have reduced the assertion to killing one class
in $H^1(D,\mathcal O_D)$ for a smooth proper connected curve
$D$.

Let $F$ denote the semilinear Frobenius on this finite
dimensional space.  Since $k$ is perfect, the images of
$F^r$ are $k$-subspaces.  For sufficiently large $r$ the
images stabilize, and the space is the direct sum of a
nilpotent part and a part on which $F$ is bijective.
Pullback by an appropriate relative Frobenius kills the
nilpotent part of our class.  We explain why the remaining
part is a $k$-linear combination of Frobenius-fixed classes.

On an $r$-dimensional bijective semilinear space, write
$F(x)=A x^{[p]}$ with $A$ invertible.  The polynomial map
$F-1$ is \'etale, with Jacobian $-I$.  Its kernel has
$p^r$ points: after multiplying the equations by $A^{-1}$
they are $x_i^p$ minus linear forms, whose relatively
prime leading monomials give the basis
$\prod x_i^{e_i}$, $0\leq e_i<p$, for the quotient algebra.
This is also the exact calculation in
\cite[Lemma 59.63.2, section 0A3J]{Stacks}.
An $\mathbb F_p$-basis of this kernel is $k$-linearly
independent.  Indeed a shortest normalized $k$-linear
relation, after applying $F$ and subtracting, would give
a shorter one unless all its coefficients lie in
$\mathbb F_p$, contradicting independence over that field.
The fixed vectors therefore form a $k$-basis of the
bijective part.

By the Artin--Schreier exact sequence, each such fixed
class in $H^1(D,\mathcal O_D)$ is the image of a
$\mathbb Z/p\mathbb Z$-torsor on $D$; see
\cite[section 59.63, tag 0A3J]{Stacks}.
Pullback to that finite \'etale torsor kills its class.
A connected component of the fibre product of the
finitely many torsors kills every basis class and hence
the chosen $k$-linear combination.  This proves the
vanishing assertion.  All Frobenius maps here mean
$k$-linear relative Frobenius maps from the inverse
Frobenius twist; the usual semilinear notation records
the induced action under the corresponding scalar twists.
Relative Frobenius preserves the genus, and an \'etale
map of degree $s_i$ multiplies $g-1$ by $s_i$.
Multiplying these identities proves the displayed
formulas.  Further Frobenius pullbacks preserve a zero
class and a trivial line bundle.
\end{proof}

\begin{corollary}[Numerical and retraction criteria for tameness and finite wild inertia]\label{cor:numerical-criteria}
Let $Y\to S$ be a projective resolution of a normal excellent surface germ over an algebraically closed field $k$ of characteristic $p>0$, isomorphic off the closed point, with sole reduced exceptional curve a smooth proper connected curve $C$ of genus $g$ and square $C^2=-d<0$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item \emph{Formal linearization.} If $H^1(C,T_C\otimes N^{-n})=0$ for all $n\ge 1$ and $H^1(C,N^{1-n})=0$ for all $n\ge 2$---in particular if $d>\max\{0,4g-4\}$---then $\widehat Y_C\simeq\widehat{\operatorname{Tot}(N)}_C$ and every finite normal cover \'etale off the closed point is tame at $C$.
\item \emph{Formal retraction.} If $\widehat Y_C$ retracts over $k$ onto $C$ (in particular if a neighborhood of $C$ admits a morphism $f\colon Y\to B$ to a smooth curve with $f|_C$ \'etale), then every such cover is tame at $C$, for any $d>0$.
\item \emph{Finite-jet retraction.} If $C_r$ retracts onto $C$ for an integer $r\ge 2$ with $rd>2g-2$ (for instance $r=2$ with $e_Y=0$ and $d>\max\{0,g-1\}$), then for any power $q=p^a$ satisfying $qd>2g-2$ and $q(rd-2g+2)>2g-2$, the full wild-inertia image at $C$ has order at most $q$.
\item \emph{Degree threshold and torsion equality.} If $d>\max\{0,2g-2\}$, then for any power $q=p^a$ satisfying $q(d-2g+2)>2g-2$ and $qd>2g-2$, the full wild-inertia image at $C$ has order at most $q$. If $g\ge 2$, $d=2g-2$, and $\omega_C\otimes N_{C/Y}$ is torsion (in particular if the germ is $\Q$-Gorenstein of any Cartier index), then the full wild-inertia image at $C$ is finite.
\end{enumerate}
All conclusions hold for the local germ, its strict henselization, and its completion.
\end{corollary}
\begin{proof}
We check the vanishing hypotheses of Proposition~\ref{prop:unified-cone-cover} via Serre duality \cite[Tags~0BS2 and~0BS6]{Stacks}, using $\deg\omega_C=2g-2$.

For (i), $\deg(\omega_C^{\otimes 2}\otimes N^n)=4g-4-nd<0$ ($n\ge 1$) and $\deg(\omega_C\otimes N^{n-1})=2g-2-(n-1)d<0$ ($n\ge 2$) whenever $d>\max\{0,4g-4\}$; Proposition~\ref{prop:unified-cone-cover} with $r=1$ and $h=\mathrm{id}_C$ gives formal linearization, and Proposition~\ref{prop:graded-cone-tame} gives tameness.

For (ii), if $f|_C\colon C\to B$ is \'etale then it is formally \'etale \cite[Tag~04FF]{Stacks}, so the identity on $C$ lifts uniquely to compatible maps $C_n\to C$ whose limit is a formal retraction $\widehat Y_C\to C$. Choosing $q=p^a$ with $qd>2g-2$ and letting $h\colon C^{(-a)}\to C$ be relative Frobenius of degree $q$, we have $\deg(N'^{\,1-n})=qd(n-1)>2g-2$ for all $n\ge 2$, so Proposition~\ref{prop:unified-cone-cover}(a)--(c) with $r=\infty$ yields tameness.

For (iii), take $h\colon C^{(-a)}\to C$ of degree $q$. For $n\ge 2$ we have $\deg(N'^{\,1-n})=qd(n-1)>2g-2$, and for $n\ge r$ we have $\deg(h^*T_C\otimes N'^{-n})=q(nd-2g+2)\ge q(rd-2g+2)>2g-2$, so Proposition~\ref{prop:unified-cone-cover} gives the bound $q$. For (iv) with $d>\max\{0,2g-2\}$, the same relative Frobenius of degree $q$ kills $H^1(C',h^*T_C\otimes N'^{-n})$ for all $n\ge 1$ (since $q(d-2g+2)>2g-2$) and $H^1(C',N'^{\,1-n})$ for $n\ge 2$, so $h^*e_Y=0$ automatically and Proposition~\ref{prop:unified-cone-cover} with $r=1$ applies.

Finally, when $g\ge 2$, $d=2g-2$, and $L=T_C\otimes N^{-1}=(\omega_C\otimes N)^{-1}$ is torsion of degree zero, Lemma~\ref{lem:torsion-first-obstruction} produces $h\colon C'\to C$ of degree $qs$ (with $q>1$ after composing with one extra relative Frobenius) such that $h^*e_Y=0$ and $2g(C')-2=s(2g-2)=sd$. For $n\ge 2$, both $h^*T_C\otimes N'^{-n}$ and $N'^{\,1-n}$ have degree $qs(n-1)d>sd=2g(C')-2$, so Proposition~\ref{prop:unified-cone-cover} applies. If $mK_S$ is Cartier, writing $K_Y=f^*K_S+aC$ gives $a=-1-(2g-2)/d=-2$ by adjunction, so $\OO_Y(m(K_Y+2C))|_C\simeq (\omega_C\otimes N)^{\otimes m}\simeq\OO_C$ is trivial.
\end{proof}

\subsection{An obstruction to every finite cone cover}

The finite-cone criteria have a converse obstruction when the
first-neighborhood class is persistent under Frobenius. The point
is that allowing transverse ramification does not avoid this class.

\begin{proposition}[A persistent first neighborhood]
\label{prop:persistent-neighborhood}
Let $k$ be algebraically closed of characteristic $p>0$, and let
$C$ be a smooth connected projective curve of genus $g\ge2$ in
a smooth surface $Y$. Put $N=N_{C/Y}$ and $d=-\deg N$, and assume
$0<d<2g-2$. Let
\[
 e_Y\in H^1(C,T_C\otimes N^{-1})
\]
be the class of the square-zero first neighborhood
$0\to N^{-1}\to\mathcal O_Y/I_C^2\to\mathcal O_C\to0$.
Suppose that every absolute Frobenius pullback of $e_Y$ is nonzero.
Then there is no finite surjective adic morphism
\[
 \phi:\widehat{\operatorname{Tot}(N')}_{C'}
                   \longrightarrow\widehat Y_C
\]
for any smooth connected projective curve $C'$ and line bundle
$N'$ on it. Neither separability of the induced curve map nor any
restriction on transverse ramification is assumed.
The Frobenius hypothesis holds in particular if
\[
e_Y\ne0,\qquad p(2g-2-d)>2g-2.
\]
\end{proposition}

\begin{proof}
Suppose that such a $\phi$ exists. On the cone, its leading normal coefficient splits the pulled-back first neighbourhood, so $h^*e_Y=0$ for the curve map $h$; the lower-order corrections vanish because the line bundles involved have negative degree. But a class in $H^1$ of a line bundle of negative degree that survives every Frobenius pullback survives every finite map of curves, since a separable pullback is injective on such $H^1$. That injectivity is proved first, by Galois descent. The persistence of Frobenius-persistent classes under finite curve maps also follows from Brenner's affine-torsor criterion \cite[Proposition~2.1, author version pp.~5--6]{Brenner2006}.

We first prove the curve-theoretic fact that will be needed.
If $\deg L<0$ and $a:C''\to C$ is finite separable, then
$a^*:H^1(C,L)\to H^1(C'',a^*L)$ is injective.
Pass to a finite Galois closure and normalize $C$ in it, obtaining
a smooth projective curve and a finite Galois map $b:D\to C$.
If the extension
\[
 0\longrightarrow L\longrightarrow V\longrightarrow\mathcal O_C
                         \longrightarrow0
\]
representing a class splits after $a$, it splits after $b$.
The latter splitting is unique, since $H^0(D,b^*L)=0$, and is
therefore fixed by the Galois group. Normality gives
$(b_*\mathcal O_D)^G=\mathcal O_C$. In a local free basis of $V$,
an invariant section of $b^*V$ consequently descends coefficient
by coefficient. The descended section maps to $1$, and splits
the original extension. This proves injectivity without dividing
by the degree, even under wild ramification.

Any finite map of smooth curves over the perfect field $k$ factors
as a separable map followed by a Frobenius, allowing the usual
Frobenius twist. On function fields, take the largest $r$ for
which the image of $k(C)$ lies in $k(C')^{p^r}$ and take its
$p^r$th roots. The resulting embedding is separable; it extends
to the proper smooth curves. As a map of underlying schemes it
gives $h=F_C^r\circ a$, where $a$ can be semilinear over the
base-field Frobenius. Twisting the $k$-structure makes $a$ a
$k$-morphism without changing the cohomology argument. Thus a
class in $H^1(C,L)$ surviving every Frobenius pullback cannot be
killed by any finite curve map: apply the separable injectivity
just proved to $F_C^{r*}L$, still of negative degree.
This conclusion also follows from the rank-one case of Brenner's
affine-torsor criterion
\cite[Proposition~2.1, author version pp.~5--6]{Brenner2006},
which holds over arbitrary algebraically closed fields.

Suppose that $\phi$ exists. Its restriction $h:C'\to C$ is finite
surjective; write $m=\deg h$. Let $J$ be the ideal of the zero
section in the cone. Since $\phi$ is adic, $\phi^*I_C$ has radical
$J$. Both formal surfaces are regular. In their regular local
rings, unique factorization then says that a pulled-back equation
of $C$ is a unit times the $e$th power of an equation of $C'$, for
one integer $e\ge1$. Indeed every prime divisor in its support is
$C'$; the exponent is its valuation at the generic point and the
remaining factor is a unit. Thus, as Cartier divisors,
\[
 \phi^*C=eC',\qquad (N')^{\otimes e}\simeq h^*N,
 \qquad \deg N'=-\frac{md}{e}.
\]
This use of adicity excludes a horizontal component in the inverse
image of $C$.

Write $C'_n$ for the closed subscheme defined by $J^n$.
The map on $C'_e$ factors through $C$. It equals the composite
of the cone retraction $C'_e\to C'$ and $h$, as follows.
The two maps agree on $C'_1=C'$. If they agree through $C'_n$,
their difference on the next square-zero step is a section of
\[
 \operatorname{Hom}(h^*\Omega_C^1,J^n/J^{n+1})
                  =h^*T_C\otimes(N')^{-n};
\]
this is the difference-of-lifts description
\cite[Lemma~37.9.5, Tag~04FJ]{Stacks}.
For $1\le n<e$ its degree is
\[
              m\left(-(2g-2)+\frac{nd}{e}\right)<0.
\]
It therefore has no nonzero global section. Induction proves the
claim, including the vacuous case $e=1$.

Now restrict $\phi$ to $C'_{e+1}$. Since $2e\ge e+1$, it factors
through $C_2$, the first neighborhood of $C$. The leading normal
coefficient gives an isomorphism
\[
 \lambda:h^*N^{-1}\xrightarrow{\sim}J^e/J^{e+1}
                                  =(N')^{-e}.
\]
Choose local algebra splittings
$\sigma_i:\mathcal O_C\to\mathcal O_{C_2}$; smoothness of $C$
gives these locally, by \cite[Tag~02H6]{Stacks}.
Their differences are derivations represented by a \v{C}ech cocycle
$c_{ij}$ for $e_Y$. Let $r:C'_{e+1}\to C'$ be the cone retraction.
By the preceding claim, the differences
\[
 \delta_i=\phi^*\sigma_i-r^*h^*
\]
take values in $J^e/J^{e+1}$ and are derivations. The assertion
about derivations follows directly from the product rule, since
$(J^e/J^{e+1})^2=0$. On overlaps they satisfy
\[
                  \delta_i-\delta_j=\lambda\,h^*c_{ij}.
\]
Thus $h^*e_Y$ is a coboundary in
$H^1(C',h^*(T_C\otimes N^{-1}))$. But
$\deg(T_C\otimes N^{-1})=d-(2g-2)<0$, so its vanishing
contradicts the first paragraph. This proves the obstruction for
every $e$, including multiples of $p$.

To prove the sufficient condition, set $L=T_C\otimes N^{-1}$ and
$a=-\deg L=2g-2-d>0$. For absolute Frobenius $F$ on a smooth
curve over the perfect field $k$, the differential has kernel
$\mathcal O_C^p$. In a function field this follows by a separating
parameter and the $p$-basis calculation; any rational $p$th root
of a regular function is regular by normality. Therefore
\[
            F_*\mathcal O_C/\mathcal O_C
                                  \hookrightarrow F_*\Omega_C^1.
\]
Tensor the exact sequence defining the quotient by $L$.
The cohomology sequence and projection formula show that the kernel
of $H^1(C,L)\to H^1(C,L^{\otimes p})$ is the image of a space
that embeds into
\[
                      H^0(C,\Omega_C^1\otimes L^{\otimes p}).
\]
If $pa>2g-2$, this space is zero by its negative degree.
The same inequality holds after replacing $L$ by
$L^{\otimes p^r}$ for every $r\ge0$. All successive Frobenius
pullbacks are injective, so every nonzero $e_Y$ persists.
\end{proof}

This is a conditional obstruction to a particular finite-cover
construction. It neither constructs a contracted algebraic germ
with the specified class nor implies that its exceptional wild
inertia is infinite. The finite generation of local fundamental
groups, \cite{LocalFG}, is compatible with the obstruction.

\begin{proof}[Proof of Theorem~\ref{thm:A}]
Parts~\textup{(i)} and~\textup{(ii)} follow from Proposition~\ref{prop:graded-cone-tame}, Proposition~\ref{prop:unified-cone-cover}, and Corollary~\ref{cor:numerical-criteria}. Part~\textup{(iii)} is Proposition~\ref{prop:persistent-neighborhood}.
\end{proof}

\section{Fierce characteristic-two covers over one smooth exceptional curve}\label{sec:char2}

\subsection{A wildly ramified cyclic cover with one smooth exceptional curve}

\begin{example}[failure of automatic radial tameness]
\label{ex:wild-swap-cover}
Let $k$ be any algebraically closed field of characteristic $2$, and
let $C/k$ be a smooth projective connected curve of genus $g\geq2$.
There is a complete excellent normal local $k$-domain $R$ of dimension
two, with residue field $k$, and a projective regular resolution
\[
\pi_R:Y_R\longrightarrow\operatorname{Spec}R
                                                        \label{eq:D-WS-1}
\]
whose reduced exceptional divisor is a single smooth curve $D$ of
genus $g$ and square $D^2=1-g$. Its puncture
$U=\operatorname{Spec}R\smallsetminus\{\mathfrak m_R\}$ has a connected
finite \'etale $\mathbb Z/2$-torsor which is not radially tame along
$D$. In the corresponding extension of divisorial discrete valuation
rings, the ramification index is $1$ and the residue extension is
purely inseparable of degree $2$. The cover does not extend to a
finite \'etale cover of $Y_R$.

Consequently one smooth positive-genus exceptional curve does not
force radial tameness. This is consistent with the finite generation
proved in \cite{LocalFG}, whose proofs do
not control this ramification.
\end{example}

\begin{proof}
The cover is the quotient map $C\times C\to\operatorname{Sym}^2C$ in characteristic two, localized at the image $D$ of the diagonal, along which its residue extension is the relative Frobenius. The curve $D$ has negative square and is contracted by the nef and big line bundle $H+2D$, which is semiample by Keel's criterion \cite{Keel1999}; completing at the contracted point gives $R$ and the torsor.

Put $W=C\times C$, let $\sigma$ interchange the two factors, and let
\[
f:W\longrightarrow Y=\operatorname{Sym}^2 C
\]
be the degree-two quotient. Write $\Delta\subset W$ for the diagonal
and $D\subset Y$ for its reduced image. We include the local
calculation because ramification index alone does not detect the
wild ramification here.

At a point $(c,c)$, choose the same uniformizer on both factors.
The completed local quotient is
\begin{equation}
 \begin{aligned}
 k[[x,y]]^{\langle\sigma\rangle}&=k[[u,v]],
       &u=x+y,\quad v=xy,\\
 k[[x,y]]&=k[[u,v]][x]/(x^2+ux+v).
 \end{aligned}                                           \label{eq:D-WS-3}
\end{equation}
The symmetric-power-series identity follows from the elementary
symmetric-polynomial identity by completion; the two adic topologies
are cofinal by the displayed monic relation. Finite-group invariants
commute with this flat completion, since they are the kernel of the
finite collection of maps $\sigma-1$. The right-hand presentation is
finite free with basis $1,x$ and identifies the complete local rings.
Away from $\Delta$ the constant group $\mathbb Z/2$ acts freely, so
the quotient is \'etale there. These descriptions show that $Y$ is a
smooth projective surface and that $f$ is finite flat of degree two.

The equation of $D$ is $u=0$, whereas that of $\Delta$ is $x+y=0$.
In particular
\begin{equation}
       f^*D=\Delta,\qquad
       f_\Delta:\Delta\longrightarrow D
       \text{ is relative Frobenius of degree }2.
                                                        \label{eq:D-WS-4}
\end{equation}
Indeed modulo $u$ the map is $k[[v]]\to k[[x]]$, $v\mapsto x^2$.
The same description of the generic residue fields identifies $D$
with the Frobenius twist of $C$; thus $D$ is smooth of genus $g$.

We construct the contracting line bundle on $Y$ itself. Choose an
effective canonical divisor $K_C=\sum_c n_c c$, and let
$X_c=\{c+z:z\in C\}\subset\operatorname{Sym}^2C$. Define
\begin{equation}
                  H=\sum_c n_c X_c,\qquad L=H+2D.
                                                        \label{eq:D-WS-5}
\end{equation}
Each $X_c$ is Cartier on the smooth surface, and divisor pullback gives
\begin{equation}
            f^*H=\operatorname{pr}_1^*K_C+
                         \operatorname{pr}_2^*K_C.
                                                        \label{eq:D-WS-6}
\end{equation}
This also holds at $2c$: there $X_c$ has equation $v=0$, whose
pullback is $xy=0$. Thus this construction uses a divisor;
it does not assume descent of a line bundle through a wild quotient
from triviality of stabilizer actions. The pullback of $H$ is ample,
because $\deg K_C=2g-2>0$, and finite surjective descent of ampleness
makes $H$ ample.

The normal bundle of $\Delta$ is $T_C$. Intersection theory and
\eqref{eq:D-WS-4}, \eqref{eq:D-WS-5}, and~\eqref{eq:D-WS-6} therefore give
\[
 \begin{aligned}
 \Delta^2&=2-2g,& D^2&=1-g,\\
 H\cdot D&=2g-2,& H^2&=4(g-1)^2,\\
 L\cdot D&=0,& L^2&=4g(g-1)>0.
 \end{aligned}
\]
For every irreducible curve $B\ne D$, the two terms
$H\cdot B>0$ and $D\cdot B\geq0$ imply $L\cdot B>0$.
Hence $L$ is nef and big, with null locus exactly $D$.
Moreover
\begin{equation}
 f_\Delta^*(L|_D)
       \simeq\omega_C^{\otimes2}\otimes T_C^{\otimes2}
       \simeq\mathcal O_C.
                                                        \label{eq:D-WS-8}
\end{equation}
The finite map $f_\Delta$ is flat of degree two between smooth
curves. Applying its norm to \eqref{eq:D-WS-8} gives
$(L|_D)^{\otimes2}\simeq\mathcal O_D$. Thus $L|_D$ is semiample.

Keel \cite[Theorem~0.2, or directly Proposition~1.6 with the effective Cartier divisor $2D$]{Keel1999} now implies that $L$ is
semiample. The direct application uses $L=H+2D$ with $H$ ample;
Proposition 1.6 and its descent lemma are proved on pp.~261--264.
The related contraction of the diagonal of $C\times C$ by
$\omega_{C\times C}(2\Delta)$ is already discussed in
\cite[Section~3, Theorem~3.0 and Lemma~3.2]{Keel1999}.
We use that construction here to produce the stated wild-cover obstruction.

Take a basepoint-free positive power of $L$, its morphism to the
projective image, and its normal Stein factor. This gives a
projective birational morphism
\begin{equation}
                  \pi:Y\longrightarrow X
                                                        \label{eq:D-WS-9}
\end{equation}
to a normal projective surface, with $\pi_*\mathcal O_Y=\mathcal O_X$.
Its contracted curves are exactly the curves of $L$-degree zero,
so $D$ is the only one. Birationality follows equally from bigness
and the normal Stein factor. Proper birational quasi-finite maps
to a normal scheme are isomorphisms; thus $\pi$ is an isomorphism
off $D$. Its connected fibres show that the set-theoretic fibre
over $x=\pi(D)$ is exactly $D$.

Apply Stein factorization once more, now to $\pi f$:
\[
 W\xrightarrow{\rho} Z\xrightarrow{h}X.
\]
Here $Z$ is normal, $h$ is finite of generic degree two, and
$\rho$ has geometrically connected fibres; see
\cite[Tag~03H0, Stein factorization]{Stacks}. Over $X\smallsetminus\{x\}$ this is the original
finite map $f$, so $\rho$ is an isomorphism there and $h$ is a
$\mathbb Z/2$-torsor there. The set-theoretic fibre of $\pi f$
over $x$ is $\Delta$. It is connected and surjects onto the finite
set $h^{-1}(x)$, so that set consists of a single point $z$.

Set
\[
 R=\widehat{\mathcal O}_{X,x},\qquad
       A=\widehat{\mathcal O}_{Z,z}.
\]
The local rings before completion are excellent normal local
domains essentially of finite type over $k$. Their completions
are normal local domains; in particular they do not split into
several branches. These are the normal-completion consequences
of excellence in \cite[Tags~07QS, 0C23, and~0C22]{Stacks}. Since $z$ is the unique point above $x$,
completion of the finite algebra gives exactly the local
$R$-algebra $A$, rather than a product of several completions.
The degree remains two. The involution extends through Stein
factorization and completion, and its invariants are $R$:
flat completion commutes with the kernel defining invariants.
The finite map
\begin{equation}
 \operatorname{Spec}A\smallsetminus\{\mathfrak m_A\}
                 \longrightarrow U
                                                        \label{eq:D-WS-12}
\end{equation}
is therefore \'etale of degree two with the given involution.
Its source is a nonempty open of the integral scheme
$\operatorname{Spec}A$, hence is connected. Thus \eqref{eq:D-WS-12} is
a connected $\mathbb Z/2$-torsor, not a cover which splits after
completion.

Base change of \eqref{eq:D-WS-9} to $\operatorname{Spec}R$ gives \eqref{eq:D-WS-1}.
The completion map is regular by excellence. Its finite-type
base changes are regular, and a regular map over a regular
scheme has regular source; see \cite[Tags~07C1 and~07QI]{Stacks}. Hence $Y_R$ is regular. Its exceptional
fibre is still the single smooth curve $D$, with the same
normal bundle and self-intersection. Similarly $W_R$ is regular.
The finite map $W_R\to Y_R$ is the normalization in the function
field of \eqref{eq:D-WS-12}. Its divisor above $D$ is still $\Delta$,
and \eqref{eq:D-WS-4} is unchanged by this base change. At their generic
points it follows that
\begin{equation}
      e(\Delta/D)=1,\qquad
      [k(\Delta):k(D)]_{\rm insep}=2.
                                                        \label{eq:D-WS-13}
\end{equation}
The full involution acts trivially on the residue field, so
the inertia group has order two. This is fierce wild
ramification: tameness also requires a separable residue
extension, not just a prime-to-characteristic ramification
index. It excludes extension of the punctured torsor to a
finite \'etale cover of $Y_R$, since the finite normal
extension is unique.

The Artin--Schreier description can be seen without an
inertia convention. In \eqref{eq:D-WS-3}, after inverting $u$, put
$w=x/u$. Then
\[
 w^2+w=\frac{v}{u^2}.
\]
The leading residue $v$ is not a square in $k(D)$: it has
valuation one at the chosen closed point of $D$. An Artin--Schreier correction
of pole order one could cancel the pole of order two only
if its leading coefficient squared to $v$; larger pole
orders produce a strictly larger uncancellable leading
pole. Thus this local equation also displays the failure
of an unramified extension.

Finally, this is genuinely an obstruction already among
$p$-cyclic classes. Normality and proper birationality give
$\Gamma(U,\mathcal O_U)=\Gamma(Y_R,\mathcal O_{Y_R})=R$.
The map $a\mapsto a^2-a$ is surjective on the strictly
henselian ring $R$. The Artin--Schreier exact sequence
therefore identifies $H^1(-,\mathbb F_2)$ on both spaces
with the Frobenius-fixed part of $H^1(-,\mathcal O)$.
The class of \eqref{eq:D-WS-12} is outside the image of
$H^1(Y_R,\mathbb F_2)\to H^1(U,\mathbb F_2)$, by
\eqref{eq:D-WS-13}. Thus finiteness of the latter cohomology group
does not force its classes to extend across $D$.
\end{proof}
\begin{corollary}[exact wild image in the symmetric-square example]
\label{cor:wild-swap-exact-image}
In Example~\ref{ex:wild-swap-cover}, let
$\Gamma_R=\pi_1(U)$ and fix a compatible geometric
divisorial basepoint at $D$. The image of its absolute
wild inertia in $\Gamma_R$ has order exactly two.
Moreover
\begin{equation}
                         d(\Gamma_R)\leq2g+2.
                                                        \label{eq:D-WE-1}
\end{equation}
Thus the example disproves automatic radial tameness
while its punctured fundamental group is finitely
generated. The assertion about order two concerns
the image of one divisorial wild-inertia subgroup;
it does not identify its normal closure.
\end{corollary}

\paragraph{Proof idea.} The symmetric-square cover already exhibits a nontrivial wild image of order two. Its source has a formal retraction, so every further punctured cover is tame there; this gives the matching upper bound and then the generator estimate.

\begin{proof}
Use the notation $W=C\times C$, $Z$, $A$ and $R$
of that example, and put
$U_A=\operatorname{Spec}A\smallsetminus\{\mathfrak m_A\}$.
The connected degree-two torsor gives a normal open
subgroup
\[
 \Gamma_A=\pi_1(U_A)\mathrel{\trianglelefteq}
                 \Gamma_R,\qquad[\Gamma_R:\Gamma_A]=2.
\]
The regular resolution $W_R\to\operatorname{Spec}A$
has sole reduced exceptional curve $\Delta\simeq C$.
The first projection $W_R\to C$ restricts to the
identity on $\Delta$, so gives a retraction of its
entire formal neighborhood. Its normal degree is
$\Delta^2=2-2g<0$. Corollary~\ref{cor:numerical-criteria}\textup{(ii)}
therefore says that every finite \'etale cover of
$U_A$ is radially tame along $\Delta$.

Let $K$ be the completed divisorial field at $D$
and $L$ the one at $\Delta$. Then $L/K$ is the
separable degree-two extension calculated in the
example. Choose their absolute Galois groups
compatibly, so $G_L\subset G_K$, and let $P_K,P_L$
be their wild inertia groups. The wild-inertia comparison in Proposition~\ref{prop:unified-cone-cover}\textup{(c)}
gives
\[
 P_L=P_K\cap G_L.
\]
The maps to the punctured fundamental groups commute
with $G_L\subset G_K$ and $\Gamma_A\subset\Gamma_R$.
Every finite quotient of $\Gamma_A$ kills $P_L$ by
the preceding formal-retraction conclusion. Thus the
full image of $P_K$ in $\Gamma_R$ has order at most
\begin{equation}
             [P_K:P_K\cap G_L]\leq[G_K:G_L]=2.
                                                        \label{eq:D-WE-4}
\end{equation}
This is a bound on the full profinite image, not just
on each quotient separately: the same fixed subgroup
$P_K\cap G_L$ is killed in all the quotients.

The residue extension in $L/K$ is purely inseparable,
so the entire Galois group $\mathbb Z/2$ is inertia.
As it is a $2$-group, it is its own wild inertia.
Consequently $P_K$ maps onto the quotient
$\Gamma_R/\Gamma_A=\mathbb Z/2$, proving that the
upper bound in \eqref{eq:D-WE-4} is attained.

Finally $\Gamma_A$ equals its radially tame quotient.
The curve $\Delta$ has genus $g$, so
Proposition~\ref{prop:one-curve-radial-tame-gen}
gives $d(\Gamma_A)\leq2g+1$. Adjoin one lift of
the generator of $\Gamma_R/\Gamma_A$ to a topological
generating tuple of $\Gamma_A$. Its closed generated
subgroup contains $\Gamma_A$ and surjects onto the
quotient, hence equals $\Gamma_R$. This proves
\eqref{eq:D-WE-1}. All inputs beyond the explicit example
are the already proved formal-retraction and tame
generator statements.
\end{proof}

\subsection{A wild cover above one low-degree positive-genus curve}

\begin{example}[Failure of universal tameness above a single smooth exceptional curve]
\label{ex:wild-genus2}
Let $k$ be algebraically closed of characteristic two.  There is
a normal affine surface $S$, with only one singular point $o$,
whose resolution has exceptional fibre one smooth genus-two
curve $C$ with $C^2=-1$, and a connected finite Galois cover
$T\to S$ with group $\mathbb Z/2\mathbb Z$ which is \'etale
over $S\smallsetminus\{o\}$ and wild at $C$.  At its unique
prolongation the ramification index is one, the residue
extension is purely inseparable of degree two, and the
different exponent is one.

We can take the following explicit hypersurfaces:
\[
 \begin{aligned}
 S&:\quad F(a,b,t)=b^2+(t^5+t^2a^2)b+a^5=0,\\
 T&:\quad H(c,d,t)=d^2+(c^4+t^3+t^4c^2)d
            +tc^5+t^2c^7+t^4c^6+t^6c^5=0,
 \end{aligned}
\]
with map
\begin{equation}
                 a=c^2+t^2c,\qquad b=t^2d+c^5.
 \label{eq:g2-M}
\end{equation}
In particular the hypothesis of formal linearity in
Proposition~\ref{prop:graded-cone-tame} cannot be discarded,
even for a Gorenstein singularity with one smooth exceptional
curve.  This example is a ramification obstruction; it is
consistent with the finite generation proved in
\cite{LocalFG}.
\end{example}

\begin{proof}
The cover is the quadratic extension $z^2+tz=x$ of the function field: an Artin--Schreier extension where $t\neq0$, which degenerates along the exceptional curve $t=0$ to the purely inseparable $\bar z^2=x$; this is why it is wild there with ramification index one. It is connected because it is a torsor whose class is a nonzero element of $H^1(\OO)$ of a family of genus-two curves. The rest is checked under the four headings below.

All polynomial calculations in this proof take place in
characteristic two.

\par\smallskip\noindent\textbf{The target and a resolution.}\quad
The polynomial $F$ is irreducible.  Indeed, over $k(t)(a)$ put
$h=t^5+t^2a^2$ and divide its quadratic equation by $h^2$.
A root would give an Artin--Schreier expression
$a^5/h^2=w^2+w$.  The left-hand side has a pole of order one
at $a=\infty$.  Every pole of a rational function $w^2+w$
has even order, a contradiction.  The derivatives are
\[
             F_a=a^4,\qquad F_b=t^2(a^2+t^3),
             \qquad F_t=bt^4.
\]
Their common zero on $S$ is only $o=(0,0,0)$.  Thus $S$ is
an integral hypersurface, regular in codimension one and
Cohen--Macaulay, hence normal by Serre's criterion
\cite[Lemma 10.157.4, tag 031S]{Stacks}.

We give an explicit proper resolution.  On $k[a,b,t]$ use
weights $(2,5,1)$, let $I_m$ be the ideal spanned by monomials
of weight at least $m$, and form
\[
 \mathcal R=\bigoplus_{m\geq0}I_m s^m.
\]
This is a finite type graded $k[a,b,t]$-algebra: it is generated
by $as,as^2$, by $bs,\ldots,bs^5$, and by $ts$.
The morphism $\operatorname{Proj}\mathcal R\to\mathbb A^3$
is proper, by the relative-Proj theorem
\cite[Lemma 31.31.4, tag 07ZW]{Stacks}, and is an
isomorphism away from the origin.  Let $Y$ be the strict
transform of $S$.  Its reduced exceptional fibre is the
weighted projective curve
\begin{equation}
               b^2+t^5b+a^5=0
                    \quad\hbox{in }\mathbb P(2,5,1).
 \label{eq:g2-E}
\end{equation}
We verify smoothness using charts, so no smoothness assertion
about an ambient weighted projective space is needed.

On the $t$ chart put $a=t^2x$ and $b=t^5y$.  Dividing $F$ by
$t^{10}$ gives
\begin{equation}
                    y^2+(1+tx^2)y+x^5=0.
 \label{eq:g2-Y0}
\end{equation}
This chart is smooth: its partial derivatives with respect to
$x,y$ are $x^4$ and $1+tx^2$, which never vanish together.
It contains all of the exceptional curve except its point at
infinity.  Near that point both weighted coordinates $a,b$
are nonzero.  The degree-zero ring of the weighted blow-up
chart has coordinates
\[
 \rho=\frac b{a^2},\qquad
 \xi=\frac{a^5}{b^2}\in\mathcal O^\times,
 \qquad \tau=\frac{ta^2}{b}.
\]
The inverse monomial formulas are
\[
                  a=\rho^2\xi,
       \qquad b=\rho^5\xi^2,
       \qquad t=\rho\tau.
\]
Their exponent matrix is unimodular.  The weighted inequalities
give exactly the ring $k[\rho,\tau,\xi,\xi^{-1}]$ on this
ambient chart.  Dividing the substituted equation by
$\rho^{10}\xi^2$ gives the strict transform
\begin{equation}
                  \xi^2(1+\xi+\rho\tau^2)+\tau^5=0.
 \label{eq:g2-Yinf}
\end{equation}
Its derivative with respect to $\xi$ is $\xi^2$, a unit.
The unique exceptional point outside \eqref{eq:g2-Y0} is
$(\rho,\tau,\xi)=(0,0,1)$.  The two charts cover the
exceptional fibre, so $Y$ is smooth there.  Away from that
fibre it equals the already smooth $S\smallsetminus\{o\}$.
Thus $Y\to S$ is a proper resolution with only the curve
$C$ of \eqref{eq:g2-E} exceptional.

For completeness, $C$ is the smooth proper completion of
$y^2+y=x^5$.  At infinity use $u=1/x$ and $v=y/x^3$; its
equation becomes $v^2+u^3v=u$, smooth at $(u,v)=(0,0)$.
The finite double cover $C\to\mathbb P^1_x$ has
\[
                 \pi_*\mathcal O_C
                    =\mathcal O\oplus\mathcal O(-3),
\]
as follows directly from the bases $1,y$ and $1,v$ and the
transition $y=x^3v$.  Hence $\chi(\mathcal O_C)=1-2=-1$
and $g(C)=2$.  It is integral because $x^5$ cannot be
$w^2+w$ in $k(x)$, by the same odd-pole argument.
On \eqref{eq:g2-Yinf}, the divisor of the original function $t$ is
locally $\{\rho=0\}+\{\tau=0\}$.  The second curve meets
$C$ transversally once, and there are no other intersections
with the strict transform of $t=0$.  Intersecting the
principal divisor of $t$ with the proper curve $C$ yields
\[
                         0=C^2+1.
\]
Thus $C^2=-1$.

\par\smallskip\noindent\textbf{The connected quadratic extension.}\quad
On the $t$ chart the required extension of function fields is
\begin{equation}
                            z^2+tz=x.
 \label{eq:g2-AS}
\end{equation}
We verify its nontriviality, including the global gluing which
explains this choice.  Over $k[t]$, the two equations
\[
 y^2+(1+tx^2)y=x^5,
 \qquad v^2+(u^3+tu)v=u
\]
with $u=1/x$, $v=y/x^3$ define a smooth proper genus-two
curve family $\mathcal C\to\mathbb A^1_t$.  Smoothness on
the first chart was checked above; on the second chart the
only new point has $u=v=0$, where the $u$ derivative is one.
It is finite flat of degree two over $\mathbb P^1\times
\mathbb A^1$, so proper.  Again the direct-image module is
$\mathcal O\oplus\mathcal O(-3)$.

The \v Cech class
\[
                             h=\frac y{x^2}
\]
is a nonzero basis vector of $H^1(\mathcal C_t,\mathcal O)$,
including over $k(t)$: the two basis classes are $y/x$ and
$y/x^2$.  The equation of the family gives
\[
                         h^2+th=x+\frac y{x^4}.
\]
Consequently the two covers
\[
 z_0^2+tz_0=x,
       \qquad z_\infty^2+tz_\infty=uv
\]
glue by $z_\infty=z_0+h$.  They form a torsor under the
finite flat group scheme $\ker(F-t:\mathbb G_a\to\mathbb G_a)$.
On $t\ne0$ this is an \'etale group of order two, and the
torsor maps to the nonzero class $h$ under the map to
$H^1(\mathcal O)$ from its defining additive exact sequence.
Thus its generic fibre is nontrivial and connected.  This
proves that \eqref{eq:g2-AS} defines a separable quadratic field extension.

Put $c=tz$ and $d=(b+c^5)/t^2$ in that extension.  Direct
substitution gives
\[
 F(c^2+t^2c,t^2d+c^5,t)=t^4H(c,d,t).
\]
The algebra defining $T$ is finite over that of $S$: $c$
satisfies the monic equation $c^2+t^2c=a$, and $d$ satisfies
the displayed monic equation $H=0$ over $k[c,t]$.
On $t\ne0$ it is exactly the quadratic cover \eqref{eq:g2-AS}.  Therefore
it is integral: its localization at $t$ is a domain and the
monic hypersurface equation has no component supported on
$t=0$.

The scheme $T$ is smooth away from the origin.  On $t\ne0$
this follows from the \'etale description over the smooth
target.  On $t=0$ its equation is $d(d+c^4)=0$ and its
$d$ derivative is $c^4$, so only $(c,d,t)=(0,0,0)$ can
be singular.  Being an integral hypersurface, $T$ is normal
by the same $(R_1)+(S_2)$ argument.  Thus it is the finite
normalization of $S$ in the quadratic extension.
The nontrivial deck transformation is explicitly
\[
       c\longmapsto c+t^2,
       \qquad d\longmapsto d+c^4+t^6c+t^8.
\]
It preserves \eqref{eq:g2-M} and $H$, and its square is the identity.

\par\smallskip\noindent\textbf{\'Etaleness away from the singular point.}\quad
On $t\ne0$ the derivative of $c^2+t^2c-a$ with respect to
$c$ is $t^2$, so the cover is \'etale.  If $t=0$ and the
image is not $o$, then $a\ne0$, and hence $c\ne0$.
Both surfaces are smooth at such points.  The target has
local \'etale coordinates $(b,t)$, since $F_a=a^4$ is a
unit.  The source has local \'etale coordinates $(c,t)$,
since $H_d=c^4$ at $t=0$.  In these coordinates
\[
                  db=c^4\,dc,
                         \qquad dt=dt
                    \quad\hbox{at }t=0.
\]
The differential is invertible.  Equivalently, the finite map
is flat by miracle flatness and its relative differentials
vanish; see \cite[Lemma 10.128.1, tag 00R4]{Stacks}.
It is therefore \'etale at all these points.  The fibre above
$o$ is only the origin, so this proves the claimed
quasi-\'etale property.

\par\smallskip\noindent\textbf{The exceptional valuation.}\quad
At the generic point of $C$ in \eqref{eq:g2-Y0}, $t$ is a uniformizer
and the residue field is
\[
                 k(C)=k(x,y),\qquad y^2+y=x^5.
\]
The element $x$ is not a square in $k(C)$: the separable map
to $k(x)$ implies $dx\ne0$ (or the displayed curve equation
gives the same differential calculation).  The reduction of
\eqref{eq:g2-AS} is therefore the irreducible purely inseparable equation
\[
                              \bar z^2=x.
\]
The algebra obtained by adjoining $z$ to the boundary DVR is
local, finite free of rank two, and has maximal ideal generated
by $t$.  It is consequently a regular DVR and is already the
integral closure.  We obtain
\[
                  e=1,
           \qquad [k(C)(\bar z):k(C)]_{\mathrm{insep}}=2.
\]
The deck action
$z\mapsto z+t$ is trivial on that residue field.  Thus all
of $\mathbb Z/2\mathbb Z$ is inertia and is wild.  The monogenic
different is generated by the derivative $t$ of \eqref{eq:g2-AS}, so its
exponent is $\delta=1$; see
\cite[Example 49.12.5, tag 0BWB]{Stacks}.

The target is Gorenstein because it is a hypersurface.
Adjunction gives $K_Y\cdot C=2g-2-C^2=3$; the discrepancy
of the sole exceptional curve is therefore $-3$.  In
particular the example lies outside the log-canonical case.
It also lies outside the formal-cone case, since that case
has tame exceptional ramification by
Proposition~\ref{prop:graded-cone-tame}.  The inequality of
Proposition~\ref{prop:single-curve-residue} is sharp
here: its two sides equal $2$ with $g=2,d=1,n=2,e=1$
and inseparable residue degree two.

\end{proof}
\begin{proposition}[the source resolution of the explicit fierce double cover]
\label{prop:wild-genus2-source}
Let $T\to S$ be the cover in Example~\ref{ex:wild-genus2}.
The surface $T$ has a projective resolution $V\to T$ whose
exceptional fibre is one smooth genus-two curve $C'$, with
$(C')^2=-2$.  There is a finite morphism $V\to Y$ to the
resolution of $S$ in that example.  Its restriction $C'\to C$
is the relative Frobenius, after the displayed identifications
of both curves with $w^2+w=z^5$.  The discrepancy of $C'$
over the Gorenstein surface $T$ is $-2$.
\end{proposition}
\begin{proof}
As for $S$, a weighted blow-up, now with weights $(1,3,1)$, resolves $T$ in two charts; the self-intersection comes from the principal divisor of $c$, and in the same charts the map to the resolution of $S$ is $x=z^2+tz$, $y=w+z^5$, which on the exceptional curves is $(z,w)\mapsto(z^2,w^2)$.

Use weights $(1,3,1)$ on $(c,d,t)$ and the weighted Rees
construction of Example~\ref{ex:wild-genus2}.
The algebra is generated by $cs,ds,ds^2,ds^3,ts$ over
$k[c,d,t]$, and its relative Proj is proper and is an
isomorphism away from the origin.  It is projective: a
sufficiently divisible Veronese is generated in degree one,
so the same relative Proj is a closed subscheme of a
projective space over the affine base; see
\cite[Lemma 10.56.2, tag 0EGH]{Stacks}.
Let $V$ be the strict
transform of $T$.  Its reduced exceptional curve is
\[
                 d^2+t^3d+tc^5=0
                       \quad\hbox{in }\mathbb P(1,3,1).
\]
On the $t$ chart set $c=tz$ and $d=t^3w$.  Dividing the
equation of $T$ by $t^6$ gives
\begin{equation}\label{eq:source-t-chart}
 w^2+(1+tz^4+t^3z^2)w+
            z^5+t^3z^7+t^4z^6+t^5z^5=0.
\end{equation}
Its exceptional curve is $w^2+w=z^5$, and the $w$
derivative is one along this curve.  Thus this chart is
smooth on a neighborhood of the exceptional curve.

The only point of the exceptional curve outside this chart
has $t=d=0$ and $c\ne0$ in the weighted projective coordinates.
Since $c$ has weight one, its chart is an ordinary affine
chart.  Put
\[
                   c=r,\qquad t=r\tau,\qquad d=r^3\delta.
\]
The strict-transform equation is
\[
 \delta^2+(\tau^3+r+r^3\tau^4)\delta
       +\tau+r^3\tau^2+r^4\tau^4+r^5\tau^6=0.
\]
At the exceptional point $(r,\tau,\delta)=(0,0,0)$ the
$\tau$ derivative is one.  The two charts therefore prove
that $V$ is smooth near its exceptional fibre.  Off that
fibre the morphism is an isomorphism over the smooth
punctured surface $T$.  They also show that its only
exceptional curve $C'$ is the smooth proper completion of
$w^2+w=z^5$, of genus two by the double-cover computation
in the preceding example.

The original function $c$ equals $tz$ in the first chart.
Its strict transform meets $C'$ at precisely the two points
\[
                    (z,w)=(0,0),\qquad (z,w)=(0,1).
\]
Each intersection is transversal: the $w$ derivative in
\eqref{eq:source-t-chart} is a unit there, so $t,z$ are
regular parameters.  In the second chart $c=r$ is only
the exceptional equation, so there is no additional
intersection at infinity.  Intersecting the principal
divisor of $c$ with $C'$ yields
\[
                            0=(C')^2+2.
\]

We give the map to $Y$ on the same charts.  On the $t$
chart of the target it is
\[
                    x=z^2+tz,\qquad y=w+z^5,\qquad t=t.
\]
The equation of $Y$ pulls back to
\eqref{eq:source-t-chart}.  On a neighborhood of the source
point at infinity put
\[
             A=1+r\tau^2,\qquad B=1+\tau^2\delta.
\]
Both are units there.  The target's infinity coordinates
are
\[
             \rho=\frac{rB}{A^2},\qquad
             \xi=\frac{A^5}{B^2},\qquad
             \tau_Y=\frac{\tau A^2}{B}.
\]
These formulas follow from $a=r^2A$, $b=r^5B$ and $t=r\tau$,
and agree on overlaps.  Together with the original map off
the exceptional fibre they define a morphism $V\to Y$.
It is proper because $V$ is proper over $S$ and $Y$ is
separated over $S$.  Its fibres are finite away from $C$.
On $C'$ the map is
\[
                      (z,w)\longmapsto(z^2,w^2),
\]
since $w+z^5=w^2$ there.  It is consequently finite on
the exceptional fibre as well.  Properness and
quasi-finiteness make $V\to Y$ finite.  Thus $V$ is also
the normalization of $Y$ in the quadratic extension.

Finally $T$ is Gorenstein, and adjunction gives
$K_V\cdot C'=2g(C')-2-(C')^2=4$.  If $a$ is the
discrepancy of its sole exceptional curve, then
$a(C')^2=4$, whence $a=-2$.
\end{proof}

\begin{corollary}[the next quadratic step and the local pro-two quotient]
\label{cor:wild-genus2-pro2}
Every finite normal cover of $T$ of degree two that is
\'etale off its singular point is tame at $C'$.
Let $U_T$ and $U_S$ denote the punctured spectra of the
strict henselizations at the singular points of $T$ and
$S$, respectively.  Then
\[
                 \pi_1(U_T)^{(2)}=1,\qquad
                 \pi_1(U_S)^{(2)}=\mathbb Z/2\mathbb Z,
\]
where the superscript denotes the maximal pro-two quotient.
This does not assert that the full wild inertia of either
punctured fundamental group is finite.
\end{corollary}
\paragraph{Proof idea.} The residue-separability inequality rules out another wild quadratic step on the source. Its Artin--Schreier calculation then kills the maximal pro-two quotient, leaving precisely the displayed quadratic quotient downstairs.

\begin{proof}
Apply Proposition~\ref{prop:single-curve-residue} with
$g=2$, $d=2$ and $n=2$.  If any extension of the exceptional
valuation has inseparable residue, its residue degree is
at least two.  The degree formula then forces a unique
extension, with $e=1$, $f=2$ and $f^{\mathrm{sep}}=1$.
The inequality in that proposition gives
\[
                              2\delta\leq1.
\]
Its equality criterion for tame ramification instead gives
$\delta\geq1$ for an inseparable residue extension, a
contradiction.  Thus all residue extensions are separable,
and the same proposition gives tameness.  This argument
makes no assumption on the number of components in a
resolution of the covering surface.

We explain the strict-local assertion to keep its scope
separate from completion or algebraization claims.  A
finite cover of the punctured strict henselization descends,
by finite presentation, to an \'etale neighborhood
of the singular point.  Normalize that neighborhood and
shrink it if necessary.  The preceding argument applies
there, since the pulled-back resolution has the same
exceptional curve and normal degree.  A degree-two cover
of $U_T$ is therefore tame at $C'$.  In characteristic two
its ramification indices are prime to two and divide two,
so they are all one.  The normalization of the regular
resolution in this cover is unramified at every
codimension-one point, and hence is finite \'etale
by purity of the branch locus
\cite[Lemma 58.21.4, tag 0BMB]{Stacks}.
Proper henselian
comparison identifies its finite \'etale category
with that of $C'$; see
\cite[Lemma 58.9.1, tag 0A48]{Stacks}.
Here we pass from the scheme-theoretic closed fibre to
its reduction $C'$ using invariance of finite \'etale
covers under nilpotent thickenings.

There is no nontrivial \(\mathbb Z/2\mathbb Z\)-torsor on
$C'$.  Indeed, in the two-chart \v Cech basis
$h_1=w/z$, $h_2=w/z^2$ of $H^1(C',\mathcal O_{C'})$,
the equation $w^2+w=z^5$ gives
\[
                              F(h_1)=h_2,\qquad F(h_2)=0.
\]
The extra terms $z^3,z$ are regular on the finite chart,
and $w/z^4$ is regular on the infinity chart.  Thus $F$
is nilpotent, and the Artin--Schreier exact sequence gives
$H^1_{\et}(C',\mathbb F_2)=0$.  We conclude
that $\pi_1(U_T)$ has no quotient of order two.  Every
nontrivial finite two-group has such a quotient, so its
maximal pro-two quotient is trivial.

The given double cover remains connected on strict
henselization: its finite normalization is normal, its
closed fibre has only one point, and a finite algebra over
a henselian local ring is a product of its local factors.
This local normalization is strictly henselian and is
ind-\'etale over $\mathcal O_{T,o}$; it is therefore
the strict henselization defining $U_T$.
Thus $\pi_1(U_T)$ is the normal subgroup of index two in
$\pi_1(U_S)$ defined by that cover.  In any finite
two-group quotient of $\pi_1(U_S)$ the image of this
subgroup must be trivial, since $\pi_1(U_T)$ has no
nontrivial two-group quotient.  All such quotients
therefore factor through the given group of order two,
which proves the second assertion.
\end{proof}

\begin{remark}[Remaining scope of the example]

The source resolution and the pro-two calculation rule out
repeating this particular wild quadratic step.  They do
not rule out wild inertia inside a finite group that is
not a two-group, or after passing first to other finite
punctured covers.  A bound for those images does not follow from this calculation
alone.  Corollary~\ref{cor:wild-genus2-finite-inertia} below supplies
such a bound by a separate finite formal cone construction;
the general finite-generation theorem does not determine the sharp inertia orders in this example.
\end{remark}
\begin{corollary}[full wild bounds in the explicit genus-two example]
\label{cor:wild-genus2-finite-inertia}
For the explicit surfaces $T\to S$ in
Example~\ref{ex:wild-genus2}, the image of
exceptional wild inertia in the full punctured
fundamental group has order at most four for $T$ and
at most eight for $S$.  These statements also hold for
their punctured strict henselizations.
\end{corollary}

\paragraph{Proof idea.} The pro-two calculation alone does not control wild inertia in arbitrary finite groups. Instead, Frobenius kills the first neighborhood obstruction on the source, producing a fixed cone cover; its degree gives the required full-image bounds.

\begin{proof}
The source resolution in
Proposition~\ref{prop:wild-genus2-source} has exceptional curve
\[
                   C':\quad w^2+w=z^5,
\]
of genus two and square $-2$.  Let $P_0,P_1$ be its two
points with $z=0$, and let $\infty$ be its point at infinity.
The divisor of the function $c$ gives
\[
                    N_{C'/V}\simeq\mathcal O_{C'}(-P_0-P_1).
\]
On this curve
$\operatorname{div}(z)=P_0+P_1-2\infty$.
Also $\operatorname{div}(dz)=2\infty$.  For completeness,
on the infinity chart $u=z^{-1}$, $v=w/z^3$, the equation
is $v^2+u^3v=u$, and differentiation in characteristic two
gives
\[
                  (1+u^2v)\,du=u^3\,dv.
\]
Here $v$ is a uniformizer, $\operatorname{ord}_\infty u=2$,
and hence $\operatorname{ord}_\infty dz=2$; on the finite
chart $z$ is an \'etale coordinate, so there are no other
zeros or poles.  It follows that
$N_{C'/V}\simeq\omega_{C'}^{-1}$ and
$T_{C'}\otimes N_{C'/V}^{-1}\simeq\mathcal O_{C'}$.

The two-chart calculation in
Corollary~\ref{cor:wild-genus2-pro2} gives
$F(w/z)=w/z^2$ and $F(w/z^2)=0$ on
$H^1(C',\mathcal O_{C'})$.  Thus the first-neighborhood
class is killed by the relative Frobenius of degree four.
For that map, the two later line-bundle degrees are both
$8(n-1)>2$ for $n\geq2$.  Proposition~\ref{prop:unified-cone-cover}
therefore supplies a fixed cone cover of degree four
over the completed germ $T$.
Proposition~\ref{prop:unified-cone-cover}\textup{(c)} gives the first
bound.

Composing that finite local cone algebra with the
quasi-\'etale double cover $T\to S$ gives a fixed finite
local cone cover of degree eight over the completed germ
$S$.  Its radial DVR extends the exceptional
DVR of $S$, by the finite morphism of resolutions in
Proposition~\ref{prop:wild-genus2-source}.  Every punctured
cover of $S$ again pulls back to a punctured cone cover,
so the identical inertia-index argument gives the
second bound.  The first example already has a nonzero
wild image of order two; the present upper bounds do
not assert that four or eight is attained.
\end{proof}
\subsection{Rational sources and the homogeneous comparison}\label{subsec:formal-comp}
This subsection distinguishes the singular source of the double cover from a quotient of a regular surface, and compares the two completed target germs.

\begin{lemma}[Exceptional curves below a rational singularity]
\label{lem:rational-source-curves}
Let $T'\to S'$ be a finite surjective morphism of normal excellent two-dimensional local schemes with algebraically closed residue fields. If $T'$ is a rational singularity, every exceptional curve of every resolution of $S'$ is rational. In particular, the source $T$ of Example~\ref{ex:wild-genus2} is a nonrational singular double point at its origin.
\end{lemma}
\paragraph{Proof idea.} Resolve the finite cover and compare the exceptional curves through the induced proper map. Every curve upstairs over a rational singularity is rational, and the separable and purely inseparable parts of a finite curve map both preserve the resulting genus-zero restriction downstairs.

\begin{proof}
Fix a resolution $Y'\to S'$ and an irreducible exceptional curve $E\subset Y'$. Normalize $Y'$ in the finite extension $k(T')/k(S')$. Excellence makes this normalization $Y'_T$ finite over $Y'$. The morphism to $S'$ factors through $T'$, since $T'$ is its normalization in $k(T')$. Thus $Y'_T\to T'$ is proper and birational. Some irreducible curve $E_T$ on $Y'_T$ dominates $E$, because the map to $Y'$ is finite and surjective. That curve lies over the closed point of $T'$.

Resolve $Y'_T$ and let $E_Z$ be the strict transform of $E_T$ on the resulting regular surface $Z$. Then $Z\to T'$ is a resolution. Rationality gives $H^1(Z,\OO_Z)=0$ \cite[tag~0B4N]{Stacks}. The fibres have dimension at most one, so coherent cohomology over the affine base vanishes in degree two \cite[tag~02V7]{Stacks}. Applying this to the ideal sheaf of $E_Z$ in the exact sequence
\[
0\longrightarrow\OO_Z(-E_Z)\longrightarrow\OO_Z
\longrightarrow\OO_{E_Z}\longrightarrow0
\]
shows that $H^1(Z,\OO_Z)\to H^1(E_Z,\OO_{E_Z})$ is surjective. Thus the integral proper curve $E_Z$ has arithmetic genus zero. Its normalization has genus zero and its normalization defect is zero, so $E_Z\simeq\mathbb P^1$ \cite[tags~0CE4 and~0C6U]{Stacks}. The map to the normalization of $E$ factors into a power of relative Frobenius followed by a separable morphism of smooth curves \cite[Proposition~53.13.7, tag~0CD2]{Stacks}. A Frobenius twist of $\mathbb P^1$ still has genus zero. Riemann--Hurwitz for the remaining separable map forces the target genus to be zero \cite[Lemma~53.12.2, tag~0C1D]{Stacks}. Thus $E$ is rational, including when the original map is inseparable.

Apply the assertion to the finite local morphism at the unique point of $T$ over the origin of $S$. The target resolution has a genus-two exceptional curve, so $T$ cannot have a rational singularity. Every monomial of its defining equation $H$ has total degree at least two, and its quadratic part is $d^2$. Its local multiplicity is therefore two and it is singular.
\end{proof}

\begin{proposition}[Equal exceptional curves and different formal germs]
\label{prop:homogeneous-comparison}
Let $S$ and $S_0$ be as in Theorem~\ref{thm:B}\textup{(ii)}. The surface $S_0$ is normal and Gorenstein, with the origin as its only singular point. Its resolution has sole exceptional curve $C_0\simeq C$, with $C_0^2=-1$. Every connected finite Galois \'etale cover of the completed punctured germ of $S_0$ is tame at $C_0$. The formal neighborhood of $C$ in the resolution of $S$ is not that of a negative line bundle, and
\[
\widehat{\OO}_{S,o}\not\simeq\widehat{\OO}_{S_0,o}
\]
as complete local rings.
\end{proposition}
\begin{proof}
The germ $S_0$ is the graded germ with the same exceptional curve: the weighted blow-up of Example~\ref{ex:wild-genus2} resolves it, and its grading makes Proposition~\ref{prop:graded-cone-tame} apply, so its covers are tame. The wild double cover of $S$ survives completion. Hence the formal neighbourhood of $C$ in the resolution of $S$ is not that of a negative line bundle, and, since minimal resolutions are unique \cite{Lipman1969}, the two complete local rings are not isomorphic.

The equation $F_0=b^2+t^5b+a^5$ is irreducible. A root in $k(t)(a)$, after division by $t^5$, would give $a^5/t^{10}=w^2+w$. The left side has an odd pole of order five at $a=\infty$, whereas every pole of $w^2+w$ has even order. Since $F_0$ is monic in $b$, Gauss's lemma gives irreducibility over $k[a,t]$. Its derivatives are $a^4,t^5,t^4b$; their common zero on the hypersurface is only the origin. The hypersurface is Cohen--Macaulay and regular in codimension one, hence normal, and it is Gorenstein.

Use the same projective weighted blow-up of weights $(2,5,1)$ as in Example~\ref{ex:wild-genus2}. The finite generation of its Rees algebra and the two chart neighborhoods covering the exceptional fiber have already been proved there. On the $t$ chart the strict transform has equation
\[
y^2+y+x^5=0,
\qquad a=t^2x,\quad b=t^5y.
\]
Near the unique point of the exceptional fibre outside this chart, the coordinates
\[
a=\rho^2\xi,\qquad b=\rho^5\xi^2,\qquad t=\rho\tau,
\qquad \xi\ne0
\]
give the equation $\xi^2(1+\xi)+\tau^5=0$. Its $\xi$ derivative is the unit $\xi^2$, and the $y$ derivative on the first chart is one. The exceptional locus is the affine curve $y^2+y=x^5$ together with the single point $(\rho,\tau,\xi)=(0,0,1)$. The two charts show it is smooth. The genus-two calculation using the bases $1,y$ and $1,y/x^3$ is the same curve calculation made above. On the second chart, $\operatorname{div}(t)=C_0+\{\tau=0\}$, and the two components meet transversally once. Thus $0=C_0\cdot\operatorname{div}(t)=C_0^2+1$.

The normal ring $R_0=k[a,b,t]/(F_0)$ has the effective positive grading of weights $(2,5,1)$. We identify its radial valuation with the exceptional valuation just constructed. A homogeneous element of degree $j$ becomes $t^j f(x,y,1)$ on the first chart. If the coefficient vanished on $C_0$, the polynomial $f(x,y,1)$ would be divisible by $y^2+y+x^5$. Polynomial division by this monic quadratic, respecting weights, would then show that the original homogeneous representative is divisible by $F_0$, so its class in $R_0$ is zero. Therefore every nonzero homogeneous class has valuation $j$. The same identity holds on completion: terms of degree at least $N$ lie in the ideal generated by homogeneous elements of such degrees and have valuation at least $N$. Consequently the valuation of a nonzero completed sum is the least degree with a nonzero component. Proposition~\ref{prop:graded-cone-tame} proves tameness for the completed germ of $S_0$.

We next verify that the wild cover of $S$ persists after completion. The normal excellent local ring of $T$ has normal completion; as there is one point over the origin, the completed finite algebra is local and is a domain. Its punctured spectrum is connected, being a nonempty open subset of an integral scheme. The quadratic torsor is therefore still connected. The base changes of the two resolutions remain regular, because completion of an excellent local ring is a regular morphism and regularity is preserved under this base change. At the generic point of either exceptional curve the local map is flat with the same residue field and uniformizer; its completed discrete valuation rings agree, by \cite[Lemma~54.11.1, tag~0BG5]{Stacks}. The calculation $z^2+tz=x$ consequently still gives ramification index one, inseparable residue degree two and different exponent one on the completed cover of $S$.

If the formal neighborhood of $C$ were that of a negative line bundle, Proposition~\ref{prop:graded-cone-tame} would make this quadratic cover tame, a contradiction. Finally each displayed resolution is minimal: its sole exceptional curve has genus two and cannot be contracted to a regular point. Minimal resolutions of normal excellent surface singularities are unique \cite[p.~155, assertion~(A)]{Lipman1978} \cite[Corollary~27.3 and proof, pp.~277--278]{Lipman1969}. Hence an isomorphism of the two complete local rings would identify their minimal resolutions and their sole exceptional valuations. It would transfer the wild quadratic cover of $S$ to a wild cover of $S_0$, contradicting the tameness already proved.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:B}]
Part~\textup{(i)} is Example~\ref{ex:wild-swap-cover} and Corollary~\ref{cor:wild-swap-exact-image}. Part~\textup{(ii)} combines Example~\ref{ex:wild-genus2}, Proposition~\ref{prop:wild-genus2-source}, Corollaries~\ref{cor:wild-genus2-pro2} and~\ref{cor:wild-genus2-finite-inertia}, Lemma~\ref{lem:rational-source-curves}, and Proposition~\ref{prop:homogeneous-comparison}.
\end{proof}

\section{Uniform rank-one conductors, metabelian systems, and tame generators}\label{sec:conductors}

Let $A$ be a complete normal noetherian local $k$-algebra of dimension two, with residue field $k$, and let $X\to\Spec A$ be a projective regular resolution, an isomorphism over the puncture $U$. Assume that the reduced exceptional divisor $D=\bigcup_{i=1}^m C_i$ has strict normal crossings. Set
\[
 B=(C_i\cdot C_j),\quad g_i=g(C_i),\quad
 \nu_i=\#(C_i\cap\bigcup_{j\ne i}C_j),\quad
 k_i=\max(0,2g_i-2+\nu_i),\quad t=(-B)^{-1}k.
\]
Intersection multiplicities are included in $B$; the normal-crossing assumption makes each crossing transversal. The matrix $B$ is negative definite. Swan conductors in this section are Kato's logarithmic conductors of rank-one characters.

If the exceptional divisor is empty, we set $\max\varnothing=0$ and $\det B=1$. Purity then makes $\pi_1(U)\to\pi_1(X)$ an isomorphism, and all the assertions below hold with empty conductor vector. In the proof we may therefore assume that the exceptional divisor is nonempty.

\begin{theorem}[Uniform character bounds]\label{thm:uniform-conductors}
For every $\chi\in H^1(U,\mathbb Q_p/\mathbb Z_p)$, its conductor $s_i(\chi)$ at $C_i$ satisfies $s_i(\chi)\le t_i$. If $X'\to X$ is a connected finite etale cover and $C'_a$ is an exceptional component above $C_i$, the vector calculated from the resolution $X'$ is exactly $t'_a=t_i$. Consequently the same constants bound every character on $U'=X'\times_X U$, for every such cover.

Every nonzero Swan divisor has a positive coefficient divisible by $p$. For every integer $e\ge0$ with $p^{e+1}>\max_i t_i$, the kernel
\[
 \ker\bigl(\pi_1(U)^{\mathrm{ab}}\longrightarrow\pi_1(X)^{\mathrm{ab}}\bigr)
\]
is finite and is annihilated by $p^e|\det B|$.
\end{theorem}

\begin{proof}
Kato's refined Swan conductor of $\chi$ is a nonzero section of $\Omega^1_X(\log D)|_{C_i}\otimes\OO_X(S)|_{C_i}$ \cite[Theorem~4.1]{BN}. Every line subbundle of the twisted logarithmic differentials has degree at most $k_i$, so $Bs\geq-k$, and since $(-B)^{-1}$ has nonnegative entries, $s\leq t$. On an \'etale cover all the terms scale by the same degrees, so $t$ does not change. The torsion assertion uses two further inputs: a gap at small conductors (a nonzero Swan divisor has a coefficient divisible by $p$) and the Artin--Schreier--Witt filtration \cite{KLS}.

Fix a character and write $S=\sum_i s_i C_i$. For $s_i>0$, the generic refined Swan conductor is nonzero. Kato's integrality theorem, in the precise form restated by Bright and Newton \cite[Theorem~4.1, \S4.3]{BN}, extends it to
\begin{equation}\label{eq:refined-section}
 0\ne\operatorname{rsw}_i(\chi)\in
 H^0\bigl(C_i,\Omega_X^1(\log D)|_{C_i}\otimes\OO_X(S)|_{C_i}\bigr).
\end{equation}
Here one can use continuous differentials along the exceptional fibre. To check the local hypotheses, a closed point of $D$ has an excellent regular local ring with residue field $k$ and with the boundary equations forming part of a regular system of parameters. The residue field is perfect, so $[k:k^p]=1$. The completed ring is $k[[x,y]]$, whose differentials in characteristic $p$ are freely generated by $dx,dy$: every power series is a sum of the $p^2$ monomials $x^ay^b$, $0\le a,b<p$, with coefficients that are $p$th powers. The logarithmic lattice is thus locally free of rank two. The cited theorem bounds the poles at the other boundary equations by their respective Swan orders, which gives exactly the lattice in \eqref{eq:refined-section}; its generic definition identifies these sections on overlaps. Alternatively, the global form for regular $F$-finite schemes is \cite[Theorem~9.4 and Corollaries~9.6--9.7]{KrishnaMajumder}; its Lemma~9.11 identifies the generic map with Kato's refined conductor. The complete ring $A$ is $F$-finite, as a quotient of a power-series ring over the perfect field $k$, and the finite-type regular scheme $X$ is $F$-finite as well.

The residue sequence restricted to $C_i$ is
\[
0\longrightarrow\Omega^1_{C_i/k}\bigl(\log(C_i\cap(D-C_i))\bigr)
\longrightarrow\Omega_X^1(\log D)|_{C_i}
\longrightarrow\OO_{C_i}\longrightarrow0.
\]
The two line bundles have degrees $2g_i-2+\nu_i$ and zero. Every line subbundle of the middle term has degree at most $k_i$: its map to the quotient is either nonzero, giving degree at most zero, or it lies in the first term. Saturating the nonzero map $\OO_{C_i}(-S)\to\Omega_X^1(\log D)|_{C_i}$ therefore gives $S\cdot C_i\ge-k_i$. For $s_i=0$ this inequality follows directly from nonnegative off-diagonal intersections. Thus $Bs\ge-k$.

Since $M=-B$ is positive definite with nonpositive off-diagonal entries, Lemma~\ref{lem:m-matrix} shows that $M^{-1}$ is entrywise nonnegative, so $Ms\le k$ implies $s\le t$.

Now take a connected finite etale $f:X'\to X$. The Stein ring $A'=H^0(X',\OO_{X'})$ is finite, complete and normal over $A$. It is a domain because $X'$ is connected and regular, and it is local because $A$ is henselian. Its residue field is $k$. Stein factorization gives a resolution of $\Spec A'$ whose puncture is $U'$ and whose exceptional divisor is $f^{-1}D$. Thus the preceding bound applies upstairs.

Let $C'_a$ lie above $C_i$ with degree $f_a$. The map $C'_a\to C_i$ is finite etale, so
\[
2g'_a-2=f_a(2g_i-2),\qquad \nu'_a=f_a\nu_i,
\qquad k'_a=f_a k_i.
\]
The first identity is etale Riemann--Hurwitz; the second counts the distinct preimages of each crossing. Since $f^*C_i$ is reduced, the projection formula gives
\[
 -\sum_b(C'_a\cdot C'_b)t_{i(b)}
 =-C'_a\cdot f^*\Bigl(\sum_i t_iC_i\Bigr)
 =f_a k_{i(a)}=k'_a.
\]
The exceptional matrix upstairs is negative definite, so this system has a unique solution. It is $t'_a=t_{i(a)}$, proving the invariance.

We first sharpen the possible small conductors. Suppose $s_i=n>0$ and $p\nmid n$. At the completed valuation ring of $C_i$, use a uniformizer $z$ and a Witt representative $(a_{m-1},\ldots,a_0)$ with $p^jv(a_j)\ge-n$. The refined conductor in pole degree $n$ is represented by
\[
 -\sum_{j=0}^{m-1}a_j^{p^j-1}\,da_j
\]
\cite[Definition~2.1 and formula~(2.5)]{Yatagawa}. For $j\ge1$, the weighted pole order is at most $p^j\lfloor n/p^j\rfloor\le n-1$. Hence only $a_0$ contributes in degree $n$. Necessarily $a_0=uz^{-n}$ with $u$ a unit, since otherwise the conductor would be smaller than $n$. The logarithmic residue of $-da_0$ in that degree is $n\bar u\ne0$. Taking the residue of the global section \eqref{eq:refined-section} therefore gives a nonzero section of $\OO_X(S)|_{C_i}$, whose degree $S\cdot C_i$ is nonnegative. If $S\ne0$, negative definiteness gives $S^2=\sum_i s_i(S\cdot C_i)<0$. Some positive coefficient thus has $S\cdot C_i<0$, and the preceding calculation forces $p\mid s_i$. In particular a nonzero Swan divisor has a coefficient at least $p$.

For the exponent assertion, the Artin--Schreier--Witt filtration has the following concrete consequence:
\[
 s_i(p\chi)\le\lfloor s_i(\chi)/p\rfloor.
\]
In Witt coordinates ordered with weights $p^j$, restriction drops the coordinate of weight one and divides the surviving weights by $p$; under the inclusions into $\mathbb Q_p/\mathbb Z_p$ it represents multiplication by $p$ \cite[\S\S3.2.2--3.2.3]{KLS}. The hypothesis $p^{e+1}>\max t_i$ makes every coefficient of the Swan divisor of $p^e\chi$ strictly smaller than $p$. The preceding gap then forces that divisor to be zero. An integral Witt representative has an etale Artin--Schreier--Witt equation over the valuation ring. Purity on the regular surface extends $p^e\chi$ over $X$ \cite[Tag~0BMB]{Stacks}.

For a prime-to-$p$ character of order $n$, Kummer theory gives a line bundle on $U$ with a trivialization of its $n$th power. Extend the line bundle to regular $X$. The trivialization has divisor $\sum a_iC_i$, and intersection with the $C_j$ gives $Ba\equiv0\pmod n$. The adjugate matrix shows that $|\det B|a_i\equiv0\pmod n$ for every $i$. These integers modulo $n$ are the tame inertia characters, so multiplication by $|\det B|$ makes the character unramified; purity extends it over $X$.

Restriction gives a surjection on fundamental groups because a connected finite etale cover of normal $X$ remains connected on the dense open $U$. Finite characters separate points of its abelianization. The two character calculations therefore annihilate the indicated kernel by $p^e|\det B|$. Suzuki's theorem gives finite generation of the maximal pronilpotent quotient, hence of the abelianization \cite[Theorem~1.2]{Suzuki}. A bounded-exponent subgroup of a finitely generated profinite abelian group is finite, which completes the proof.
\end{proof}

\begin{proposition}[Zeros of refined conductors]
Let $f:X'\to X$ be a connected finite etale cover of degree $d$, and let $S_\chi=\sum_a s_aC'_a$ be a character's Swan divisor on $X'$. If $C'_a\to C_i$ has degree $d_a$ and $s_a>0$, let $Z_a$ be the zero divisor obtained by saturating its refined conductor section. Then
\[
 0\le\deg Z_a\le d_a(-B_{ii})(t_i-s_a),\qquad
 \sum_{a:s_a>0}\deg Z_a\le d\sum_i(-B_{ii})t_i.
\]
In particular, if $s_a=t_i$, the section has no zero on $C'_a$.
\end{proposition}
\begin{proof}
The saturated image of the section in
$\Omega^1_{X'}(\log f^{-1}D)|_{C'_a}\otimes\OO_{X'}(S_\chi)|_{C'_a}$
is a line subbundle of degree $\deg Z_a$. The residue sequence and the line-subbundle argument in the theorem give
\[
 \deg Z_a\le d_a k_i+S_\chi\cdot C'_a.
\]
Components above the same $C_i$ are disjoint, since they form the finite etale inverse image of a smooth curve. The projection formula gives $(C'_a)^2=d_aB_{ii}$ and
$\sum_{b\mapsto C_j}C'_a\cdot C'_b=d_aB_{ij}$ for $j\ne i$.
Using $s_b\le t_j$ and nonnegative intersections between distinct components, we obtain
\[
 S_\chi\cdot C'_a\le d_a\left(s_aB_{ii}+\sum_{j\ne i}t_jB_{ij}\right).
\]
The identity $Bt=-k$ proves the first bound. For each $i$, the degrees $d_a$ over $C_i$ sum to $d$, so summing and dropping the nonnegative $s_a$ terms proves the second. An effective divisor of degree zero on a proper smooth curve is zero.
\end{proof}

\begin{corollary}[Bounded-order ramified part]
Choose $e\ge0$ with $p^{e+1}>\max_i t_i$. On every connected finite etale resolution cover $X'\to X$, every $\chi\in H^1(U',\mathbb Q_p/\mathbb Z_p)$ has a decomposition
\[
 \chi=\alpha+\psi|_{U'},\qquad p^e\alpha=0,
 \qquad \psi\in H^1(X',\mathbb Q_p/\mathbb Z_p).
\]
The Swan conductors of $\alpha$ equal those of $\chi$.
\end{corollary}
\begin{proof}
The theorem extends $p^e\chi$ to a character on $X'$. The group $H^1(X',\mathbb Q_p/\mathbb Z_p)$ is divisible. To verify the needed assertion, proper base change over the complete henselian Stein base identifies finite-coefficient cohomology on $X'$ with that of its proper reduced exceptional curve $E'$. The Artin--Schreier sequence and $H^2(E',\OO_{E'})=0$ show that $H^2(E',\mathbb Z/p)=0$: the map $F-1$ on the finite-dimensional vector space $H^1(E',\OO_{E'})$ is surjective. Indeed it is an additive algebraic-group map with invertible differential $-1$, so its image is an open subgroup of a connected vector group and hence the whole group. Induction using the constant-coefficient exact sequences gives $H^2(E',\mathbb Z/p^m)=0$ for every $m$. The sequence with middle map multiplication by $p^e$ on $\mathbb Q_p/\mathbb Z_p$ now proves the asserted divisibility. Choose $\psi$ whose $p^e$ multiple is the extension of $p^e\chi$ and put $\alpha=\chi-\psi|_{U'}$. Subtracting an unramified character does not change any Swan conductor.
\end{proof}

\begin{corollary}[Coefficients with abelian exceptional monodromy]\label{cor:coefficients}
Put $I=\ker(\pi_1(U)\to\pi_1(X))$. Let $\ell\ne p$, and let $V$ be a finite-dimensional $\mathbb F_\ell$-representation of $\pi_1(U)$ of rank $r$ with finite image. Suppose that the image of $I$ is abelian. There is a connected finite etale $X'\to X$ such that the semisimplification of $V|_{U'}$ over $\overline{\mathbb F}_\ell$ is a sum of $r$ characters. At each $C'_a$ above $C_i$, the sum of the logarithmic Swan conductors of the $p$-primary parts of those characters is at most $rt_i$. For $p^{e+1}>\max_i t_i$, the $p^e$th power of each $p$-primary character extends etale over $X'$.
\end{corollary}

\begin{proof}
Write $G$ for the image of the representation and $J$ for the image of $I$. The quotient map $\pi_1(U)\to G/J$ factors through $\pi_1(X)$. Take $X'$ corresponding to its kernel. The image of $\pi_1(U')$ is exactly $J$, which is abelian. Every irreducible representation of a finite abelian group over an algebraically closed field is one dimensional, so the semisimplification has $r$ character constituents, counted with multiplicity. Their $p$-primary parts are finite characters valued in $\mathbb Q_p/\mathbb Z_p$ after a choice of compatible roots of unity. Theorem~\ref{thm:uniform-conductors} bounds each one by $t_i$, independently of $X'$, and its Witt-filtration argument gives the extension assertion. Summing proves the stated inequality.
\end{proof}

\begin{example}[The conductor bound is attained]
For the target surface of Theorem~\ref{thm:B}\textup{(ii)}, the single exceptional curve has genus two and square $-1$, so $t=2$. The quadratic character of its displayed cover has logarithmic Swan conductor exactly two. Indeed, on the radial chart put $x=a/t^2$ and $u=c/t$. The cover equation becomes
\[
 u^2+tu=x,\qquad (u/t)^2+(u/t)=x/t^2.
\]
The residue of $x$ is not a square in $k(C)$ because $dx\ne0$. An Artin--Schreier coboundary that could lower the pole order two would have to be the square-plus-itself of an element of valuation $-1$. Its leading coefficient is a square in $k(C)$, so it cannot cancel $x$. An element of smaller valuation creates a higher pole, and one of nonnegative valuation changes no pole. The minimal pole order is therefore two, which is the logarithmic Swan conductor. The integral equation $u^2+tu=x$ has derivative $t$ and different exponent one. Thus the usual perfect-residue-field relation between Swan and different cannot be imposed on this inseparable-residue extension.
\end{example}

\begin{remark}
The Swan sum in Corollary~\ref{cor:coefficients} is defined through its rank-one constituents on the displayed etale cover. No comparison with a higher-rank ramification filtration is needed. The theorem supplies a uniform geometric bound while the ranks and monodromy groups vary. By contrast, ordinary first-cohomology bounds now follow immediately from the full local finite-generation theorem, \cite{LocalFG}: if a profinite group has $d$ generators, then $\dim H^1(G,V)\le(d-1)\dim V+\dim V^G$, since a cocycle is determined by its values on those generators and the coboundaries have dimension $\dim V-\dim V^G$. Such a group also has at most $|\operatorname{GL}_r(\mathbb F_q)|^d$ representations of rank $r$ over $\mathbb F_q$. These group-theoretic consequences are distinct from the numerical conductor vector.
\end{remark}
\subsection{One abelian cover and metabelian coefficient systems}
This section makes the uniformity of the conductor vector useful for varying coefficient fields and monodromy groups. One cover of the puncture removes every abelian inertia action. On a resolution of that cover, the same vector then bounds all metabelian systems, in every rank.

We keep the notation $(A,U,X,D)$ of this section.

\begin{proposition}[One cover for all abelian monodromy]\label{prop:fixed-abelian-cover}
There is a connected finite etale Galois cover $U_0\to U$ with abelian Galois group such that the following holds. Let $A_0$ be the normalization of $A$ in $k(U_0)$, and fix any projective regular strict-normal-crossing resolution $X_0\to\Spec A_0$ that is an isomorphism over $U_0$. Every finite locally constant sheaf of sets on $U$ with abelian monodromy extends over $X_0$ after pullback to $U_0$. In particular one cover and one resolution work for all finite coefficient rings and all ranks of local systems with abelian monodromy.
\end{proposition}
\paragraph{Proof idea.} The exceptional kernel in the abelianization is finite. Choose one open subgroup disjoint from it: every abelian representation then loses its exceptional inertia after this same cover, independently of its coefficient ring and rank.

\begin{proof}
Put $Q=\pi_1(U)^{\mathrm{ab}}$ and
\[
 I=\ker\bigl(Q\longrightarrow\pi_1(X)^{\mathrm{ab}}\bigr).
\]
Theorem~\ref{thm:uniform-conductors} makes $I$ finite. A profinite group separates each nonidentity element from the identity by an open subgroup. Intersecting these subgroups for the finitely many nonidentity elements of $I$ gives an open subgroup $Q_0\subset Q$ with $Q_0\cap I=1$. Let $U_0$ be the connected cover corresponding to the inverse image of $Q_0$ in $\pi_1(U)$. Since $Q$ is abelian, this cover is Galois with finite abelian group $Q/Q_0$.

The ring $A$ is excellent. Its normalization $A_0$ in this finite extension is finite, normal and complete. A finite algebra over a henselian local ring is a product of local rings; since $A_0$ is a domain it is local, and its residue field is $k$. Thus the indicated resolutions exist. Fix one.

Let $v$ be the valuation of a generic exceptional component of $X_0$. The rational map from its valuation ring to $X$ extends by properness of $X$ over $A$. Every finite etale cover of $X$ therefore pulls back to an unramified cover of this valuation ring. The image of its inertia group in $Q$ lies in $I$. Since we have pulled back to $U_0$, this image also lies in $Q_0$, and is consequently trivial.

A finite locally constant sheaf with abelian monodromy is given by a finite permutation action factoring through $Q$. The preceding calculation makes its pullback unramified at every generic exceptional point of $X_0$. Normalize $X_0$ in the corresponding finite etale cover of $U_0$, component by component. The normalization is finite, and it is unramified at all codimension-one points. Purity on the regular scheme $X_0$ makes it etale everywhere \cite[Tag~0BMB]{Stacks}. This extends the finite locally constant sheaf. Every morphism or finite algebraic structure on that sheaf extends as well: a morphism of finite etale covers over a dense open of a normal scheme extends uniquely. The choices of $Q_0$, $U_0$ and $X_0$ were independent of the sheaf.
\end{proof}

\begin{theorem}[The uniform vector after one abelian cover]\label{thm:metabelian-vector}
Choose $U_0$ and $X_0$ as in Proposition~\ref{prop:fixed-abelian-cover}. Write $D_0=\bigcup E_a$ for the exceptional divisor, and put
\[
 B_0=(E_aE_b),\qquad
 k_{0,a}=\max\{0,2g(E_a)-2+\nu_a\},\qquad
 t_0=(-B_0)^{-1}k_0,
\]
where $\nu_a$ counts the crossings on $E_a$. Let $\Lambda$ be any finite field of characteristic different from $p$, and let $M$ be any finite-dimensional continuous $\Lambda$-representation of $\pi_1(U)$ with finite metabelian image. At the generic point of $E_a$, every Abbes--Saito logarithmic break of $M|_{U_0}$ is at most $t_{0,a}$. Neither the cover, the resolution nor the bound depends on $\Lambda$, the rank, or the metabelian image.
\end{theorem}
\paragraph{Proof idea.} On the fixed cover, exceptional inertia lies in the abelian commutator subgroup of each metabelian image. Its character constituents are therefore governed by the earlier conductor vector; Kato--Saito's rank-one comparison transfers that bound to logarithmic breaks.

\begin{proof}
Let $\Gamma$ be the finite image of the representation. Its commutator subgroup $\Gamma'$ is abelian. The quotient representation into $\Gamma/\Gamma'$ extends over $X_0$ after pullback by Proposition~\ref{prop:fixed-abelian-cover}. Therefore the image of
\[
 \ker\bigl(\pi_1(U_0)\longrightarrow\pi_1(X_0)\bigr)
\]
in $\Gamma$ is contained in $\Gamma'$ and is abelian.

Apply Corollary~\ref{cor:coefficients} to $X_0$ and $M|_{U_0}$. For a finite extension $\Lambda/\mathbb F_\ell$, first restrict scalars and then, over $\overline{\mathbb F}_\ell$, select the direct summand corresponding to a chosen embedding of $\Lambda$; a sum of characters remains a sum of characters on this summand. It gives a connected finite etale cover $X_1\to X_0$ on which the geometric semisimplification of the pulled-back representation is a sum of characters. Every one of those characters has Kato logarithmic conductor at most $t_{0,a}$ at a component above $E_a$: the conductor vector is unchanged by this etale cover, by Theorem~\ref{thm:uniform-conductors}.

Kato--Saito's comparison identifies the Kato conductor of a finite-order character with its Abbes--Saito logarithmic break \cite[Theorem~1.3]{KatoSaito2019}. It applies to the completed divisorial field without a perfect-residue hypothesis. A character over an algebraic closure of $\Lambda$ has finite cyclic image; identifying that image with complex roots of unity leaves its kernel on every ramification group unchanged, so the comparison applies to precisely the characters used here. The prime-to-$p$ part has logarithmic break zero.

At positive logarithmic levels, the image of a ramification group is a finite $p$-group. Its representations over $\Lambda$ are semisimple. Its invariants are therefore exact, and it acts trivially on a representation if and only if it acts trivially on every composition factor. Thus the character bound controls the whole pulled-back representation, including its nonsemisimple extensions as a representation of the full monodromy group.

Finally, $X_1\to X_0$ gives an unramified extension of each completed divisorial field. Abbes--Saito logarithmic ramification is unchanged by unramified base extension \cite[Proposition~3.15(3)]{AbbesSaito2002}. The break bound descends from $X_1$ to $X_0$, proving the assertion.
\end{proof}

\begin{remark}[Maximum break and total Swan conductor]
The theorem bounds the maximum break. For a rank-$r$ system it consequently bounds the rank-weighted logarithmic Swan conductor at $E_a$ by $r t_{0,a}$. These are different quantities: a direct sum of $r$ copies of one character of positive conductor $c$ has maximum break $c$ and total Swan conductor $rc$. The hypothesis that the commutator image is abelian is used only to make exceptional inertia abelian after the single fixed cover.
\end{remark}

\subsection{An explicit generator bound for the full tame group}
The following numerical form uses the standard tame-curve method. It concerns the full tame quotient, which may have finite quotients of order divisible by $p$.

\begin{proposition}[Generators from a resolution]
Let $\Delta$ be the dual graph of the connected exceptional divisor $D$. Put $g_i=g(C_i)$ and let $\nu_i$ count its crossing points. The group classifying finite covers of $U$ tamely ramified along $D$ has at most
\[
 d_X=\sum_i(2g_i+\nu_i+1)+b_1(\Delta)
\]
topological generators. If $D$ is empty, the group is trivial and the bound is interpreted as zero.
\end{proposition}
\begin{proof}
Every cover tame along $D$ becomes \'etale on the root stack $\mathfrak X_N$ for some $N$ prime to $p$, by Abhyankar's lemma. As $A$ is henselian, a connected cover of $\mathfrak X_N$ stays connected on its exceptional fibre $\mathfrak D_N$. That fibre is a nodal curve whose components are $\mu_N$-gerbes over root curves. So its group is generated by the elements of the tame groups of the $C_i$ minus their crossing points ($2g_i+\nu_i$ for each, by SGA~1, XIII, 2.12), one central element for each band, and one element for each loop of the dual graph.

For an integer $N$ prime to $p$, form the stack $\mathfrak X_N$ which takes an $N$th root of each exceptional component, and let $\mathfrak D_N$ be its reduced exceptional substack. A root stack here can be defined by its elementary charts. At a smooth boundary point with local equation $x=0$ the chart is
\[
 [\Spec R[u]/(u^N-x)\,/\,\mu_N],
\]
and at a crossing with equations $x,y$ it is
\[
 [\Spec R[u,v]/(u^N-x,v^N-y)\,/\,\mu_N^2].
\]
The charts glue by the changes of local trivialization of the divisor line bundles. Etale covers on these charts mean finite etale algebras with the indicated compatible group actions.

First, $\pi_1(\mathfrak D_N)\to\pi_1(\mathfrak X_N)$ is surjective. To see this without assuming a stack version of proper base change, let $\mathfrak Y\to\mathfrak X_N$ be a connected finite etale cover. In either displayed chart its pullback is a finite etale scheme $W$ over the affine scheme in the numerator. The invariant algebra of $W$ is finite over $R$: it is a submodule of a finite module over the noetherian ring $R$. These algebras glue to a finite coarse scheme $Y\to X$. Its topology agrees with the quotient topology of $\mathfrak Y$, so $Y$ is connected and proper over $A$.

A connected proper scheme over a henselian local ring has connected closed fibre \cite[Tag~0A48]{Stacks}. Moreover invariants under $\mu_N$ or $\mu_N^2$ commute with reduction to the residue field: averaging gives an idempotent projection onto the invariants because $N$ is invertible. The closed fibre of $Y$ is therefore the coarse space of the closed fibre of $\mathfrak Y$, which is connected. Passing to the reduced fibre changes no underlying topology. Thus the restriction of every connected finite etale cover to $\mathfrak D_N$ remains connected, proving the surjectivity.

Normalize $\mathfrak D_N$. The component over $C_i$ is a banded $\mu_N$-gerbe over the root curve obtained by taking roots at its $\nu_i$ crossing points. In a finite quotient of its fundamental group, the image of the generic relative $\mu_N$ is cyclic and central: the band acts naturally on every fibre functor and hence commutes with its automorphisms. Killing that cyclic image makes the cover descend to the root curve. On a neutralizing etale chart this is simply descent of an equivariant finite etale algebra on which the relative $\mu_N$ acts trivially.

The fundamental group of the root curve is a quotient of the tame fundamental group of $C_i$ minus its crossing points. Its covers restrict to tame covers on that open curve, and a connected cover stays connected on the dense open because the root curve is normal. The full tame-curve group has at most $2g_i+\nu_i$ generators by SGA~1, XIII, Corollary~2.12 \cite{GrothendieckSGA1}. Lifting these generators and adjoining one generator of the central cyclic image bounds the number for each normalization component by $2g_i+\nu_i+1$, independently of $N$.

Finite etale covers of the nodal stack $\mathfrak D_N$ are obtained by gluing covers of its normalization components over the node substacks. The local assertion is explicit on
\[
 [\Spec k[[u,v]]/(uv)\,/\,\mu_N^2].
\]
The strictly henselian node and each strictly henselian branch have only trivial finite etale covers. On the quotient all three covering categories are therefore finite $\mu_N^2$-sets. Gluing identifies their two branch restrictions, and equivariant descent gives the asserted global description.

Choose a spanning tree of $\Delta$. Its gluing identifications identify the fibres used for the component actions. Each edge outside the tree adds one gluing element. In a connected finite torsor, the images of the component groups and these extra elements act transitively: otherwise their orbits would give a nontrivial decomposition of the component covers compatible with every gluing identification, hence a decomposition of the torsor. The generator bound is thus the sum of the component bounds plus $b_1(\Delta)$. No injectivity of an edge-group homomorphism is needed.

Every finite cover tame along the SNC boundary extends to some $\mathfrak X_N$, by the local Kummer form of Abhyankar's lemma and purity \cite[XIII, 5.2--5.3]{GrothendieckSGA1}. It follows that every finite quotient of the full tame group needs at most $d_X$ generators. By compactness of the $d_X$-th power of the profinite group, the full tame group itself is topologically generated by $d_X$ elements. For $D$ empty, purity identifies the puncture group with that of the strictly henselian regular local spectrum, which is trivial.
\end{proof}

\begin{remark}[A Witt-subtraction correction]
The restriction and pole-weight argument used in Theorem~\ref{thm:uniform-conductors} does not require coordinatewise Witt subtraction. In the final paragraph of the proof of Krishna--Majumder's Lemma~3.2, the displayed subtraction omits a carry term \cite[p.~13]{KrishnaMajumder}. In conventional coordinates on $W_2(\mathbb F_2)$, for example, $0-(1,0)=(1,1)$, not $(1,0)$.

The filtration assertion has the following direct justification. Give the $i$th conventional Witt coordinate weight $p^i$. Every monomial in the subtraction polynomial for coordinate $j$ has total weight $p^j$. In the reverse indexing used for the pole filtration, its exponents therefore satisfy $\sum_i e_i/p^i=1/p^j$. If both input coordinates have valuation at least $-n/p^i$, every carry monomial in coordinate $j$ has valuation at least $-n/p^j$. The same bound holds for their sum. Thus the filtration is closed under subtraction; the restriction map still divides its pole bound by $p$. This repairs the displayed identity's use without changing the conductor theorem.
\end{remark}

\begin{proof}[Proof of Theorem~\ref{thm:C}]
Part~\textup{(i)} is Theorem~\ref{thm:uniform-conductors}, and part~\textup{(ii)} is Proposition~\ref{prop:fixed-abelian-cover} together with Theorem~\ref{thm:metabelian-vector}.
\end{proof}

\section{Uniform all-rank ramification and non-finite-generation}\label{sec:allranks}

We use the nonlogarithmic conductor $c(L/K)$ of a finite separable extension of complete discretely valued fields in the sense of Abbes--Saito: it is the infimum of the positive rational radii for which the embeddings into an algebraic closure biject with the geometric connected components of the associated tube. This convention gives conductor one for nontrivial tame ramification. Over a perfect residue field the nonlogarithmic filtration is the classical upper filtration shifted by one, whereas the logarithmic filtration is the classical upper filtration \cite[Propositions~3.7(3) and~3.15(4)]{AbbesSaito2002}.

\begin{lemma}[A rational tube bound]\label{lem:rational-tube}
Let $A$ be a complete discrete valuation ring of positive residue characteristic, with fraction field $K$ and uniformizer $\pi$. Let $B$ be its integral closure in a finite separable field extension $L/K$, and let $e$ and $\delta$ be the ramification index and different exponent. If $\Omega_{B/A}=0$, then $c(L/K)=0$. Otherwise let $\alpha$ be the largest elementary-divisor exponent of the torsion $B$-module $\Omega_{B/A}$. Then
\[
 c(L/K)\le\max\{1,2\alpha/e\}\le2\delta/e.
\]
No separability assumption is made on the residue extension.
\end{lemma}
\paragraph{Proof idea.} The largest elementary divisor of the differentials measures how far the equations are from having invertible Jacobian. Beyond twice that normalized defect, the inverse-Jacobian Newton argument separates the roots into the rational tubes used by Abbes--Saito.

\begin{proof}
Normalize valuations by $v(\pi)=1$, choose a uniformizer $w$ of $B$, and put $\gamma=\alpha/e$. Abbes--Saito, Lemma~7.1, gives a presentation
\[
 B=A[X_1,\ldots,X_n]/(f_1,\ldots,f_n).
\]
Let $J$ be the square Jacobian matrix. Its transpose presents $\Omega_{B/A}$. The equality $w^\alpha\Omega_{B/A}=0$ gives a scaled left inverse of $J$; over $L$ it is also a right inverse. Thus there is a matrix $H$ over $B$ with $JH=w^\alpha I_n$. Choose integral polynomial lifts of $H$, $w$, $u=w^e/\pi\in B^\times$, and $u^{-1}$. Each of the identities
\[
 JH=w^\alpha I_n,\qquad w^e=\pi u,\qquad uu^{-1}=1
\]
holds modulo $(f_1,\ldots,f_n)$, so its error at an integral point of the tube $v(f_i(x))\ge a$ has valuation at least $a$.

Take a rational number $a>\max\{1,2\gamma\}$ and work over a complete algebraically closed valued extension of $K$. The unit identity implies that $u(x)$ is a unit. Since $a>1$, the second identity gives $v(w(x))=1/e$. Consequently
\[
 J(x)H(x)=w(x)^\alpha(I_n+E(x)),\qquad
 v(E(x))\ge a-\gamma>0.
\]
It follows that $J(x)$ is invertible and all entries of $J(x)^{-1}$ have valuation at least $-\gamma$.

Starting from $x_0=x$, apply Newton iteration
\[
 x_{m+1}=x_m-J(x_m)^{-1}f(x_m).
\]
If the equation error has valuation at least $a_m$, the correction has valuation at least $a_m-\gamma$ and integral Taylor expansion gives a new error of valuation at least $2(a_m-\gamma)$. The lower bounds
\[
 a_m=2\gamma+2^m(a-2\gamma)
\]
tend to infinity. Every iterate remains integral and in the original tube, so the inverse bound applies at each step. The sequence converges to a zero $z$ with $v(x-z)\ge a-\gamma>\gamma$. The zeros are precisely the finitely many embeddings of $L$, since $B[1/\pi]=L$.

Distinct zeros have distance valuation at most $\gamma$. Indeed, if $z'=z+h$ and $b=v(h)>\gamma$, Taylor expansion gives $h=-J(z)^{-1}Q(h)$ with $v(Q(h))\ge2b$, hence $b\ge2b-\gamma>b$, a contradiction. After a finite splitting extension also containing elements of the required rational valuations, intersect the tube with the closed polydiscs $v(x-z)\ge a-\gamma$ about its zeros. Newton iteration shows that these rational affinoid subdomains cover all geometric points, and the distance bound shows that they are disjoint. They therefore form a finite admissible open-and-closed partition. Every geometric component of the tube contains a zero by \cite[Proposition~6.2(i)]{AbbesSaito2002}; the partition shows that no component contains two. Thus embeddings biject with components. Taking the infimum over these $a$ proves the first inequality.

For a finite flat complete intersection, the different is the zeroth Fitting ideal of $\Omega_{B/A}$ \cite[Lemma~49.12.3, Tag~0BWB]{Stacks}. Its exponent is the sum of the elementary-divisor exponents, so $\alpha\le\delta$. Moreover $\delta\ge e-1$, with equality exactly for a tame extension \cite[Appendix, Proposition~A.3]{AbbesSaito2002}. If the extension is ramified and $e\ge2$, then $2\delta/e\ge1$. If it is ramified and $e=1$, then $\delta$ is a positive integer and the same inequality holds. This proves the second inequality. Finally $\Omega_{B/A}=0$ means that the finite flat map is etale, and its conductor is zero \cite[Proposition~6.4(iii)]{AbbesSaito2002}.
\end{proof}

\begin{remark}
The coefficient two in a universal bound of the form $c(L/K)\le C\delta/e$ cannot be decreased: a tamely ramified quadratic extension in odd residue characteristic has $\delta/e=1/2$ and conductor one. This does not claim optimality of the larger intersection bound below. The elementary integer consequence is $c(L/K)\le2M$ whenever $\pi^M\Omega_{B/A}=0$: in the ramified case $M\ge1$ and $\alpha/e\le M$.
\end{remark}

\begin{proposition}[Uniform normalized different]\label{prop:uniform-different}
In the notation of Theorem~\ref{thm:D}\textup{(i)}, every connected finite Galois cover in the stated category satisfies
\[
 \sum_i c_i\frac{\delta_i}{e_i}\le (K_Y+D)\cdot A+\sum_i\frac{a_i}{f_i}\le (K_Y+D)\cdot A+\sum_i a_i,
\]
where $f_i$ is the full residue degree at a prolongation of $E_i$ (the sharper term $\sum_i a_i/f_i$ also appears in \cite{LocalFG} when $D=0$).
An exceptional cycle $A$ with the required positive coefficients and intersections always exists.
\end{proposition}
\paragraph{Proof idea.} Choose one strictly anti-nef exceptional cycle and intersect it with the relative canonical formula on a relatively minimal resolution of the cover. The remaining exceptional curves contribute with the required sign, leaving a bound that is independent of the degree and group of the cover.

\begin{proof}
The existence of an integral cycle $A$ with $a_i>0$ and $c_i=-A\cdot E_i>0$ follows immediately from Lemma~\ref{lem:m-matrix} applied to $M=-(E_i\cdot E_j)$.

Normalize $S$ and $Y$ in the covering field and resolve the latter normalization. Surface resolution gives a smooth surface $Z$, proper over the normalization $S'$ of $S$, and a proper generically finite morphism $f:Z\to Y$ of degree $n$ \cite[Theorem~54.14.5, Tag~0BGP]{Stacks}. Contract every smooth rational $(-1)$-curve mapping to a point of $Y$, and repeat until none remains. These contractions exist and preserve projectivity over the affine germ \cite[Lemma~54.16.8, Tag~0C2M]{Stacks}. The map to $Y$ descends through a contraction: its graph image over the contracted smooth surface is proper and quasi-finite, since the contracted curve maps to one point. The projection is finite birational onto a normal surface and hence an isomorphism. The process terminates because each contraction removes one exceptional component.

Write $F_{i\lambda}$ for the curves dominating $E_i$ and $Q_j$ for the point-mapped components in the support of $f^*A$. They are exceptional over the finite set of points of $S'$ above $s$, so each has negative self-intersection. Adjunction gives
\[
 K_Z\cdot F_{i\lambda}\ge-1,\qquad K_Z\cdot Q_j\ge0.
\]
For the second assertion, a negative value would force arithmetic genus zero and self-intersection $-1$, hence a smooth rational $(-1)$-curve that should have been contracted. The coefficient of $F_{i\lambda}$ in $f^*A$ is $a_i e_{i\lambda}$, and the coefficients of the $Q_j$ are nonnegative. Since
\[
 \sum_\lambda e_{i\lambda}f_{i\lambda}=n
\]
with $f_{i\lambda}=f_i$ the full residue degree (independent of $\lambda$ by Galois conjugacy, including its inseparable part), we have $\sum_\lambda e_{i\lambda}=n/f_i$ and obtain
\begin{equation}\label{eq:canonical-lower}
 K_Z\cdot f^*A\ge-\sum_i a_i\sum_\lambda e_{i\lambda} = -n\sum_i\frac{a_i}{f_i} \ge -n\sum_i a_i.
\end{equation}

The determinant of the differential gives an effective relative canonical divisor $R_f$, with $K_Z=f^*K_Y+R_f$. Near the generic point of every $F_{i\lambda}$ the map is quasi-finite, so the coefficient of $R_f$ there is $\delta_{i\lambda}$, also when the residue extension is inseparable \cite[Lemma~49.12.6, Tag~0BWJ]{Stacks}. A point-mapped curve has zero intersection with $f^*A$. The remaining part $R_{\mathrm{hor}}$ dominates $D$. Tameness at an original boundary divisor implies different exponent $e-1$ and separable residue extension there. Thus its coefficient in $f_*R_{\mathrm{hor}}$ is
\[
 \sum_\lambda(e_\lambda-1)f_\lambda
 =n-\sum_\lambda f_\lambda\le n.
\]
There are no other horizontal ramification components. Because $A$ and $D$ have no common components, their intersections are nonnegative. Projection therefore gives
\begin{align*}
 K_Z\cdot f^*A
 &=nK_Y\cdot A-\sum_i c_i\sum_\lambda
       \delta_{i\lambda}f_{i\lambda}
       +R_{\mathrm{hor}}\cdot f^*A\\
 &\le n(K_Y+D)\cdot A-
       n\sum_i c_i\delta_i/e_i.
\end{align*}
The last equality uses Galois conjugacy of the valuation rings: $e_{i\lambda}$ and $\delta_{i\lambda}$ do not depend on $\lambda$. No equivariant resolution is needed. Combining this inequality with \eqref{eq:canonical-lower} proves the assertion.

For a cover of the strict henselization, the cover and its finite Galois action descend to an etale neighborhood of the germ. The exceptional curves and their intersection numbers remain unchanged because the residue field is algebraically closed. The same proof applies there.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:D}\textup{(i)}]
Each term in Proposition~\ref{prop:uniform-different} is nonnegative, so $\delta_i/e_i\le C_A/c_i$. Apply Lemma~\ref{lem:rational-tube} to the completed valuation rings. Any finite cover is dominated by its Galois closure, which stays in the same tame original-boundary category; bounds pass to quotients and therefore to all finite-monodromy representations. The logarithmic filtration is contained in the nonlogarithmic filtration \cite[Proposition~3.15(1)]{AbbesSaito2002}, so the same upper bound works for both.

For one smooth exceptional curve of genus $g\ge2$ and square $-d$, Proposition~\ref{prop:single-curve-residue} gives
\[
 \frac{\delta}{e}\le1-\frac1e+
 \frac{2g-2}{d}\left(1-\frac1{f^{\mathrm{insep}}}\right)
 \le1+\frac{2g-2}{d}.
\]
Here $f^{\mathrm{insep}}$ is the inseparable residue degree. A further application of the tube bound proves the stated improvement.
\end{proof}

For a smooth connected quasi-projective variety over an algebraically closed field of characteristic $p>0$, Esnault and Srinivas obtain finite generically \'etale covers of bounded degree which make $\overline{\mathbb Q}_\ell$-local systems, $\ell\ne p$, of bounded rank and prescribed bounded ramification tame outside codimension two \cite[Theorem~1.1]{EsnaultSrinivas}. Their ramification bound is part of the input; the bound here is supplied by the geometry of the resolution and is independent of rank. Their correction to Corollary~1.3 replaces a claim about a fixed congruence quotient with the finite-quotient argument for the actual monodromy image \cite{EsnaultSrinivasErratum}. Neither their theorem nor Theorem~\ref{thm:D}\textup{(i)} identifies the sharp rank-one vector as a bound for arbitrary nonabelian exceptional monodromy.

\subsection{Residual genera, arithmetic defects, and rational chains}
The intersection argument also bounds the genera and separable ramification of exceptional residue curves. Its limits are visible in a family with fixed different and arbitrarily long rational chains.

\begin{proposition}[Residual genus and different]\label{prop:residual-genus}
Use the surface and boundary notation of Theorem~\ref{thm:D}\textup{(i)}. Let a connected finite cover of $S-T$, tame at the original divisorial boundary, have degree $n$; it need not be Galois. Resolve the normalization of $Y$ in its function field and contract the smooth rational $(-1)$-curves mapped to points of $Y$, obtaining $f:Z\to Y$. For a component $F$ dominating $E_i$, write $e_F$ for its ramification index and $g_F$ for the genus of its normalization. For a remaining point-mapped component $Q$ in $f^*A$, write $m_Q$ for its coefficient and $g_Q$ for its normalized genus. Then
\[
 2\sum_i\sum_{F/E_i}a_i e_Fg_F+\sum_Qm_Qg_Q\le nC_A.
\]
Let $g_i$ be the genus of the normalization $E_i^\nu$. Factor $F^\nu\to E_i^\nu$ into an iterated relative Frobenius followed by a separable map $C_F\to E_i^\nu$, and let $\Delta_F$ be the different divisor of the latter map. Then
\[
 \sum_i\sum_{F/E_i}a_i e_F\deg\Delta_F
 \le n\left(C_A+2\sum_{g_i=0}a_i\right).
\]
\end{proposition}

\paragraph{Proof idea.} The canonical-intersection argument already used for the different bound also controls the genera of the normalized residual curves. Keeping their genus and separable-different terms instead of discarding them yields the two inequalities, with relative Frobenius separated from the separable curve map.

\begin{proof}
Every component under consideration is exceptional over the normalization of the surface germ, so it has negative integral self-intersection. Adjunction gives
\[
 K_Z\cdot F=2p_a(F)-2-F^2\ge2g_F-1.
\]
For a point-mapped component $Q$, the minimality just imposed gives $K_Z\cdot Q\ge0$: a negative value would force arithmetic genus zero and square $-1$, hence a smooth rational curve that should have been contracted. If $g_Q\ge1$, adjunction gives the stronger bound $K_Z\cdot Q\ge2g_Q-1\ge g_Q$. Thus $K_Z\cdot Q\ge g_Q$ in every case.

The coefficient of $F/E_i$ in $f^*A$ is $a_i e_F$. The Jacobian calculation in Proposition~\ref{prop:uniform-different}, before using Galois conjugacy, gives
\[
 K_Z\cdot f^*A\le n(K_Y+D)\cdot A.
\]
For clarity, every vertical Jacobian coefficient is nonnegative and is multiplied, by projection, by $A\cdot E_i<0$. A point-mapped curve has intersection zero with $f^*A$. The horizontal Jacobian is bounded after pushforward by $nD$, because tame different exponents equal $e-1$. These facts prove the displayed inequality without any Galois hypothesis. Combining it with adjunction yields
\[
 2\sum_i\sum_{F/E_i}a_i e_Fg_F+\sum_Qm_Qg_Q
 \le n(K_Y+D)\cdot A+\sum_i a_i\sum_{F/E_i}e_F.
\]
At the generic point of $E_i$, the full residue degrees satisfy
$\sum_{F/E_i}e_F[k(F):k(E_i)]=n$. Hence $\sum e_F\le n$, proving the first bound.

The normalized curves are smooth and proper over the perfect field $k$. Purely inseparable maps between them are iterated relative Frobenius maps and preserve genus; see \cite[Tags~0CCZ, 0CD0 and~0CD2]{Stacks}. If $s_F$ is the separable degree, Riemann--Hurwitz gives
\[
 \deg\Delta_F=2g_F-2-s_F(2g_i-2)
\]
by \cite[Tag~0C1B, Lemma~53.12.2]{Stacks}. For $g_i\ge1$, this is at most $2g_F$. For $g_i=0$, it is at most $2g_F+2s_F$. Multiply by $a_i e_F$, sum, and use $\sum_{F/E_i}e_Fs_F\le n$ and the first bound. This proves the second assertion. Normalizing the target components shows why their smoothness was not needed.
\end{proof}

\begin{lemma}[Arithmetic defect over a proper curve]\label{lem:arithmetic-defect}
Let $Y$ be a smooth integral surface over $k$, let $E\subset Y$ be a smooth connected proper curve of genus $g$, and let $\pi:Y'\to Y$ be finite, generically separable of degree $n$, with $Y'$ normal and every component dominating $Y$. Suppose every ramification index above the generic point of $E$ is one. Let $D_\pi$ be the trace-discriminant divisor of $\pi_*\mathcal O_{Y'}$, and put $C=Y'\times_YE$. Then $C$ is reduced. If $F^\nu$ are its normalized components, of genera $g_F$, and
\[
 \delta(C)=\dim_k H^0(C,\nu_*\mathcal O_{C^\nu}/\mathcal O_C),
\]
then
\[
 \delta(C)=\sum_F(1-g_F)-n(1-g)+\frac{D_\pi\cdot E}{2}.
\]
If $s_F$ and $\Delta_F$ are the separable degree and different divisor after removing the purely inseparable part of $F^\nu\to E$, then
\[
 2\delta(C)+\sum_F\deg\Delta_F
 =2(g-1)\left(n-\sum_Fs_F\right)+D_\pi\cdot E.
\]
If $D_\pi$ is supported on fixed divisors $D_j$ with coefficients at most $c_jn$, then $\delta(C)\le C_En$, where one may take
\[
 C_E=g+\frac12\sum_jc_j|D_j\cdot E|.
\]
\end{lemma}

\begin{proof}
A normal surface is Cohen--Macaulay. Miracle flatness for the finite dominant morphism to the regular surface $Y$ shows that $\mathcal B=\pi_*\mathcal O_{Y'}$ is locally free of rank $n$; see \cite[Tag~00R4]{Stacks}. The ramification-index hypothesis makes its fibre over the generic point of $E$ a product of fields, including possibly inseparable fields. Thus $C$ is generically reduced. Flatness makes $\mathcal O_C$ torsion-free over $\mathcal O_E$, so its generically zero nilradical is zero.

The trace pairing $\mathcal B\to\mathcal B^\vee$ is generically nonsingular by separability. Its determinant is a section of $(\det\mathcal B)^{-2}$ with divisor $D_\pi$, as in \cite[Tag~0BVH]{Stacks}. Consequently
\[
 \deg(\mathcal B|_E)=-\frac12D_\pi\cdot E,
 \qquad
 \chi(C,\mathcal O_C)=n(1-g)-\frac12D_\pi\cdot E.
\]
The second equality is Riemann--Roch on $E$ and finite pushforward. The normalization exact sequence has quotient of finite length $\delta(C)$ and gives
\[
 \chi(C,\mathcal O_C)=\sum_F(1-g_F)-\delta(C).
\]
This proves the first identity. Add the Riemann--Hurwitz identities
$\deg\Delta_F=2g_F-2-s_F(2g-2)$ to twice that identity to obtain the second.

There are at most $n$ normalized components, all with nonnegative genus. Also
$|D_\pi\cdot E|\le n\sum_jc_j|D_j\cdot E|$.
The first identity therefore gives
$\delta(C)\le n-n(1-g)+(n/2)\sum_jc_j|D_j\cdot E|=C_En$.
\end{proof}

\begin{remark}[From different to discriminant]
At a divisorial valuation, the discriminant coefficient is $\sum_F f_F\delta_F$, where $f_F$ is the full residue degree. Indeed, the trace determinant measures the length of the trace-dual lattice modulo the original lattice; its contribution at each valuation extension is $f_F\delta_F$. Thus a bound on $\delta_F/e_F$, together with $\sum e_Ff_F=n$, bounds the discriminant coefficient linearly in $n$. The condition $e_F=1$ in Lemma~\ref{lem:arithmetic-defect} makes the Cartier fibre reduced. Without it, generic nilpotents contribute to its Euler characteristic, and that argument gives no normalization-defect bound.
\end{remark}

\begin{example}[Fixed different and unbounded rational chains]
In characteristic two, for every $m\ge1$ put $N=2m+1$ and
\[
 X_m=\Spec k[x,y,z]/(z^2+xz+y^N),\qquad
 \pi_m:X_m\longrightarrow\mathbb A^2_{x,y}.
\]
The map is finite flat of degree two, generically separable, with normal source and etale outside the fixed divisor $x=0$. At the generic point of that divisor it has
\[
 e=1,\qquad f^{\mathrm{insep}}=2,\qquad
 f^{\mathrm{sep}}=1,\qquad\delta=1.
\]
Nevertheless its minimal resolution above the origin has a chain of $2m$ smooth rational $(-2)$-curves, with intersection determinant of absolute value $2m+1$. The reduced inverse image of $x=0$ has normalization defect $m$ at the origin.
\end{example}

\paragraph{Proof idea.} The generic branch equation keeps the degree and divisorial different fixed. At the closed point a change of variables exposes a rational double-point chain whose length grows with the exponent, showing exactly which singularity data the generic bound cannot control.

\begin{proof}
The equation is monic in $z$ and its derivative is $x$, proving finite freeness and the etale assertion. Set $u=x+z$ and $v=z$. Then
\[
 k[X_m]=k[u,v,y]/(uv+y^N).
\]
The polynomial is primitive and irreducible as a degree-one polynomial in $u$ over $k[v,y]$, so the ring is a domain. Its Jacobian entries are $v,u,y^{N-1}$; the oddness of $N$ is used here. The only singular point is the origin. The hypersurface is Cohen--Macaulay, so Serre's criterion, \cite[Tag~031S]{Stacks}, proves normality.

The quotient by $x$ is the domain $k[y,z]/(z^2+y^N)$, whose normalization is parametrized by $y=s^2$, $z=s^N$. Its fraction field is $k(s)$, purely inseparable of degree two over $k(y)$. Thus $(x)$ is the unique prime above the generic boundary point. Since it is a prime principal ideal in the normal surface, $x$ is a uniformizer in that height-one local ring, and $e=1$. The monogenic different is generated by the derivative $x$, hence has exponent one; see \cite[Tag~0BWB, Example~49.12.5]{Stacks}. The completed curve ring $k[[s^2,s^{2m+1}]]$ misses exactly the exponents $1,3,\ldots,2m-1$. Its normalization quotient has dimension $m$.

Here is a resolution valid in the stated characteristic. For $i=0,\ldots,N-1$, use an affine plane with coordinates $a_i,b_i$ and maps
\[
 u=a_i^{i+1}b_i^i,\quad
 v=a_i^{N-i-1}b_i^{N-i},\quad y=a_ib_i.
\]
Consecutive charts are glued on $b_i\ne0$ by
\[
 a_{i+1}=b_i^{-1},\qquad b_{i+1}=a_ib_i^2.
\]
Substitution verifies the three formulas on the overlap. To verify properness, blow up the ideal $(u,y)$. In the $u$-chart, $y=ua$ and $v=u^{N-1}a^N$, giving a smooth affine plane. In the $y$-chart, $u=yb$ and the remaining equation is $bv=y^{N-1}$. Repeat with $(b,y)$. That ideal is the unit ideal on the overlap with the first chart, so it glues there. Induction produces exactly the displayed affine charts. These blow-ups of coherent ideals are projective by \cite[Tag~02NS]{Stacks}. Their centres are Cartier away from the original singular point, where they are isomorphisms.

For $j=1,\ldots,N-1$, the exceptional curve is $a_{j-1}=0$ in chart $j-1$ and $b_j=0$ in chart $j$. The reciprocal coordinate transition makes it a projective line. Its normal-coordinate transition is $b_j=a_{j-1}b_{j-1}^2$, so its normal bundle has degree $-2$. Adjacent curves meet transversely once, and nonadjacent curves do not meet. There are no other exceptional components. Since none is a rational $(-1)$-curve, this resolution is minimal.

For a chain of length $t$, the determinant $D_t$ of the negative intersection matrix satisfies
\[
 D_0=1,\quad D_1=2,\quad D_t=2D_{t-1}-D_{t-2}.
\]
Induction gives $D_t=t+1$. Taking $t=2m$ proves the determinant assertion. The same charts give the resolution after completion at the origin.
\end{proof}

\begin{remark}[What the intersection bounds leave uncontrolled]
In this family the normalized residual genus and separable residual different are both zero. Its unbounded invariant is the arithmetic defect of the nonnormal boundary curve. A rational $(-2)$-curve also has zero canonical intersection, so Proposition~\ref{prop:residual-genus} cannot count such components. The example is local along a nonproper branch curve. It shows that degree and divisorial different alone cannot bound a resolution determinant; it does not produce a cover in the proper contracted-fibre setup. Lemma~\ref{lem:arithmetic-defect} explains the additional control available over a proper reduced fibre. None of these numerical inequalities alone counts covers or proves finite generation.
\end{remark}

\subsection{Why bounded ramification alone does not imply finite generation}
The preceding numerical bounds concern all finite quotients at once. The next construction shows why a further geometric argument is still needed for finite generation, even if one also has linear first-cohomology estimates.

\begin{proposition}[Simple covers with two branch values]\label{prop:simple-covers}
Let $k$ be algebraically closed of characteristic two and let $q=2^r\ge4$. There are arbitrarily many jointly linearly disjoint $\operatorname{PSL}_2(\mathbb F_q)$-covers of $\mathbb G_{m,k}$, each extending to a map of projective lines with branch values $0$ and $\infty$. The inertia at $0$ is tame cyclic of order $q+1$. At $\infty$ the lower ramification groups are
\[
 G_0=\mathbb F_q\rtimes\mathbb F_q^\times,
 \qquad G_1=\mathbb F_q,\qquad G_2=1.
\]
The positive classical upper break is $1/(q-1)$, so the nonlogarithmic Abbes--Saito break is at most $4/3$. These groups have three explicit generators.
\end{proposition}
\paragraph{Proof idea.} The projective-linear action gives explicit branch stabilizers and a short lower ramification filtration. Varying the resulting covers and using simplicity produces independent factors without increasing their local break bound; the proof also exhibits three generators.

\begin{proof}
In characteristic two the square map on $\mathbb F_q^\times$ is bijective, and hence
\[
 S_q=\operatorname{PSL}_2(\mathbb F_q)
 =\operatorname{SL}_2(\mathbb F_q)
 =\operatorname{PGL}_2(\mathbb F_q).
\]
Its order is $q(q^2-1)$ and it is nonabelian simple \cite[Theorem~3.5]{ConradPSL}. If $\lambda$ generates $\mathbb F_q^\times$, the matrices
\[
 u=\begin{pmatrix}1&1\\0&1\end{pmatrix},\qquad
 d=\begin{pmatrix}\lambda&0\\0&\lambda^{-1}\end{pmatrix},\qquad
 w=\begin{pmatrix}0&1\\1&0\end{pmatrix}
\]
generate $S_q$. Indeed, conjugates $d^jud^{-j}$ give all upper elementary matrices, since $\lambda^{2j}$ runs through the nonzero field elements. Conjugation by $w$ gives the lower elementary matrices, and elementary row reduction generates $\operatorname{SL}_2$.

Put $A=x^q-x$ and consider
\[
 J_q(x)=\frac{(x^{q^2}-x)^{q+1}}{(x^q-x)^{q^2+1}}
       =\frac{(A^{q-1}+1)^{q+1}}{A^{q(q-1)}}.
\]
For $g(x)=(ax+b)/(cx+d)$ over $\mathbb F_q$ and $m\ge1$,
\[
 g(x)^{q^m}-g(x)
 =\frac{\det(g)(x^{q^m}-x)}{(cx+d)^{q^m+1}}.
\]
The denominator exponents cancel in $J_q(g(x))$, and the remaining determinant power is a multiple of $q-1$. Thus $J_q$ is invariant. The second displayed expression follows from $x^{q^2}-x=A^q+A$. Its numerator and denominator are coprime and its degree is $q(q-1)(q+1)=|S_q|$. Therefore $k(x)^{S_q}=k(J_q)$, and the quotient map is separable.

The poles are exactly $\mathbb P^1(\mathbb F_q)$; the zeros are exactly $\mathbb P^1(\mathbb F_{q^2})\smallsetminus\mathbb P^1(\mathbb F_q)$. A rational point has the Borel stabilizer of order $q(q-1)$. A quadratic point has a nonsplit torus as stabilizer, of order $q+1$: after identifying a two-dimensional $\mathbb F_q$-vector space with $\mathbb F_{q^2}$, this torus is $\mathbb F_{q^2}^\times/\mathbb F_q^\times$. The orbit sizes are $q+1$ and $q(q-1)$, respectively, so each displayed set is one orbit. Every nonidentity fractional linear transformation has its fixed points over an extension of degree at most two. There are no other ramified points and hence exactly two branch values.

At infinity use the parameter $z=1/x$. A translation by $b\ne0$ sends $z$ to $z/(1+bz)$, whose difference from $z$ has order two. A stabilizer element with nontrivial multiplier has difference of order one. This proves the lower filtration. Herbrand's formula gives upper break $1/(q-1)$. The residue field is perfect, so the comparison \cite[Propositions~3.7(3) and~3.15(4)]{AbbesSaito2002} gives nonlogarithmic break $1+1/(q-1)\le4/3$ at infinity and one at the tame branch.

For $c\in k^\times$ take the map $t=cJ_q(x)$ and restrict over $\mathbb G_m$. Distinct constants give inequivalent extensions of $k(t)$. To prove this, observe that the normalizer of $S_q$ in $\operatorname{PGL}_2(k)$ equals $S_q$. A normalizing transformation preserves the union of the fixed points of the involutions, which is exactly $\mathbb P^1(\mathbb F_q)$. Its values at $0,1,\infty$ therefore show that it is defined over $\mathbb F_q$. It belongs to $S_q$ and fixes $J_q$. An isomorphism between two of the displayed extensions would induce such a normalizing transformation and force their constants to agree.

Finally, finitely many distinct Galois extensions with this same nonabelian simple group are jointly linearly disjoint. Induct on their number. A proper subdirect subgroup of a product of nonabelian simple groups, by Goursat's lemma, identifies two isomorphic simple factors diagonally. Such an identification would make the corresponding extensions equal, contrary to inequivalence. The same argument applies when pairwise nonisomorphic groups $S_q$ are included. Since $k^\times$ is infinite, arbitrarily many constants can be chosen.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:D}\textup{(ii)}]
The group is an infinite product of copies of the simple groups $S_i=\operatorname{PSL}_2(\mathbb F_{q_i})$, realized as a quotient of $\pi_1(\mathbb G_{m,k})$ by the covers of Proposition~\ref{prop:simple-covers}, whose breaks are bounded uniformly. Every finite quotient sees only finitely many factors, all perfect, and this gives the bounds on nilpotent quotients and on $H^1$. But the multiplicity $N_i$ of $S_i$ exceeds the number of $i$-tuples of elements of $S_i$, so for $i\geq d$ two coordinates of any $d$ elements agree, and the product is not finitely generated.

For $i\ge1$ set
\[
 q_i=2^{i+1},\qquad S_i=\operatorname{PSL}_2(\mathbb F_{q_i}),
 \qquad N_i=|S_i|^i+1,
 \qquad G=\prod_{i\ge1}S_i^{N_i}.
\]
The simple groups $S_i$ are pairwise nonisomorphic because their orders are strictly increasing. For each $i$, choose $N_i$ distinct scalar twists from Proposition~\ref{prop:simple-covers}. Every finite collection is linearly disjoint. Thus the associated map from $\pi_1(\mathbb G_{m,k})$ onto each finite subproduct is surjective. Its image in $G$ is compact, hence closed, and surjectivity on all finite subproducts makes it dense. It is consequently all of $G$.

Every finite quotient of $G$ factors through a finite subproduct. A ramification subgroup that acts trivially in each factor acts trivially in the compositum, and this remains true on passage to a quotient. The nonlogarithmic break bound $4/3$ therefore holds for all finite quotient covers, not just for the chosen simple covers.

Fix a finite group $F$. A nontrivial homomorphism $S_i\to F$ is injective, so it is impossible when $|S_i|>|F|$. Only finitely many $i$ and finitely many of their coordinates can contribute. Every continuous homomorphism $G\to F$ therefore factors through one fixed finite subproduct. There are only finitely many such homomorphisms.

If $H$ is an open subgroup of $G$, it contains a full tail
\[
 K_m=\prod_{i>m}S_i^{N_i}.
\]
Writing $P_m=\prod_{i\le m}S_i^{N_i}$, we have $H=H_0\times K_m$ for some subgroup $H_0\subset P_m$. Indeed, a lift of an element of $H_0$ can be multiplied by an element of the contained tail to remove its tail coordinate. Every finite nilpotent image of $K_m$ is trivial: it uses finitely many coordinates, and a nonabelian simple group has no nontrivial nilpotent quotient. Hence the maximal pronilpotent quotient of $H$ factors through the finite group $H_0$.

We prove the cohomology assertion in every coefficient characteristic. First let $P$ be a finite product of groups $S_i$, with repetitions allowed, and extend the coefficient field to an algebraic closure. Every simple $P$-module is an outer tensor product
\[
 V=\bigotimes_\nu V_\nu
\]
of simple modules for the factors. One can see this without semisimplicity of the group algebras: the radical of each tensor factor generates a nilpotent ideal in the full tensor algebra and therefore acts trivially on every simple module. The quotient is a tensor product of products of matrix algebras over the algebraically closed field, which has exactly the asserted simple modules.

If every factor acts trivially, then $V$ is trivial and $H^1(P,V)=0$, since $P$ is perfect. If exactly one factor acts nontrivially, inflation and the perfectness of the remaining factors reduce $H^1(P,V)$ to that factor. A cocycle is determined by its values on the three displayed generators, so its space has dimension at most $3\dim V$. The space of coboundaries has dimension $\dim V$, because $V$ has no invariants. Thus $\dim H^1(P,V)\le2\dim V$.

If at least two factors act nontrivially, write $P=A\times B$ with one active factor in $A$ and at least one in $B$, and write $V=V_A\otimes V_B$. The degree-one Hochschild--Serre sequence injects $H^1(P,V)$ into $H^1(A,V)^B$, because $V^A=0$. But
\[
 H^1(A,V)^B
 =\bigl(H^1(A,V_A)\otimes V_B\bigr)^B=0.
\]
The bound holds in all cases. Finite-group cohomology commutes with extension of the coefficient field. A composition series and the long exact cohomology sequence therefore give
\[
 \dim_\Lambda H^1(P,M)\le2\dim_\Lambda M
\]
for every finite-dimensional module over every finite field, including the characteristics dividing $|P|$.

For a continuous $G$-module $M$, choose $m$ such that $K_m$ acts trivially. Then
\[
 H^1(K_m,M)=\operatorname{Hom}_{\mathrm{cont}}(K_m,M)=0,
\]
because every finite image of the tail is perfect. Inflation identifies $H^1(G,M)$ with $H^1(P_m,M)$, proving the bound for $G$. For an open subgroup $H$, Shapiro's lemma applied to $\operatorname{Ind}_H^GM$, whose dimension is $[G:H]\dim M$, proves the stated bound.

Suppose finally that $G$ were topologically generated by $d$ elements. Choose $i\ge d$ and project to $S_i^{N_i}$. There are at most $|S_i|^d\le|S_i|^i$ possible ordered $d$-tuples of coordinate entries, while $N_i=|S_i|^i+1$. Two coordinates therefore receive identical tuples. Every word in the proposed generators has equal entries in those coordinates, so their subgroup lies in a proper diagonal subgroup. This contradicts surjectivity onto $S_i^{N_i}$ and proves that $G$ is not finitely generated.
\end{proof}

\begin{remark}
The wild branch occurs at an original boundary point of $\mathbb G_m\subset\mathbb P^1$. Thus $G$ is not claimed to be a quotient of the original-boundary tame group of this pair. Hiranouchi proves smallness for the group classifying curvewise bounded-ramification covers of a connected separated scheme of finite type over a finite field, with a fixed compactification and an effective Cartier divisor supported in its boundary \cite[Definition~2.2 and Theorem~3.4]{Hiranouchi2017}. The covers constructed here factor the geometric quotient map as
\[
 \pi_1(\mathbb G_{m,k})\twoheadrightarrow
 \pi_1^{\mathbf a}(\mathbb P^1_k,[0]+[\infty])
 \twoheadrightarrow G,
 \qquad \mathbf a=((4/3)^+,(4/3)^+),
\]
using Hiranouchi's nonlogarithmic divisorwise notation \cite[Definitions~2.1 and~2.3]{Hiranouchi2005}. The filtration subgroup at every level greater than $4/3$ acts trivially in every finite quotient of $G$, which proves the factorization. The displayed example establishes non-finite-generation together with the stated smallness and cohomology bounds over the algebraically closed field $k$. Fixed-rank bounded-ramification theorems also remain compatible with the example: the product construction uses simple groups of unbounded order and allows the local monodromy types to vary.
\end{remark}

\section{Uniform prime-to-\texorpdfstring{$p$}{p} second cohomology}\label{sec:h2}

\subsection{Proper normal surfaces and curvewise ramification}

In this section $k$ is algebraically closed of characteristic $p>0$, $S$ is a proper connected normal surface, $T\subsetneq S$ is closed, and $U=S-T$ is connected. Write
\[
 Q=\pi_1(U)/N,
\]
where $N$ is the closed normal subgroup generated by the wild inertia groups at the codimension-one points of $T$; the original-boundary group $Q(S,T)$ of \cite{LocalFG}. Thus a finite representation of $Q$ is tame at those original boundary points. Its ramification above the singular points is not assumed tame.

\begin{theorem}[Second cohomology]\label{thm:second-cohomology}
There is an integer $b=b(S,T)\ge0$ such that, for every finite field $\Lambda$ of characteristic different from $p$ and every finite-dimensional continuous $\Lambda[Q]$-module $M$,
\[
 \dim_\Lambda H^2(Q,M)\le b\dim_\Lambda M.
\]
If $H\subset Q$ is open, then
\[
 \dim_\Lambda H^2(H,M)\le b[Q:H]\dim_\Lambda M
\]
for every finite-dimensional continuous $\Lambda[H]$-module. Cohomology means continuous group cohomology.
\end{theorem}

\begin{proof}
The group cohomology is first moved into \'etale cohomology: $H^2(Q,M)$ injects into $H^2(\pi_1(U),M)$, because $N$ is generated by pro-$p$ groups, and then into $H^2_{\mathrm{et}}(U,\mathcal M)$. On a normal-crossing model $Y$ of $(S,T)$, Theorem~\ref{thm:D}\textup{(i)} bounds the logarithmic breaks of all these sheaves along the boundary by one constant. Hu and Teyssier's Betti bound \cite{HuTeyssierBetti} turns such a break bound into a bound for $h^2$ that is linear in $\dim M$. The exceptional curves of $Y$ above $U$ add an explicit Leray correction.

Put $G=\pi_1(U)$. The kernel $N$ acts trivially on a $Q$-module. Every continuous homomorphism from $N$ to the additive group of $M$ kills each generating wild pro-$p$ subgroup, since the coefficient characteristic differs from $p$. It therefore kills their conjugates and their closed generated subgroup. Thus $H^1(N,M)=0$. The five-term group-cohomology sequence gives an injection
\[
 H^2(Q,M)\lhook\joinrel\longrightarrow H^2(G,M).
\]

Let $\mathcal M$ be the finite locally constant sheaf on $U$ defined by $M$. There is also an injection
\[
 H^2(G,M)\lhook\joinrel\longrightarrow H^2_{\mathrm{et}}(U,\mathcal M).
\]
For completeness, the low-degree Cartan--Leray sequences for finite connected Galois covers give this assertion after passing to their directed system. First pass to a cover on which the coefficient sheaf is constant. Every class of degree one on any such cover is a torsor under a finite constant additive group; a further finite etale cover kills it. Hence the direct limit of these degree-one groups is zero. In the five-term sequences this removes the only possible kernel in degree two. Continuous group cochains with finite discrete coefficients factor through finite quotients, so their direct limit is the displayed continuous group cohomology. This proves the injection without assuming that $U$ is an etale $K(\pi,1)$.

Choose a smooth projective surface $Y$ and a proper birational map $h:Y\to S$ such that its reduced exceptional divisor and the reduced total transform of $T$ have normal crossings. Chow's lemma followed by surface resolution gives such a model. A proper birational map to a normal surface is an isomorphism outside a finite set $\Sigma\subset S$. Put $V=h^{-1}(U)$ and write $B=(Y-V)_{\mathrm{red}}$. The map $h_U:V\to U$ is proper with geometrically connected fibres; normality of $S$ and Stein factorization give connectedness. By proper base change,
\[
 (h_U)_*h_U^*\mathcal M=\mathcal M.
\]
The sheaf $R^1(h_U)_*h_U^*\mathcal M$ is supported on $\Sigma\cap U$. For $s$ in this finite set, let $E_s$ be the reduced exceptional fibre, let $\Gamma_s$ be its dual graph, and let $E_{s,j}$ be its smooth normalized components. Proper base change and the normalization exact sequence of the nodal curve give
\[
 \dim_\Lambda H^1(E_s,\Lambda)
 =2\sum_jg(E_{s,j})+b_1(\Gamma_s)=:\beta_s.
\]
Indeed, normalization has a skyscraper cokernel at the nodes; the degree-zero part of its long exact sequence is the vertex-to-edge cochain map of $\Gamma_s$, while each normalized component contributes $2g(E_{s,j})$ in degree one. The same formula holds for all finite coefficient fields of characteristic different from $p$. The restriction of $h_U^*\mathcal M$ to $E_s$ is the constant sheaf with fibre $M_s$. Consequently
\[
 h^0\bigl(U,R^1(h_U)_*h_U^*\mathcal M\bigr)
 \le \left(\sum_{s\in\Sigma\cap U}\beta_s\right)\dim_\Lambda M.
\]
The Leray spectral sequence, in total degree two, now gives
\begin{equation}\label{eq:leray-correction}
 h^2(U,\mathcal M)\le h^2(V,h_U^*\mathcal M)
       +\left(\sum_s\beta_s\right)\dim_\Lambda M.
\end{equation}
The only differential entering its term $E_2^{2,0}$ is $d_2^{0,1}$, whose source has the displayed bound. No vanishing of $R^2(h_U)_*$ is required. We use proper base change and Leray in their general torsion-sheaf forms \cite[Tags 095T and 03QC]{Stacks}.

There is a constant $R\ge0$, depending only on this model, such that the largest logarithmic break of $h_U^*\mathcal M$ at every component of $B$ is at most $R$, for every $\Lambda$ and $M$. At a strict transform of the original divisorial boundary the break is zero by tameness. At each exceptional component above $T$, apply Theorem~\ref{thm:D}\textup{(i)} to the algebraic germ at its image, with the local total boundary. There are finitely many such germs and components. Taking the maximum of their constants gives $R$. Exceptional components above $U$ lie inside $V$ and do not enter this boundary bound.

Hu and Teyssier's Betti theorem supplies a polynomial $P_2\in\mathbb N[x]$, depending only on the smooth proper pair $(Y,B)$, for which
\[
 h^2(V,h_U^*\mathcal M)\le P_2(R)\dim_\Lambda M
\]
simultaneously for all finite fields $\Lambda$ of characteristic different from $p$ \cite[Theorem~7.34]{HuTeyssierBetti}. When $B$ is empty the same assertion is the bounded-conductor-zero case; one may also apply the proper-smooth instance of their Theorem~7.15. Choose an integer
\[
 b\ge P_2(R)+\sum_{s\in\Sigma\cap U}\beta_s.
\]
The two injections and \eqref{eq:leray-correction} prove the first assertion. For the second, continuous Shapiro identifies $H^2(H,M)$ with $H^2(Q,\operatorname{Ind}_H^Q M)$; this induced module has dimension $[Q:H]\dim M$.
\end{proof}

\begin{corollary}[Finite central obstructions]
For the same integer $b$ and every finite abelian group $A$ of order prime to $p$, with any continuous $Q$-action,
\[
 |H^2(Q,A)|\le |A|^b.
\]
In particular, for trivial action there are at most $|A|^b$ equivalence classes of central extensions of $Q$ by $A$. For every integer $B_0\ge1$ there is an open normal subgroup $Q_{B_0}\subset Q$ on which every class in
$H^2(Q,\mathbb Z/d)$ restricts to zero, simultaneously for all $d\le B_0$ prime to $p$.
\end{corollary}
\begin{proof}
Take a composition series of the finite $Q$-module $A$. Every simple factor is a vector space over a finite prime field of characteristic different from $p$. The theorem bounds its second-cohomology cardinality by the $b$th power of its cardinality. For $0\to A_1\to A\to A_2\to0$, exactness gives
$|H^2(Q,A)|\le|H^2(Q,A_1)|\,|H^2(Q,A_2)|$.
Induction proves the bound. The classification of central extensions by continuous $H^2$ gives the stated interpretation for trivial action.

For each of the finitely many integers $d$ under consideration, the cohomology group is finite. A normalized continuous cocycle representing one of its elements is constant on sufficiently small cosets in $Q\times Q$, by compactness. Hence it factors through a finite quotient of $Q$. Its restriction to the kernel of that quotient is the zero cocycle, since normalization makes its value at $(1,1)$ zero. Intersect these finitely many open normal kernels, over the finitely many classes and $d$. The resulting subgroup has the required property.
\end{proof}

\begin{proposition}[One curvewise ramification divisor]\label{prop:curvewise-divisor}
There is a smooth projective surface $Y$, a strict normal-crossing divisor $B\subset Y$, a dense open $V=Y-B$ mapping to $U$, and an effective integral divisor $R_B$ supported on $B$, with the following property. The map $\pi_1(V)\to Q$ is surjective. For every finite local coefficient ring $\Lambda$ of residue characteristic different from $p$, every finite free continuous $\Lambda[Q]$-module, every smooth connected curve $C/k$, and every map $g:C\to Y$ whose generic point lies in $V$, the largest logarithmic break of the pulled-back local system at $x\in C$ is at most
\[
 \operatorname{mult}_x g^*R_B.
\]
The divisor is independent of the coefficient ring, its characteristic, and the rank.
\end{proposition}
\begin{proof}
Use a projective normal-crossing resolution of $(S,T)$ and remove every exceptional component as well as the strict transform of $T$. The resulting $V$ is a dense open of $U$ through an isomorphism onto its image. Connected finite etale covers of normal connected $U$ remain connected on this dense open, so $\pi_1(V)\to\pi_1(U)\to Q$ is surjective.

At each component of $B$ the generic logarithmic break is bounded uniformly. Original divisorial components are tame; exceptional components above $T$ have the bound of Theorem~\ref{thm:D}\textup{(i)}; exceptional components above $U$ have break zero because the system extends over the proper inverse image of $U$. Choose $R_B$ with integral coefficients at least these bounds. For a smooth variety with normal-crossing boundary, the generic logarithmic conductor divisor bounds the conductors after every smooth-curve pullback. This is Hu and Teyssier's semicontinuity theorem and its coherent-sheaf formulation \cite[Theorem~3.5, Remark~3.9, and Proposition~5.8(3)]{HuTeyssierRam}. Their remark explicitly extends the finite-field assertion to finite local coefficient rings with finite free stalks. Applying it to each pulled-back system proves the assertion.
\end{proof}

The divisor in Proposition~\ref{prop:curvewise-divisor} may be used in the wild Lefschetz theorem of Hu and Teyssier \cite[Theorem~1.4]{HuTeyssierLefschetz}. That theorem fixes a finite local coefficient ring and a rank bound, and gives finitely many hyperplane sections such that each permitted local system has its monodromy detected on at least one of them. The number of sections depends on those data. It does not assert that one curve surjects onto the group controlling all ranks and all coefficient rings. The second-cohomology theorem above concerns characteristics different from $p$; it does not supply the missing characteristic-$p$ relation bound needed to infer finite presentability.

\subsection{Tame second cohomology at a one-curve singularity}

This section bounds second cohomology directly from the exceptional curve, allowing an arbitrary finite abelian coefficient group of order prime to the characteristic.

\begin{lemma}[A strict local tame calculation]\label{lem:strict-local-tame}
Let $R$ be a strictly henselian regular local ring of residue characteristic $p$, let $t$ be part of a regular system of parameters, and put $W=\Spec R[1/t]$. Let $M$ be a finite locally constant abelian sheaf on $W$, of order prime to $p$, tamely ramified along $t=0$. If $B$ is a geometric fibre and $I_t=\prod_{\ell\ne p}\mathbb Z_\ell(1)$ is tame inertia, then
\[
 H^q(W,M)=H^q_{\mathrm{cont}}(I_t,B),\qquad
 H^q(W,M)=0\quad(q\ge2).
\]
For a topological generator $\sigma$ of $I_t$, the two possibly nonzero groups are $B^{I_t}$ and $B/(\sigma-1)B$, with the usual Tate twist in the identification of the second group. Each has order at most $|B|$.
\end{lemma}

\paragraph{Proof idea.} Abhyankar's lemma reduces the cover to a prime-to-characteristic Kummer tower. Purity identifies its cohomology, and transition maps kill the positive-degree part upstairs, leaving the cohomology of procyclic tame inertia.

\begin{proof}
For every positive integer $a$ prime to $p$, let
\[
 R_a=R[s]/(s^a-t),\qquad W_a=\Spec R_a[1/s].
\]
The ring $R_a$ is strictly henselian and regular: it is finite local over $R$, its residue field is unchanged, and $s$ replaces $t$ in a regular system of parameters. Abhyankar's lemma and purity make $M|_{W_a}$ constant for some $a$; the tame-cover comparison is stated precisely in \cite[Proposition~A.10]{HoshiLog}. We may then work over the cofinal tower of multiples of this $a$.

For a constant finite abelian group $B$ of order prime to $p$, absolute purity and the localization triangle give
\[
 H^0(W_a,B)=B,\quad H^1(W_a,B)=B(-1),\quad
 H^q(W_a,B)=0\quad(q\ge2).
\]
Indeed, a strictly henselian local scheme is acyclic for the etale global-section functor, and purity identifies cohomology supported on the regular divisor with the cohomology of that divisor shifted by two and twisted by minus one. For cyclic coefficients this is \cite[Expos\'e~XVI, Theorem~3.1.1 and Corollary~3.1.3]{RiouPurity}; finite direct sums give the assertion for $B$.

Under $W_{ab}\to W_a$, the map on $H^1$ is multiplication by $b$, because the local Kummer parameter $s$ becomes a $b$th power. Choosing $b$ divisible by the exponent of $B$ kills this map; such a $b$ is still prime to $p$. Thus the inverse Kummer tower has no positive-degree cohomology with these coefficients. The Cartan--Leray spectral sequence for the tower therefore identifies the cohomology of $W$ with that of its deck group $I_t$; see \cite[Theorem~14.9 and Remark~14.10]{MilneLectures} for the tower form of this spectral sequence.

For finite torsion modules of order prime to $p$, the continuous cohomology of $I_t$ is computed by the two-term complex
\[
 B\xrightarrow{\sigma-1} B.
\]
One can check this on each primary summand, using the standard resolution for $\mathbb Z_\ell$ and the exactness of invariants under the prime-to-$\ell$ factor. It gives the claimed vanishing, kernel and cokernel. Their orders are at most $|B|$. In fact kernel and cokernel have equal order, since the displayed endomorphism acts on a finite group.
\end{proof}

\begin{lemma}[Finite local coefficients on a proper curve]\label{lem:curve-finite-coefficients}
Let $C$ be a smooth connected proper curve of genus $g$ over an algebraically closed field of characteristic $p$. If $N$ is a finite locally constant abelian sheaf of fibre order $d$ prime to $p$, then
\[
 |H^1(C,N)|\le d^{2g},\qquad |H^2(C,N)|\le d.
\]
\end{lemma}

\begin{proof}
The group $\pi_1(C)$ has $2g$ topological generators, by the proper-curve case of \cite[Expos\'e~XIII, Corollary~2.12]{GrothendieckSGA1}. A continuous crossed homomorphism to a fibre of $N$ is determined by its values on these generators. There are at most $d^{2g}$ possibilities; quotienting by coboundaries proves the first inequality.

Choose a connected finite etale cover $v:C'\to C$ trivializing $N$. The trace map $v_*v^*N\to N$ is surjective as a map of sheaves: etale locally it is a sum map from a nonempty direct sum of copies of $N$. Let $K$ be its kernel. This is a constructible torsion sheaf on a curve, so $H^3(C,K)=0$ by \cite[Tag~03SB, Theorem~59.83.10]{Stacks}. Consequently
\[
 H^2(C',v^*N)=H^2(C,v_*v^*N)\longrightarrow H^2(C,N)
\]
is surjective. The equality uses exactness of finite etale direct image. The group on the left has order $d$: decompose the constant finite abelian fibre into cyclic summands and apply the proper-curve calculation in \cite[Tag~03RQ, Lemma~59.69.1]{Stacks}. This proves the second inequality. No division by $\deg v$ has been made; the trace argument is valid when that degree is divisible by a prime dividing $d$.
\end{proof}

\paragraph{Proof idea.} The strict local Kummer calculation leaves only two cohomology sheaves on the exceptional curve. Proper base change and Leray reduce the bound to the finite-coefficient curve lemma, and the tame-inertia invariant fibre sharpens both contributions.

\begin{proof}[Proof of Theorem~\ref{thm:E}\textup{(ii)}]
Write $j:U\hookrightarrow Y$ and $i:C\hookrightarrow Y$. At every geometric point of $C$, a local equation for $C$ is part of a regular system of parameters. Lemma~\ref{lem:strict-local-tame}, applied to the strict henselization, gives
\[
 R^b j_*M=0\quad(b\ge2).
\]
Moreover $N_0=i^*j_*M$ and $N_1=i^*R^1j_*M$ are finite locally constant sheaves on $C$. Their fibre orders are equal to the same integer $v\le n$, since the kernel and cokernel of $\sigma-1$ on a finite group have equal order. To see local constancy, take a local Kummer cover on which the tame sheaf extends etale across $C$. On that cover, inertia acts on a locally constant finite sheaf, and its invariants and coinvariants remain locally constant along the divisor. These descriptions agree on overlapping etale charts. This also proves constructibility of the two direct images needed below.

Proper base change over the strictly henselian base $\Spec A$ gives
\[
 H^a(Y,R^b j_*M)=H^a(C,N_b)\qquad(b=0,1).
\]
The possibly nonreduced closed fibre has the same etale topos as its reduction $C$. Applying Lemma~\ref{lem:curve-finite-coefficients} to the two rows of the Leray spectral sequence for $j$ gives
\[
 |H^2(U,M)|\le |H^2(C,N_0)|\,|H^1(C,N_1)|
 \le v\,v^{2g}\le n^{2g+1}.
\]
Differentials can only replace these terms by subquotients and hence cannot increase this upper bound.

By the Cartan--Leray degree-two injection proved in Theorem~\ref{thm:second-cohomology}, $H^2_{\mathrm{cont}}(\pi_1(U),M)\hookrightarrow H^2_{\et}(U,M)$, which gives the group-cohomology bound. For $\mathbb F_\ell$-coefficients, $v=\ell^{\dim V^{I_C}}$, and taking logarithms yields the rank bounds.
\end{proof}

\begin{corollary}[The exact constant-coefficient value]
Under the hypotheses on $A,Y,C$ of Theorem~\ref{thm:E}\textup{(ii)}, put $d=-C^2>0$. For any constant finite abelian group $B$ of order prime to $p$,
\[
 |H^2_{\mathrm{et}}(U,B)|=|B|^{2g}|B/dB|.
\]
In particular, for $B=\mathbb Z/m\mathbb Z$ this order is $m^{2g}\gcd(m,d)$. For $\ell\ne p$ and the constant sheaf $\mathbb F_\ell^r$, one has
\[
 \dim H^2_{\mathrm{et}}(U,\mathbb F_\ell^r)
 =r\bigl(2g+\epsilon_\ell(d)\bigr),\qquad
 \epsilon_\ell(d)=
 \begin{cases}1,&\ell\mid d,\\0,&\ell\nmid d.\end{cases}
\]
Thus the etale bound is attained by constant coefficients whenever $\ell\mid d$.
\end{corollary}

\begin{proof}
First take $B=\mathbb Z/m\mathbb Z$ with $m$ prime to $p$. Absolute purity for $C\hookrightarrow Y$, followed by proper base change, gives the exact segment
\[
 H^0(C,B)(-1)\longrightarrow
 H^2(C,B)\longrightarrow
 H^2(U,B)\longrightarrow
 H^1(C,B)(-1)\longrightarrow0.
\]
The last zero is $H^3(Y,B)=H^3(C,B)$. The first map is cup product with the first Chern class of $\OO_Y(C)|_C$, hence multiplication by $C^2=-d$ after identifying $H^2(C,B)$ with $B(-1)$. This is the self-intersection compatibility of the Gysin map, \cite[Expos\'e~XVI, Definition~2.1.1 and Proposition~2.3.2]{RiouPurity}. Proper-curve cohomology gives $|H^1(C,B)|=m^{2g}$, and the cokernel of multiplication by $d$ on $B$ has order $\gcd(m,d)$. Exactness proves the cyclic formula. Decomposing an arbitrary finite abelian group into cyclic summands and using additivity of cohomology proves the formula for $B$. Taking $B=\mathbb F_\ell^r$ gives the displayed dimension. No splitting of the exact segment, and no surjectivity of the comparison from continuous group cohomology, is asserted.
\end{proof}

\begin{remark}[The coefficient and monodromy hypotheses]
The only use of cyclic groups in the proof is the elementary decomposition of a constant finite abelian group in the strict local and proper-curve calculations. Thus cyclicity is unnecessary. Tame inertia is essential in the local calculation, and invertibility of the coefficient order is essential both for purity and for killing the first cohomology by a prime-to-$p$ Kummer transition. Prime-to-$p$ order of the entire monodromy group is not used. The bound is for a fixed one-curve resolution and need not be sharp; for example a nontrivial Euler class can kill part of the Leray contribution.
\end{remark}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:E}]
Part~\textup{(i)} is Theorem~\ref{thm:second-cohomology}, and part~\textup{(ii)} is proved above.
\end{proof}

\section{Valuative tameness over log-canonical cores}\label{sec:lc}

In this section $k$ is algebraically closed of arbitrary characteristic.
A normal surface is \emph{log canonical} if its canonical divisor is
$\mathbb Q$-Cartier and every exceptional divisorial discrepancy is at
least $-1$. Tameness includes both the condition on the ramification
index and separability of the residue extension.

The exceptional configurations used below are classical. They appear in
Koll\'ar's classification, including its small cycle cases
\cite[Example~77 and Corollary~79.4]{KollarSurfacePreprint}; we give the
elementary intersection argument to retain arbitrary characteristic and
arbitrary Cartier index. Graf's tame resolutions concern a different
condition, expressed through Cartier indices in a birational factorization
\cite[Definition~7.1 and \S7.B]{Graf2021}. The local fundamental-group
finiteness theorem of Carvajal-Rojas and Yasuda assumes klt singularities
\cite[Theorem~5.3]{CarvajalYasuda2025}. The assertion here concerns the
valuation extensions over discrepancy-$-1$ elliptic and cyclic cores.

\begin{lemma}[Exceptional configurations]\label{lem:lc-configurations}
The reduced exceptional fibre of the minimal regular resolution of a
normal log canonical surface germ is empty, a simple-normal-crossing tree
of smooth rational curves, a smooth elliptic curve, or a rational nodal
cycle. In the last two cases every component has discrepancy $-1$.
The cycle may be one nodal rational curve or two smooth rational curves
meeting at two distinct nodes. The tree alternative makes no assertion
that the singularity is rational or klt.
\end{lemma}
\paragraph{Proof idea.} Adjunction and negative definiteness constrain the exceptional intersection graph once all discrepancies are at least minus one. The proof separates the rational-tree case from the genus-one or cyclic cores, where equality forces discrepancy minus one.

\begin{proof}
Write $f:Z\to S$ for the minimal regular resolution, $E_i$ for its
exceptional components, and
\[
 K_Z=f^*K_S+\sum_i a_iE_i.
\]
The fibre is connected and its intersection matrix $M=(E_iE_j)$ is
negative definite \cite[Theorem~10.1]{Kollar2013}. Adjunction and minimality
give
\[
 b_i:=K_ZE_i=2p_a(E_i)-2-E_i^2\geq0.
\]
Indeed, a component of arithmetic genus zero is a smooth rational curve
and cannot have square $-1$ on a minimal resolution. Since $(-M)a=-b\le 0$ and $(-M)^{-1}$ is entrywise nonnegative by Lemma~\ref{lem:m-matrix}, we have $a_i\le 0$, and therefore $-1\le a_i\le 0$.
If $a_j=0$, the equation
\[
 0\leq K_ZE_j=\sum_{i\ne j}a_i(E_iE_j)\leq0
\]
shows that every neighbour of $E_j$ also has discrepancy zero.

If $p_a(E_i)\geq1$, then
\[
 -E_i^2\leq K_ZE_i=\sum_j a_j(E_jE_i)
 \leq a_iE_i^2\leq-E_i^2.
\]
Equality gives $p_a(E_i)=1$, $a_i=-1$, and discrepancy zero on any
neighbour. The preceding observation excludes such neighbours, so this
component is the whole fibre.

Otherwise all components are smooth rational curves. Put
$d_i=-E_i^2\geq2$ and $c_i=1+a_i\in[0,1]$. Use the intersection
\emph{multigraph}, with $E_iE_j$ edges, so that tangencies have not been
silently discarded. If it contains a cycle, select one with vertex set
$I$ and edge multiplicities $s_{ij}$, allowing two parallel selected
edges. Then $\sum_{j\in I}s_{ij}=2$. Write
$r_{ij}=E_iE_j-s_{ij}\geq0$ for extra internal edges and
$m_{ij}=E_iE_j$ for external edges. Adjunction gives
\[
 d_ic_i-\sum_{j\in I}s_{ij}c_j
 =-\sum_{j\in I}r_{ij}(1-c_j)
  -\sum_{j\notin I}m_{ij}(1-c_j),\qquad i\in I.
\]
After summation the left side is $\sum_{i\in I}(d_i-2)c_i\geq0$
and the right side is nonpositive. Every displayed term therefore
vanishes. Some $d_i>2$ on the cycle: otherwise the vector equal to one
on $I$ would have nonnegative square, contrary to negative definiteness.
Hence some $c_i=0$, and the equations
$d_ic_i=\sum_js_{ij}c_j$ propagate this zero around the cycle.
Every extra internal edge would instead force both endpoints to have
$c=1$. Every external neighbour would have $c=1$, hence discrepancy
zero next to discrepancy $-1$. Both are impossible. Connectedness shows
that the whole fibre is this cycle and all $a_i=-1$.

In either case where all discrepancies are $-1$, the equality
$K_Z+E=f^*K_S$, with $E$ reduced, makes $(Z,E)$ a log canonical pair.
A point of multiplicity at least three gives discrepancy at most $-2$
after one blow-up. A double point with a repeated tangent also cannot
occur. After one blow-up the strict transform meets the new
coefficient-one exceptional curve with multiplicity two at one point.
If the strict transform is singular there, the total multiplicity is
at least three. If it is smooth, it is tangent to the exceptional
curve; another blow-up produces three boundary branches through one
point. In either case a further blow-up contradicts log canonicity.
Thus every singular point of $E$ is an ordinary node, in every
characteristic. The integral arithmetic-genus-one case is consequently
smooth elliptic or rational with one node, and the multigraph cycle is
a nodal cycle. Finally, an acyclic rational multigraph has neither
multiple edges nor a triple point. Its components therefore form a
simple-normal-crossing rational tree.
\end{proof}

\begin{lemma}[Discrepancies and residue separability]
\label{lem:lc-different}
Let $S'\to S$ be a finite generically separable map between normal
surfaces, etale off the closed point, with $S$ log canonical. Then $S'$
is log canonical. If a divisorial valuation $F$ of $k(S')$, centred
above the closed point, restricts to $E$ on $k(S)$, then
\[
 a(F,S')=e(F/E)a(E,S)+\delta_F,\qquad \delta_F\geq e(F/E)-1.
\]
Equality in the second inequality holds precisely when the valuation
extension is tame. If the smooth proper curve with function field
$\kappa(E)$ has positive genus, then $a(E,S)=a(F,S')=-1$ and the
extension is tame.
\end{lemma}
\paragraph{Proof idea.} The discrepancy formula measures failure of tameness by the excess different. A positive-genus curve cannot be contracted into the rational configurations allowed by log canonicity, so its discrepancy is forced to the value at which that excess vanishes.

\begin{proof}
There is no codimension-one ramification on $S'\to S$, so
$K_{S'}=\pi^*K_S$ as rational Cartier divisors. Choose regular models
By Lemma~\ref{lem:local-diff}, at regular models near the generic points of $E$ and $F$ the relative canonical divisor has multiplicity $\delta_F\ge e(F/E)-1$, with equality if and only if the extension is tame. Comparing $K_{S'}=\pi^*K_S$ with the pullback along smooth models proves the discrepancy formula and gives $a(F,S')\ge -1$, so $S'$ is log canonical.
For the same comparison in the klt setting see
\cite[Proposition~6.5]{CarvajalYasuda2025}.

A positive-genus exceptional component survives passage to the minimal
regular resolution, since a proper birational morphism between regular
surfaces factors into point blow-ups \cite[Tag~0C5R]{Stacks}.
Lemma~\ref{lem:lc-configurations} therefore gives $a(E,S)=-1$.
The curve belonging to $F$ cannot be rational: a finite map from a
smooth rational curve to a positive-genus curve factors as a power of
Frobenius followed by a separable map, and the genus formula excludes
the latter \cite[Tags~0CD2, 0CD0 and~0C1D]{Stacks}.
Applying the same argument on $S'$ gives $a(F,S')=-1$.
Thus $-1=-e+\delta_F$, which is exactly tameness.
\end{proof}

\begin{proposition}[Cyclic cores]\label{prop:lc-cusp}
If the minimal exceptional fibre of $S$ is a rational nodal cycle,
every finite normal generically separable cover etale off the closed
point is tame at the components of that cycle and at its node
subdivisions.
\end{proposition}
\begin{proof}
By Lemma~\ref{lem:lc-different}, tameness at a component $E_i$ amounts to a prolongation of discrepancy $-1$, the discrepancy of $E_i$ itself. The tool is the fundamental group $\widehat{\mathbb Z}$ of the cycle, onto which $\pi_1(U)$ maps, so that the exceptional fibre of the cover has a nonzero image in it. This excludes rational trees and elliptic cores upstairs, leaves a rational cycle of discrepancy $-1$, and forces that cycle to dominate every component of $E$.

Pass to a Galois closure of the punctured cover and normalize; these
normalizations are finite by excellence. It suffices to prove tameness
there. Work over the strict henselization of the target and choose a
connected covering component. Its normal finite algebra is local and
strictly henselian, with residue field $k$; its fraction field is Galois
with the corresponding decomposition group. The comparison may be
made after this base change because etale localization of a model
preserves the ramification indices and residue extensions in question.

Choose a regular resolution $Y\to S$ whose reduced exceptional fibre
$E$ is a cycle of smooth rational curves, blowing up a self-node if
necessary. Proper henselian comparison and invariance under nilpotent
thickenings identify
\[
 \pi_1(Y)\simeq\pi_1(E)\simeq\widehat{\mathbb Z}
 \qquad\text{\cite[Tag~0A48]{Stacks}}.
\]
For the second isomorphism, a finite etale cover is trivial on each
normalization component $\mathbb P^1$ and is specified by the finite
sets glued at the nodes; it is precisely a finite covering of the
cycle graph. The inclusion $U=S\smallsetminus\{s\}\subset Y$ induces a
surjection on fundamental groups. Consequently the image of the
finite-index subgroup $\pi_1(U')$ in $\widehat{\mathbb Z}$ is again
finite-index, and in particular nonzero.

By Lemma~\ref{lem:lc-different} the covering germ is log
canonical. Resolve the graph of the rational map from its minimal
regular resolution to $Y$, obtaining a regular resolution $Z\to S'$
with a map to $Y$. Let $E'$ be the reduced exceptional fibre.
Functorial proper henselian comparison identifies the image of
$\pi_1(E')\to\pi_1(E)$ with the nonzero image just found: the dense
open immersion $U'\subset Z$ also induces a surjection.
Point-blow-up factorization shows that $E'$ is obtained from its
minimal configuration by rational tree attachments and subdivisions
of nodes \cite[Tag~0C5R]{Stacks}.

A rational tree, including the configuration over a regular point,
has trivial fundamental group. If the minimal configuration were
elliptic, its irreducible elliptic core would map into one rational
component of $E$, so its fundamental-group image would also be zero.
Attached rational trees do not change either conclusion. By
Lemma~\ref{lem:lc-configurations}, the source configuration must
therefore be a rational cycle. Its cyclic core in $E'$ has discrepancy
$-1$ on every component: subdividing a node between two such
components again gives discrepancy $1-1-1=-1$.

This cyclic core dominates every component of $E$. Otherwise its
connected image would be a point or a proper rational chain in $E$,
whose fundamental group is trivial, contradicting the nonzero image.
For every target component $E_i$ we have thus found a prolongation
$F_i$ with $a(F_i,S')=-1$. The Galois group is transitive on the
prolongations of a fixed divisorial valuation. Discrepancy is invariant
under deck transformations, so every prolongation $F/E_i$ has
discrepancy $-1$. Target discrepancies are also $-1$, whence
\[
 -1=-e(F/E_i)+\delta_F.
\]
Lemma~\ref{lem:lc-different} proves tameness, including residue
separability. Starting with any node subdivision of the target proves
the same assertion there, and the strict henselian comparison gives
the result for the original algebraic germ.
\end{proof}

\begin{lemma}[Persistence above a normal-crossing boundary]
\label{lem:lc-kummer}
Let $Y$ be a regular surface and $E$ a simple-normal-crossing divisor.
A finite normal cover etale over $Y\smallsetminus E$, tame at all components
of $E$, is tame at every divisorial valuation with centre in $E$.
\end{lemma}
\begin{proof}
At a closed boundary point take the strict henselization $R$ of the
regular local ring. There are at most two boundary parameters
$f_1,\ldots,f_r$. Abhyankar's lemma says that each connected punctured
cover is dominated by a Kummer cover
\[
 R[T_1,\ldots,T_r]/(T_1^{n_1}-f_1,\ldots,T_r^{n_r}-f_r),
\]
with each $n_i$ prime to the residue characteristic
\cite[XIII, Proposition~5.2 and Corollary~5.3]{GrothendieckSGA1}.
The displayed algebra is again regular and strictly local; after
this base change the cover is etale and hence trivial. Its fraction
field is a Galois extension of degree prime to the residue
characteristic, since $R$ contains the required roots of unity.
It is therefore tame at every discrete valuation centred on $R$:
the ramification index and inseparable residue degree divide that
prime-to-characteristic degree. The same holds for subextensions.
Etale localization does not change the desired valuation test.
Every specified exceptional divisorial valuation is visible after
finitely many point blow-ups of a common regular resolution, and
point blow-ups preserve a normal-crossing boundary. This proves the
assertion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:F}\textup{(i)}]
For an elliptic core, Lemma~\ref{lem:lc-different} gives
tameness on its component. For a cyclic core, first blow up a possible
self-node and apply Proposition~\ref{prop:lc-cusp}.
In either case there is a regular model with simple-normal-crossing
exceptional boundary and componentwise tameness. Apply
Lemma~\ref{lem:lc-kummer}. Every divisorial valuation centred at
the original closed point has centre on this boundary. All arguments
also apply over the strict henselization, as required.
\end{proof}

\begin{remark}[Scope of the conclusion]
The argument uses the elliptic or cyclic core to force equality
$\delta=e-1$ on the first regular model. It imposes neither a bound on
the degree of the cover nor a prime-to-characteristic Cartier index.
The rational-tree alternative in
Lemma~\ref{lem:lc-configurations} is not included in
Theorem~\ref{thm:F}\textup{(i)}. The conclusion concerns every
finite quotient and hence excludes all wild inertia at the indicated
valuations; finite generation of the ambient fundamental group alone
does not make this assertion.
\end{remark}

\subsection{Non-klt points of prime-to-characteristic index}

The core condition in Theorem~\ref{thm:F}\textup{(i)} can be replaced
by a condition on the Cartier index. This also treats non-klt
log-canonical points whose minimal exceptional configuration is a
rational tree.

\begin{corollary}[Prime-to-characteristic index]
\label{cor:lc-index}
Let $(S,s)$ be a normal log canonical surface germ over an algebraically
closed field of characteristic exponent $p$. Suppose that the germ is
not klt and that the local Cartier index $n$ of $K_S$ is prime to $p$.
Then every finite normal generically separable cover etale off $s$ is
tame at every divisorial valuation centred at $s$. The same holds over
the strict henselization. No exceptional-configuration or cover-degree
hypothesis is imposed.
\end{corollary}
\begin{proof}
The index-one cover reduces the corollary to Theorem~\ref{thm:F}\textup{(i)}. Since $n$ is prime to $p$, the cyclic cover that trivializes $\omega^{[n]}$ is \'etale on the puncture and tame. The covering germ is Gorenstein, log canonical and not klt. A Gorenstein germ of this kind has an elliptic or cyclic minimal core (first paragraph), where the theorem applies, and tameness descends through the tame cyclic step.

First observe that a Gorenstein non-klt log-canonical germ has an
elliptic or cyclic minimal core. Indeed, the minimal discrepancies in
Lemma~\ref{lem:lc-configurations} are now integers, hence zero
or $-1$. A zero discrepancy propagates to every neighbouring component.
If all were zero, every additional point blow-up would have nonnegative
discrepancy, so the germ would be canonical and thus klt. Therefore all
are $-1$. A rational tree is impossible: adjunction to a rational leaf
would give
\[
 0=(K_Z+E)E_i=-2+\nu_i<0.
\]
The case of a single rational component has $\nu_i=0$ and gives the same
contradiction. The classification leaves exactly the asserted cores.

Work over the strict henselization $A$ of the local ring. Its local
index divides $n$, so the given integer still trivializes
$\omega_A^{[n]}$. On $U=\Spec A\smallsetminus\{s\}$ put
$L=\omega_U$ and choose the induced isomorphism
$L^{\otimes n}\simeq\OO_U$. The algebra
\[
 \OO_U\oplus L^{-1}\oplus\cdots\oplus L^{-(n-1)}
\]
with multiplication given by this isomorphism defines a $\mu_n$-torsor.
It is finite etale since $n$ is invertible. Choose a connected
component and normalize $\Spec A$ in its function field $K_1$.
Excellence gives a finite normal cover $T\to\Spec A$, etale on the
puncture. The component is a cyclic Galois cover of degree dividing
$n$: the constant group $\mu_n(k)$ acts transitively on components,
and the stabilizer acts simply transitively on each fibre of the
chosen component. The normal finite domain over the strictly henselian
local ring is local, with residue field $k$.

On this cover $L$ has its tautological trivialization. Etale canonical
pullback therefore trivializes the canonical sheaf on the punctured
$T$. Extension of rank-one reflexive sheaves across the omitted
codimension-two point gives $\omega_T\simeq\OO_T$. A normal surface is
Cohen--Macaulay, so $T$ is Gorenstein. This argument does not assume that
the unnormalized reflexive cyclic algebra is normal.

The Galois extension $K_1/k(S)$ has degree prime to $p$ and is tame at
every discrete valuation. The discrepancy comparison in
Lemma~\ref{lem:lc-different} consequently becomes
\[
 a(F,T)+1=e(F/E)\bigl(a(E,S)+1\bigr).
\]
It proves that $T$ is log canonical. Since the original germ is not
klt, some exceptional $E$ has discrepancy $-1$; any prolongation has
discrepancy $-1$, so $T$ is not klt either. By the first paragraph its
minimal core is elliptic or cyclic.

Now let $M/k(S)$ be the extension defined by any cover in the
corollary, and choose a compositum $M_1=MK_1$. The normalization of $T$
in $M_1$ is finite and etale on its puncture, because there it is a
connected component of the base-changed finite etale cover. Every
divisorial valuation over $s$ prolongs to a divisorial valuation
centred at the closed point of $T$. Theorem~\ref{thm:F}\textup{(i)}
makes $M_1/K_1$ tame at all of them. Both steps of
$k(S)\subset K_1\subset M_1$ are thus tame, and so are the composite
and its subextension $M/k(S)$: ramification indices multiply and the
residue extensions remain separable
\cite[Lemmas~15.116.5--6, Tag~0EXT]{Stacks}.
Etale localization preserves this test, giving the assertion for the
original germ as well as its strict henselization.
\end{proof}

The restriction on the index is used to make the canonical torsor
etale and tame. An index divisible by the characteristic does not
permit this argument. Theorem~\ref{thm:F}\textup{(i)} still applies
without an index restriction when the original core is elliptic or
cyclic.

\begin{proof}[Proof of Theorem~\ref{thm:F}]
Part~\textup{(i)} is proved above, and part~\textup{(ii)} is Corollary~\ref{cor:lc-index}.
\end{proof}

\section{Open questions}\label{sec:open}

The local and original-boundary finite-generation questions are settled in~\cite{LocalFG}; the questions left open here concern the size and geometry of exceptional inertia. First, does every normal surface germ with a single smooth exceptional curve have finite full exceptional wild-inertia image? Theorem~\ref{thm:A} settles formal retractions, finite-jet retractions, and the degree threshold $d\ge 2g-2$ (with torsion $\omega_C\otimes N_{C/Y}$ at equality), while Theorem~\ref{thm:B} realizes exact order $2$ in every genus $g\ge 2$ and bounds the explicit genus-two pair by $4$ and $8$, leaving the exact full wild images on the genus-two pair and the general $0<d<2g-2$ case open. Second, Example~\ref{ex:fierce-small-excess} shows that no uniform positive lower bound on $(\delta-e+1)/e$ holds locally for inseparable-residue extensions; determining which such local valuation extensions can be realized over a contracted surface remains open. Third, Theorem~\ref{thm:D}\textup{(i)} bounds arbitrary finite-monodromy breaks uniformly in every rank, whereas Theorem~\ref{thm:C} gives the sharper rank-one conductor vector $t=(-B)^{-1}k$ for abelian and metabelian monodromy; whether a sharper resolution-determined vector governs arbitrary nonabelian exceptional monodromy remains to be determined.

\end{document}